\documentclass[12pt]{article}
\usepackage{amsmath, amssymb, amsthm, mathrsfs}
\usepackage{geometry}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{graphicx}
\allowdisplaybreaks

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{remark}{Remark}[section]
\newtheorem{proposition}{Proposition}[section]
\newtheorem{example}{Example}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\BT}{\operatorname{BT}}

\hypersetup{
	colorlinks=true,
	linkcolor=blue,
	citecolor=blue,
	urlcolor=blue
}

\title{An unconditional estimate and the structure of the B\"acklund orbit}
\author{Anton Yu. Kalmykov \thanks{\small{Corresponding author e-mail: anton@kalmykov.net}}\\\small{Independent researcher, Moscow, Russia}\\[0.5ex]
	Alexander Timmermans\\\small{Independent researcher,  Utrecht, The Netherlands}
}
\date{}

\begin{document}
	\maketitle
	
	\begin{abstract}
		Let $f$ be an arbitrary $C^\infty$ solution of the sine-Gordon equation $f_{xy}=\sin f$ in the square $W=[-L,L]^2$, and let $\omega_n$ be obtained by $n$ successive B\"acklund transformations with arbitrary real parameters $a_1,\dots,a_n>0$ and arbitrary normalization constants $c_j$. For a solution $\omega$ let $r(\omega)$ be the associated Chebyshev map, parametrizing a regular surface of curvature $K=-1$ on the regular set $\sin\omega\ne0$, and singular exactly where $\sin\omega=0$ (common initial frame at the origin). We prove the unconditional estimate $\|r(\omega_n)-r((-1)^n f)\|_{L^\infty(W)}\le K_n\sum_{j=1}^n 1/a_j$, $K_n=3L^2+(1+L)\pi(2T_*+\pi)3^{n-1}$, $T_*=\sup_{|x|\le L}\int_{-L}^{L}|f_y|\,dy$, with no restrictions on the $a_j$, their ratios, the $c_j$, or $L$. The proof reduces the problem to a cascade of forced pendulum equations, controlled by an integral Lyapunov estimate and by cumulative estimates for the orthogonal Gauss-Weingarten propagator. For the Amsler seed $f=Y(xy)$ we show $T_*\le 2L^2$, which gives an explicit constant; the order $1/a$ is sharp. We also study the dependence on the data: smoothness along finite-dimensional families, continuity on the Fr\'echet data space, convergence of the immersions in $C^0$ and $W^{1,p}$ although the solutions $\omega_n$ themselves need not converge, partial limits along arbitrary index sets for $a_j\to\infty$ and for $a_j\to0$, mixed limits with some parameters tending to $\infty$ and others to $0$ including chains with finitely many intermediate steps of compact parameter (Theorem \emph{"mixed limits with finite intermediate steps"}), and a chamber picture consisting of two alternating, mirror-symmetric connected unions (their disjointness is not established).
	\end{abstract}
	
	\noindent\textbf{Keywords:} sine-Gordon equation; B\"acklund transformation; surfaces of constant negative curvature; Chebyshev nets; Amsler surfaces; Bianchi permutability theorem.
	
	\noindent\textbf{2020 MSC:} 35Q51; 37K35; 53A05; 53A35.
	
	\newpage
	\tableofcontents
	\newpage
	
	\section{Introduction}
	
	\subsection{Historical context}
	
	The connection between surfaces of constant negative curvature in \(\mathbb R^3\) and the sine-Gordon equation is one of the oldest topics in the geometric theory of integrable systems. If on a surface with \(K=-1\) one chooses asymptotic coordinates in which both families of asymptotic lines are parametrized by arclength (a Chebyshev net), then the angle \(\omega\) between them satisfies the equation \(\omega_{xy}=\sin\omega\); conversely, every solution defines a smooth map whose image has \(K=-1\) at the points where \(\sin\omega\ne0\) (see Remark~\ref{rem:regularity}). The classical corpus on pseudospherical coordinates and surfaces of constant curvature goes back to Darboux \cite{Darboux} and Eisenhart \cite{Eisenhart}; a modern exposition within soliton theory is in the monograph of Rogers and Schief \cite{RogersSchief}.
	
	The B\"acklund transformation---the machinery for generating new solutions of sine-Gordon (and, geometrically, new surfaces with \(K=-1\)) from a given one---was introduced by B\"acklund in his Lund paper of 1883 \cite{Baecklund1883} as a geometric transformation of pseudospherical surfaces; the triply orthogonal variant was systematically studied by Bianchi \cite{Bianchi1892}. The permutability property is the B\"acklund--Bianchi theorem: given two B\"acklund transforms of the same seed with parameters \(a\) and \(b\), and compatible normalization data satisfying the corresponding Bianchi superposition relation, the two orders of transformation lead to the same fourth solution; arbitrary independent choices of the normalization constants do not in general commute. A modern exposition is in \cite[Chs.~1--2]{RogersSchief}. The role of the parameter \(a\) as the ``width of the transition layer'' of the kink solution and the relation to multisoliton solutions are reflected in the classical works on sine-Gordon physics: the survey of Barone--Esposito--Magee--Scott \cite{Barone}, and Hirota's exact multisoliton solution \cite{Hirota}. The general program of ``soliton surfaces''---immersions associated with spectral problems---was developed by Sym \cite{Sym}.
	
	Separate mention should be made of surfaces of constant negative curvature with specific structure: the Kuen surface \cite{Kuen} and the family of Amsler surfaces \cite{Amsler}. The Amsler seed \(f(x,y)=Y(xy)\), where \(Y\) solves \((uY')'=\sin Y\), occupies the position of a canonical example in the present work: its special structure (dependence only on \(xy\)) allows one to compute the constant \(T_*\) explicitly (Corollary~\ref{cor:amsler} below).
	
	\subsection{Statement and result}
	
	Fix \(n\ge1\) real parameters \(a_j>0\) and constants \(c_j\in\mathbb R\). Starting from the seed \(\omega_0=f\), we construct the chain \(\omega_j=\mathrm{BT}_{a_j}(\omega_{j-1})\) (system \eqref{eq:BT} below), normalized by the condition \(\omega_j(0,0)=c_j\). Each step produces a BT iterate (which may coincide with the previous solution for special data); the first question of the present text is: \emph{how far can the immersion \(r(\omega_n)\) move away from the immersion \(r((-1)^n f)\) of the mirror seed if the parameters \(a_j\) are large?} The answer (Theorem~\ref{thm:main}) requires no assumptions except smoothness of the seed: the norm of the difference of immersions is majorized by a quantity linear in \(\sum 1/a_j\), with an explicit constant independent of the normalization constants \(c_j\) and of the mutual ratios of the parameters, and with no restriction on the size of the window. It is essential that the constant is written in terms of the single integral characteristic of the seed \(T_*=\sup_x\int|f_y|\,dy\)---the maximal total variation of the seed $f$ along the $y$-columns of the window.
	
	The proof splits into three independent blocks.
	
	1. \textbf{Pendulum cascade.} Along each column \(x=\mathrm{const}\), the difference of neighboring iterates is reduced to the chain of equations \(\theta_j'=-a_j\sin\theta_j-F_j\) with known forcing \(F_j\) (Lemmas~\ref{lem:7}, \ref{lem:9}). No information about the location of solutions relative to the equilibria \(\pi\mathbb Z\) is used: the only input is the integral Lyapunov estimate of Lemma~\ref{lem:8}, which asserts that for the equation \(\theta'=-a\sin\theta-F\) the quantity \(a\cdot\int|\sin\theta|\) is controlled by the constant \(\pi\) and the total integral of \(|F|\).
	
	2. \textbf{Orthogonal propagator.} Both immersions are constructed with the Gauss--Weingarten frame with a common initial frame; the difference of the frames satisfies a linear inhomogeneous equation with a skew-symmetric matrix, for which a cumulative (not Gronwall) norm estimate holds (Lemmas~\ref{lem:4a}--\ref{lem:4b}). Independence of the difference of immersions from the integration path (Lemma~\ref{lem:4c}) makes the choice of path a free parameter of the proof.
	
	3. \textbf{Assembly.} The error on the axis (Lemmas~\ref{lem:5}--\ref{lem:6}, contribution \(O(S\cdot L^2)\)) and the error in the columns (Lemmas~\ref{lem:10}--\ref{lem:11}, contribution \(\int d(\omega_n-\mathrm{ref}_n)\,dy\) with weight \((1+L)\)) add up to the final constant \(K_n\).
	
	The method is notable in that the estimate does not track the dynamics of the pendulums in phase (no count of transitions between the branches \(2\pi\mathbb Z\)): all phase data are reduced to the integral of \(d(\omega_n-\mathrm{ref}_n)\), which is then majorized from above. This is precisely why the result is unconditional.
	
	The second, complementary half of the paper (\S\ref{sec:smooth}) studies the dependence of the immersions on the data, for which the Gronwall-type constants are allowed to degenerate at large \(a\). \emph{Smoothness.} The dependence on the data is \(C^\infty\): the Goursat solution map \(\Psi\colon(\alpha,\beta)\mapsto f\) of the seed is a \(C^\infty\) bijection of the data space (Lemma~\ref{lem:sg-goursat-smooth}), each B\"acklund step depends \(C^\infty\) on \((a,c)\) and on the seed (Lemma~\ref{lem:bt-smooth}), the immersion depends \(C^\infty\) on \(\omega\) (Lemma~\ref{lem:immersion-smooth}), and their composition \((a,c,\alpha,\beta)\mapsto r(\omega_n)\) is \(C^\infty\) jointly in \((x,y,p)\) into every \(C^k\) along every finite-dimensional smooth family of data (Theorem~\ref{thm:smooth-finite}); along curves of data continuity follows from Corollary~\ref{cor:paths}. Beyond the finite-dimensional statement, \(\Phi_n\) is continuous---in fact locally Lipschitz in the \(C^k\)-norms, without derivative loss---on the whole product \((0,\infty)^n\times\mathbb R^n\times\mathcal D\) with its Fr\'echet topology (Theorem~\ref{thm:continuity-D}). The total limit \(a_j\to\infty\) of the immersions exists by Theorem~\ref{thm:main}---although the solutions themselves need not have a \(C^0\) limit (Proposition~\ref{prop:no-C0})---with convergence in \(C^0\) and every \(W^{1,p}\) at sharp rates (Theorem~\ref{thm:S-sharp}), and, for the model kink, an explicit first-order limit off a boundary layer of width \(O(1/a)\) (Proposition~\ref{prop:infinitesimal}). In the coordinates \(1/a_j\) the immersion extends to the closed orthant: partial limits \(a_j\to\infty\) along arbitrary index sets, uniformly in the constants (Theorem~\ref{thm:S-partial}), with tangential Lipschitz control and normal boundary estimates at the faces (Corollary~\ref{cor:S-lipschitz}); the opposite limits \(a_j\to0\) are treated in the transposed chart (immersion \(r^\sigma\)), where no reflection occurs (Theorem~\ref{thm:S-zero}, Corollary~\ref{cor:S-zero-partial}); the mixed limits with \(a_j\to\infty\) for \(j\in J\) and \(a_k\to0\) for \(k\notin J\), including chains with finitely many intermediate steps of compact parameter, are covered by Theorem~\ref{thm:S-mixed-full}, with an \(O(\sqrt{\eta})\) position estimate and an explicit limiting rotation; Corollary~\ref{cor:S-zero-original} translates the total small-parameter estimate back to the original chart, with the proper rotation $T(c_0)T(c_n)$. The resulting global picture is a reflection chamber: the immersions of the chains of a fixed seed are covered by two alternating, mirror-symmetric, connected unions glued along the trailing faces \(a_n=\infty\) (\S\ref{sec:chamber}, Theorem~\ref{thm:chamber}; their disjointness is not decided), the ``mirror'' being a proper rotation (Corollary~\ref{cor:S-mirror}).
	
	A companion interactive demonstration (not part of the proof) has been published in \cite{KalmykovTimmermans}; the numerical materials of the present article---in \S\ref{sec:numerics}---are illustrations and are not used in the proof.
	
	\section{Statement and main result}
	
	\textbf{Data.} \(L>0\), \(n\ge1\); \(f\in C^\infty(W)\) (here and below this means that all partial derivatives exist in the interior of \(W\) and extend continuously to the closed square; \(C^k(W)\) is understood in the same way) is an \emph{arbitrary} solution of \(f_{xy}=\sin f\) in the window \(W=[-L,L]^2\); the parameters \(a_1,\dots,a_n>0\) and the constants \(c_1,\dots,c_n\in\mathbb R\) are \emph{arbitrary}. Put
	\[
	T_*:=\sup_{|x|\le L}\int_{-L}^{L}|f_y(x,y)|\,dy
	\]
	(finite: \(f\) is smooth on the compact set \(W\)).
	
	\textbf{Chain.} \(\omega_0:=f\); \(\omega_j\) is the solution of system \eqref{eq:BT} with parameter \(a_j\) and seed \(\omega_{j-1}\), normalized by the condition \(\omega_j(0,0)=c_j\) (existence and uniqueness: Lemma~\ref{lem:bt}):
	\begin{equation}
		\tag{BT}\label{eq:BT}
		(q+g)_x=-\frac2a\sin\frac{q-g}{2},\qquad
		(q-g)_y=-2a\sin\frac{q+g}{2}.
	\end{equation}
	
	\textbf{Reference.} \(\mathrm{ref}_n:=(-1)^n f\). Denote \(S:=\sum_{j=1}^{n}1/a_j\). The map \(r(\omega)\) is from \S\ref{sec:immersion} (common initial frame at the origin).
	
	\begin{theorem}\label{thm:main}
		\[
		\|r(\omega_n)-r(\mathrm{ref}_n)\|_{L^\infty(W)}
		\le K_n\cdot S,
		\qquad
		K_n=3L^2+(1+L)\cdot\pi(2T_*+\pi)\cdot 3^{n-1}.
		\]
	\end{theorem}
	
	\begin{corollary}[Amsler seed]\label{cor:amsler}
		Let \(f(x,y)=Y(xy)\), \(Y\in C^\infty(\mathbb R)\), \((uY')'=\sin Y\), \(Y(0)=\pi s\), \(s\in(0,1)\). Then \(T_*\le 2L^2\) and
		\[
		\|r(\omega_n)-r(\mathrm{ref}_n)\|_{L^\infty(W)}
		\le \bigl[3L^2+(1+L)\pi(4L^2+\pi)3^{n-1}\bigr]\cdot S.
		\]
	\end{corollary}
	
	There are no conditions on the size of \(a_j\), on their order and ratios, on the constants \(c_j\), or on the size of the window. The constant depends only on \((L,n,T_*)\); in Corollary~\ref{cor:amsler} it depends only on \((L,n)\).
	
	Plan of the paper: \S\ref{sec:prelim}---existence and uniqueness of the BT image; \S\ref{sec:immersion}---construction of the immersion and its correctness; \S\ref{sec:axis}---estimate along the axis \(y=0\); \S\S\ref{sec:column}--\ref{sec:cascade}---pendulum cascade and integral estimates in the columns; \S\ref{sec:assembly}---assembly; \S\ref{sec:proofs}---completion of the proof of Theorem~\ref{thm:main}; \S\ref{sec:remarks}---limitations of the result; \S\ref{sec:smooth}---dependence on the seed and the parameters: smooth dependence, continuity on the data space, the total, partial and mixed limits, the infinitesimal regime; \S\ref{sec:chamber}---the B\"acklund reflection chamber; \S\ref{sec:numerics}---numerical illustrations (not part of the proof).
	
	\section{Preliminary facts}\label{sec:prelim}
	
	\subsection{Elementary inequalities}
	
	Denote \(d(t):=\operatorname{dist}(t,2\pi\mathbb Z)\), \(d_\pi(t):=\operatorname{dist}(t,\pi\mathbb Z)\).
	
	\begin{equation}
		\tag{E1}\label{eq:E1}
		d_\pi(t_1+t_2)\le d_\pi(t_1)+d_\pi(t_2).
	\end{equation}
	\emph{Proof.} Choose \(k_i\in\mathbb Z\) with \(|t_i-k_i\pi|=d_\pi(t_i)\); then \((k_1+k_2)\pi\in\pi\mathbb Z\) and \(|t_1+t_2-(k_1+k_2)\pi|\le d_\pi(t_1)+d_\pi(t_2)\). \(\square\)
	
	\begin{equation}
		\tag{E2}\label{eq:E2}
		d_\pi(t)\le(\pi/2)\cdot|\sin t|.
	\end{equation}
	\emph{Proof.} Both sides are \(\pi\)-periodic and even, so it suffices to take \(t\in[0,\pi/2]\), where \(\sin t\ge 2t/\pi\) (concavity of \(\sin\)). \(\square\)
	
	\begin{equation}
		\tag{E3}\label{eq:E3}
		|e^{i\alpha}-e^{i\beta}|\le d(\alpha-\beta).
	\end{equation}
	\emph{Proof.} \(|e^{i\alpha}-e^{i\beta}|=2|\sin((\alpha-\beta)/2)|\) is even and \(2\pi\)-periodic in \(\alpha-\beta\), and for \(\tau\in[0,\pi]\) we have \(2\sin(\tau/2)\le\tau\). \(\square\)
	
	\begin{equation}
		\tag{E4}\label{eq:E4}
		d(2t)=2\cdot d_\pi(t).
	\end{equation}
	\emph{Proof.} \(d(2t)=\min_k|2t-2\pi k|=2\cdot\min_k|t-\pi k|\). \(\square\)
	
	\subsection{Existence and uniqueness of the BT image}
	
	\begin{lemma}[BT preserves \(\mathcal S\)]\label{lem:bt}
		Let \(g\in C^\infty(W)\) solve \(g_{xy}=\sin g\), \(a>0\), \(c\in\mathbb R\). Then on \(W\) there exists a unique \(q\in C^\infty(W)\) satisfying \eqref{eq:BT} and \(q(0,0)=c\). It solves \(q_{xy}=\sin q\).
	\end{lemma}
	
	\begin{proof}
		Put \(u:=(q+g)/2\), \(w:=(q-g)/2\). Then \eqref{eq:BT} is equivalent to the system for a \emph{single} function \(u\):
		\[
		u_x=A(x,y,u):=-\frac1a\sin(u-g),\qquad
		u_y=B(x,y,u):=g_y-a\sin u,
		\]
		with \(q=2u-g\), \(w=u-g\) (indeed, \(w_y=u_y-g_y=-a\sin u\iff(q-g)_y=-2a\sin u\)).
		
		\emph{Compatibility.} The partial derivatives for fixed \(u\) are:
		\[
		A_y=\frac1a\cos(u-g)\,g_y,\quad
		A_u=-\frac1a\cos(u-g),\quad
		B_x=g_{xy}=\sin g,\quad
		B_u=-a\cos u.
		\]
		Then
		\[
		A_y+A_uB
		=\frac1a\cos(u-g)g_y-\frac1a\cos(u-g)(g_y-a\sin u)
		=\cos(u-g)\sin u,
		\]
		\[
		B_x+B_uA=\sin g+\cos u\sin(u-g).
		\]
		The difference equals
		\[
		\cos(u-g)\sin u-\cos u\sin(u-g)-\sin g
		=\sin(u-(u-g))-\sin g=0.
		\]
		Thus
		\begin{equation}
			\tag{K}\label{eq:K}
			A_y+A_uB=B_x+B_uA
		\end{equation}
		identically.
		
		\emph{Construction.} \(A\) and \(B\) are smooth. On the compact set \(W\) we have the explicit bounds \(|A|\le1/a\) and \(|A_u|\le1/a\), so \(A\) is bounded and Lipschitz in \(u\) uniformly in \((x,y)\); by the standard global existence-uniqueness theorem for ODEs, the equation \(u_x=A(x,0,u)\) with initial value \(u(0,0)=(c+g(0,0))/2\) has a unique solution on the whole interval \(x\in[-L,L]\). Then for each \(x\) solve \(u_y=B(x,y,u)\) in \(y\in[-L,L]\) with initial value \(u(x,0)\); here \(|B_u|=a|\cos u|\le a\) and \(g_y\) is bounded on \(W\), so \(B\) is globally Lipschitz in \(u\) and the solution exists on the whole interval. The solution depends smoothly on the parameter \(x\), hence \(u\in C^\infty(W)\).
		
		\emph{Equality \(u_x=A\) everywhere.} Let \(\Phi:=u_x-A(x,y,u)\); \(\Phi(x,0)=0\) by construction. Differentiating \(u_y=B(x,y,u)\) with respect to \(x\), we obtain \(u_{xy}=B_x+B_u u_x\), while \(\partial_y[A(x,y,u)]=A_y+A_uB\). Hence
		\[
		\Phi_y=B_x+B_u u_x-A_y-A_uB
		=B_u\Phi+(B_x+B_uA-A_y-A_uB)=B_u\Phi
		\]
		by \eqref{eq:K}. The linear homogeneous ODE with \(\Phi(x,0)=0\) gives \(\Phi\equiv0\).
		
		\emph{Uniqueness.} Any solution of \eqref{eq:BT} gives a solution of the system for \(u\); by the uniqueness theorem for ODEs it coincides with the constructed one along the axis, and then along the columns.
		
		\emph{\(q\) solves SG.} From the system: \(u_x=-(1/a)\sin w\), \(w_y=-a\sin u\). Then
		\[
		u_{xy}=-\frac1a\cos w\,w_y=\cos w\sin u,\qquad
		w_{yx}=-a\cos u\,u_x=\cos u\sin w,
		\]
		whence \(q_{xy}=u_{xy}+w_{xy}=\sin(u+w)=\sin q\).
	\end{proof}
	
	By induction, all \(\omega_j\in C^\infty(W)\) are uniquely defined and solve SG.
	
	\section{The immersion map \texorpdfstring{$r(\omega)$}{r(omega)}}\label{sec:immersion}
	
	For \(\omega\in C^\infty(W)\), define the matrices (the rows of \(F\) are the vectors \(e_1,e_2,n\)):
	\[
	P(p)=P_0+pJ,\qquad
	P_0=\begin{pmatrix}0&0&0\\0&0&1\\0&-1&0\end{pmatrix},
	\qquad
	J=\begin{pmatrix}0&-1&0\\1&0&0\\0&0&0\end{pmatrix},
	\]
	\[
	Q(\omega)=
	\begin{pmatrix}
		0&0&\sin\omega\\
		0&0&-\cos\omega\\
		-\sin\omega&\cos\omega&0
	\end{pmatrix}.
	\]
	
	\textbf{Definition of \(r(\omega)\).}
	
	1. \emph{Axis.} \(F(\cdot,0)\) solves \(F_x=P(\omega_x(x,0))F\), \(F(0,0)=I\); \(r(x,0):=\int_0^x e_1(\xi,0)\,d\xi\).
	
	2. \emph{Columns.} For each \(x\), the matrix \(F(x,\cdot)\) solves \(F_y=Q(\omega(x,y))F\) with initial value \(F(x,0)\) from step 1; \(r(x,y):=r(x,0)+\int_0^y(\cos\omega\,e_1+\sin\omega\,e_2)\,dt\).
	
	The frame at the origin is common for all \(\omega\): \(F(0,0)=I\), \(r(0,0)=0\). \textbf{On the axis \(\omega\) enters only through \(\omega_x\); in the columns, only through \(\sin\omega\) and \(\cos\omega\).}
	
	\begingroup
	\renewcommand{\thetheorem}{4a}
	\renewcommand{\theHtheorem}{4a}
	\begin{lemma}[norms]\label{lem:4a}
		(a) \(P(\cdot)\) and \(Q(\cdot)\) are skew-symmetric, hence \(F(x,y)\) is orthogonal and \(\|F\|_{\mathrm{op}}=1\). (b) The operator norm of a skew-symmetric \(3\times3\) matrix equals the Euclidean length of its axis vector. Hence
		\[
		\|P(p)\|=\sqrt{1+p^2},\qquad
		\|Q(\omega)\|=1,
		\]
		\[
		\|P(p)-P(p')\|=|p-p'|,\qquad
		\|Q(\omega)-Q(\omega')\|
		=|e^{i\omega}-e^{i\omega'}|
		\le d(\omega-\omega')
		\]
		by \eqref{eq:E3}.
	\end{lemma}
	\endgroup
	
	\begin{proof}
		(a) Since \(P(p)\) and \(Q(\omega)\) are skew-symmetric, the solution of \(F'=MF\) with skew-symmetric \(M\) satisfies
		\[
		(F^\top F)'=F^\top(M^\top+M)F=0.
		\]
		With \(F(0)=I\) this gives \(F^\top F=I\), so \(F\) is orthogonal and \(\|F\|_{\mathrm{op}}=1\).
		
		(b) For a skew-symmetric \(3\times3\) matrix \(M=(m_{ij})\), define its axis vector \(\alpha:=(m_{32},m_{13},m_{21})\). A direct entry-by-entry verification gives \((Mv)_i=(\alpha\times v)_i\) for all \(v\in\mathbb R^3\), hence \(|Mv|\le|\alpha|\,|v|\) with equality when \(v\perp\alpha\); therefore \(\|M\|_{\mathrm{op}}=|\alpha|\).
		For \(P_0=\begin{pmatrix}0&0&0\\0&0&1\\0&-1&0\end{pmatrix}\) this gives \(\alpha_{P_0}=(-1,0,0)\); for \(J\) it gives \(\alpha_J=(0,0,1)\); for \(Q(\omega)\) it gives \(\alpha_{Q(\omega)}=(\cos\omega,\sin\omega,0)\). Since \(P(p)=P_0+pJ\) has axis \(\alpha_{P_0}+p\alpha_J=(-1,0,p)\), we obtain
		\[
		\|P(p)\|=\sqrt{1+p^2},\qquad \|Q(\omega)\|=1.
		\]
		The difference formula \(\|P(p)-P(p')\|=|p-p'|\) follows from linearity in \(p\), and \(\|Q(\omega)-Q(\omega')\|=|e^{i\omega}-e^{i\omega'}|\le d(\omega-\omega')\) follows from \eqref{eq:E3}.
	\end{proof}
	
	\begingroup
	\renewcommand{\thetheorem}{4b}
	\renewcommand{\theHtheorem}{4b}
	\begin{lemma}[orthogonal propagator]\label{lem:4b}
		If \(M(t)\) is skew-symmetric and \(D'=M(t)D+R(t)\), then
		\[
		\|D(t)\|\le \|D(0)\|+\left|\int_0^t\|R(\tau)\|\,d\tau\right|.
		\]
	\end{lemma}
	\endgroup
	
	\begin{proof}
		For a fixed vector \(v\), put \(u(t)=D(t)v\). Then
		\[
		\frac12\frac{d}{dt}\|u\|^2
		=\langle u,Mu\rangle+\langle u,Rv\rangle
		=\langle u,Rv\rangle,
		\qquad
		\Bigl|\frac12\frac{d}{dt}\|u\|^2\Bigr|\le \|u\|\,\|R\|\,\|v\|,
		\]
		because \(\langle u,Mu\rangle=0\) (this gives a two-sided bound, valid for both signs of \(t\)). Hence, for $\epsilon>0$ and the smooth positive function
		$\nu_\epsilon:=(\|u\|^2+\epsilon^2)^{1/2}$ (so that no differentiability issue
		arises at zeros of $u$),
		\[
		|\nu_\epsilon'|=\left|\frac{\langle u,u'\rangle}{\nu_\epsilon}\right|\le\|R\|\,\|v\|.
		\]
		Integrating gives
		$\nu_\epsilon(t)\le\nu_\epsilon(0)+\|v\|\bigl|\int_0^t\|R(\tau)\|\,d\tau\bigr|$, and
		letting $\epsilon\to0$,
		\[
		\|D(t)v\|\le
		\left(\|D(0)\|+\left|\int_0^t\|R(\tau)\|\,d\tau\right|\right)\|v\|.
		\]
		Taking the supremum over \(\|v\|=1\) yields the claim.
	\end{proof}
	
	\begingroup
	\renewcommand{\thetheorem}{4c}
	\renewcommand{\theHtheorem}{4c}
	\begin{lemma}[path independence and geometric meaning]\label{lem:4c}
		Let \(\omega\in C^\infty(W)\) solve \(\omega_{xy}=\sin\omega\). Then throughout \(W\) we have \(F_x=P(\omega_x)F\) and \(r_x=e_1\). Consequently, the pair \((F,r)\) coincides with the solution of the Gauss--Weingarten system of the Chebyshev net
		\[
		r_x=e_1,\qquad r_y=\cos\omega\,e_1+\sin\omega\,e_2,
		\]
		\[
		e_{1x}=-\omega_x e_2,\qquad
		e_{2x}=\omega_x e_1+n,\qquad
		n_x=-e_2,
		\]
		\[
		e_{1y}=\sin\omega\,n,\qquad
		e_{2y}=-\cos\omega\,n,\qquad
		n_y=-\sin\omega\,e_1+\cos\omega\,e_2,
		\]
		and \textbf{does not depend on the integration path}.
	\end{lemma}
	\endgroup
	
	\begin{proof}
		\emph{Zero-curvature condition.} Since \(P=P_0+\omega_xJ\), we have \(P_y=\omega_{xy}J\). Since \(Q=Q(\omega)\) depends on \((x,y)\) only through \(\omega\), we have \(Q_x=\omega_x\,Q'(\omega)\), where
		\[
		Q'(\omega):=\partial_\omega Q(\omega)=
		\begin{pmatrix}
			0&0&\cos\omega\\
			0&0&\sin\omega\\
			-\cos\omega&-\sin\omega&0
		\end{pmatrix}.
		\]
		A direct computation of commutators gives
		\[
		[J,Q(\omega)]=Q'(\omega),\qquad
		[P_0,Q(\omega)]=
		\begin{pmatrix}
			0&\sin\omega&0\\
			-\sin\omega&0&0\\
			0&0&0
		\end{pmatrix}.
		\]
		Hence
		\[
		[P,Q]=[P_0,Q]+\omega_x[J,Q]=[P_0,Q]+\omega_x Q'(\omega),
		\]
		so the terms containing \(\omega_x\) in \(-Q_x+[P,Q]\) cancel:
		\[
		-Q_x+[P,Q]=[P_0,Q].
		\]
		Therefore
		\[
		P_y-Q_x+[P,Q]
		=\omega_{xy}J+[P_0,Q]
		=(\sin\omega-\omega_{xy})
		\begin{pmatrix}
			0&1&0\\
			-1&0&0\\
			0&0&0
		\end{pmatrix}=0.
		\]
		
		\emph{\(F_x=P F\).} Let \(\Psi:=F_x-P(\omega_x)F\). Then \(\Psi(x,0)=0\) by definition. Differentiating \(F_y=QF\) with respect to \(x\):
		\[
		\Psi_y=Q\Psi+(Q_x+QP-P_y-PQ)F=Q\Psi
		\]
		by the zero-curvature condition. The linear homogeneous ODE with \(\Psi(x,0)=0\) gives \(\Psi\equiv0\).
		
		\emph{\(r_x=e_1\).} Let \(\Xi:=r_x-e_1\), \(\Xi(x,0)=0\). Then
		\[
		\Xi_y=\partial_x(\cos\omega\,e_1+\sin\omega\,e_2)-e_{1y}.
		\]
		Substituting \(e_{1x}=-\omega_x e_2\), \(e_{2x}=\omega_x e_1+n\), we obtain
		\[
		\partial_x(\cos\omega\,e_1+\sin\omega\,e_2)=\sin\omega\,n=e_{1y}.
		\]
		Thus \(\Xi_y=0\) and \(\Xi\equiv0\).
		
		Now \(F\) and \(r\) satisfy both systems \(F_x=PF\), \(F_y=QF\), \(r_x=e_1\), \(r_y=\cos\omega\,e_1+\sin\omega\,e_2\) throughout \(W\); the solution of such a compatible system with prescribed value at a point is unique, and one may integrate along any path.
	\end{proof}
	
	Lemma~\ref{lem:4c} applies both to \(\omega_n\) and to \(\mathrm{ref}_n\), because both solve SG (\(-f\) solves SG since \(\sin\) is odd). Therefore the scheme ``axis, then columns'' is a device of the proof, not a choice of path in the definition of the surface.
	
	\begin{remark}[Regularity]\label{rem:regularity}
		\(r_x\times r_y=\sin\omega\,n\), therefore \(r(\omega)\) is an immersion exactly where \(\sin\omega\ne0\). For arbitrary \(c_j\) this is not guaranteed: \(r(\omega)\) is a smooth map, possibly with singular points. The estimates of the theorem do not depend on this.
	\end{remark}
	
	\section{The axis \texorpdfstring{$y=0$}{y=0}}\label{sec:axis}
	
	\setcounter{theorem}{4}
	\begin{lemma}[derivative of the difference on the axis]\label{lem:5}
		Let \(\delta_j:=\omega_j-(-1)^j f\). Then \textbf{throughout the window \(W\)} and for all \(j\ge1\),
		\[
		|\partial_x\delta_j|\le 2\sum_{k\le j}\frac1{a_k}.
		\]
		In particular, \(|\partial_x(\omega_n-\mathrm{ref}_n)|\le2S\) in \(W\).
	\end{lemma}
	
	\begin{proof}
		The \(x\)-row of \eqref{eq:BT} is
		\[
		\partial_x(\omega_j+\omega_{j-1})=-\frac2{a_j}\sin\frac{\omega_j-\omega_{j-1}}2,
		\]
		that is,
		\[
		\partial_x\omega_j=-\partial_x\omega_{j-1}-\frac2{a_j}\sin\frac{\omega_j-\omega_{j-1}}2.
		\]
		Subtracting \((-1)^j\partial_x f\), we obtain
		\[
		\partial_x\delta_j=-\partial_x\delta_{j-1}-\frac2{a_j}\sin\frac{\omega_j-\omega_{j-1}}2.
		\]
		Hence \(|\partial_x\delta_j|\le|\partial_x\delta_{j-1}|+2/a_j\), while \(\delta_0=\omega_0-f=0\).
	\end{proof}
	
	\begin{lemma}[estimate of the frame and position on the axis]\label{lem:6}
		Let \(F_n,F_{\mathrm{ref}}\) be the matrices \(F\) for \(\omega_n\) and \(\mathrm{ref}_n\), and \(D:=F_n-F_{\mathrm{ref}}\). Then for all \(x\in[-L,L]\), with \(S:=\sum1/a_j\),
		\[
		\|D(x,0)\|\le2S|x|,\qquad
		|r(\omega_n)(x,0)-r(\mathrm{ref}_n)(x,0)|\le S x^2.
		\]
	\end{lemma}
	
	\begin{proof}
		On the axis,
		\[
		D_x=P_nD+(P_n-P_{\mathrm{ref}})F_{\mathrm{ref}},\qquad D(0,0)=0,
		\]
		where \(P_n=P(\partial_x\omega_n(x,0))\) is skew-symmetric. By Lemma~\ref{lem:4b}, Lemma~\ref{lem:4a}(b), and Lemma~\ref{lem:5},
		\[
		\|D(x,0)\|\le\int_{I_x}|\partial_x(\omega_n-\mathrm{ref}_n)(\xi,0)|\,d\xi
		\le2S|x|,
		\qquad I_x=[\min(0,x),\max(0,x)].
		\]
		Here \(I_x\) is the actual segment joining the origin to \(x\), including when \(x<0\). Furthermore, \(\partial_x\Delta r\) is the first row of \(D\), and its length is at most \(\|D\|\); hence, using the estimate just proved at every intermediate point \(\xi\),
		\[
		|\Delta r(x,0)|\le\left|\int_0^x 2S|\xi|\,d\xi\right|
		=Sx^2.
		\]
	\end{proof}
	
	The discrepancy of the \textbf{values} \(\omega_n(x,0)-\mathrm{ref}_n(x,0)\) themselves (for instance, nonzero modulo \(2\pi\) for arbitrary \(c_j\) along the whole axis) does not appear here: on the axis the map sees only \(\omega_x\).
	
	\section{Column: pendulum cascade and Lyapunov function}\label{sec:column}
	
	Fix \(x\in[-L,L]\); all functions are functions of \(y\in[-L,L]\), and the prime denotes \(\partial_y\). Let \(\varphi(y):=f(x,y)\) and \(h_j(y):=\omega_j(x,y)\), \(h_0=\varphi\). The \(y\)-row of \eqref{eq:BT} is
	\[
	h_j'=h_{j-1}'-2a_j\sin\frac{h_j+h_{j-1}}2.
	\]
	Introduce \(\hat h_j:=(-1)^j h_j\) (\(\hat h_0=\varphi\)) and
	\[
	z_j:=\frac{\hat h_j-\varphi}{2},\qquad z_0=0,\qquad
	\theta_j:=z_j-z_{j-1}.
	\]
	Then \(z_n=\sum_{k\le n}\theta_k\), and, since \(\mathrm{ref}_n=(-1)^n f\),
	\begin{equation}
		\tag{6.1}\label{eq:6.1}
		\omega_n-\mathrm{ref}_n=(-1)^n(\hat h_n-\varphi)=(-1)^n2z_n.
	\end{equation}
	
	\begin{lemma}[cascade]\label{lem:7}
		For \(j=1,\dots,n\),
		\[
		(z_j+z_{j-1})'=-\varphi'-a_j\sin\theta_j,
		\]
		and therefore
		\[
		\theta_j'=-a_j\sin\theta_j-F_j,\qquad
		F_j:=\varphi'+2z_{j-1}'.
		\]
	\end{lemma}
	
	\begin{proof}
		From \(h_j=(-1)^j\hat h_j\) and \(h_{j-1}=-(-1)^j\hat h_{j-1}\),
		\[
		h_j+h_{j-1}=(-1)^j(\hat h_j-\hat h_{j-1}),\qquad
		h_j-h_{j-1}=(-1)^j(\hat h_j+\hat h_{j-1}).
		\]
		Substituting into the \(y\)-row:
		\[
		(-1)^j(\hat h_j+\hat h_{j-1})'
		=-2a_j\sin\left(\frac{(-1)^j(\hat h_j-\hat h_{j-1})}{2}\right)
		=-2a_j(-1)^j\sin\left(\frac{\hat h_j-\hat h_{j-1}}2\right),
		\]
		whence
		\[
		(\hat h_j+\hat h_{j-1})'=-2a_j\sin\left(\frac{\hat h_j-\hat h_{j-1}}2\right).
		\]
		Since \(\hat h_j=\varphi+2z_j\), we obtain
		\[
		2\varphi'+2(z_j+z_{j-1})'=-2a_j\sin(z_j-z_{j-1}),
		\]
		which is the first equality. The second follows from
		\(\theta_j'=(z_j+z_{j-1})'-2z_{j-1}'\).
	\end{proof}
	
	\begin{lemma}[integral Lyapunov estimate]\label{lem:8}
		Let \(J\) be a compact interval, \(\theta\in C^1(J)\), \(F\in C^0(J)\), \(a>0\), and \(\theta'=-a\sin\theta-F\) on \(J\). Then
		\[
		a\cdot\int_J|\sin\theta|\,dy\le\pi+\int_J|F|\,dy.
		\]
		No assumptions are made on the size of \(F\) relative to \(a\), on the initial angle, or on the orientation of \(J\).
	\end{lemma}
	
	\begin{proof}
		Let \(G(t):=d(t)=\operatorname{dist}(t,2\pi\mathbb Z)\): it is a \(1\)-Lipschitz function with values in \([0,\pi]\); outside the points \(\pi\mathbb Z\) it is differentiable. The function \(\Psi:=G\circ\theta\) is Lipschitz, hence absolutely continuous and differentiable almost everywhere. Consider the set \(E:=\{y\in J:\theta(y)\in\pi\mathbb Z\}\).
		
		\begin{itemize}
			\item If \(y\notin E\), then
			\[
			\Psi'(y)=\operatorname{sgn}(\sin\theta)\cdot\theta'
			=-a|\sin\theta|-\operatorname{sgn}(\sin\theta)\cdot F.
			\]
			\item If \(y\in E\) is a limit point of \(E\), then by continuity and discreteness of \(\pi\mathbb Z\) there exist \(y_k\to y\) with \(\theta(y_k)=\theta(y)\); hence \(\theta'(y)=0\), and from the equation \(F(y)=-\theta'(y)-a\sin\theta(y)=0\). Then \(\Psi\) is differentiable at \(y\) with \(\Psi'(y)=0\), because
			\[
			|\Psi(y+h)-\Psi(y)|\le|\theta(y+h)-\theta(y)|=o(h).
			\]
			The expression \(-a|\sin\theta|-\operatorname{sgn}(\sin\theta)F\) there is also zero (with \(\operatorname{sgn}0:=0\)).
			\item Isolated points of \(E\) form a countable set of measure zero.
		\end{itemize}
		
		Thus almost everywhere
		\[
		\Psi'=-a|\sin\theta|-\sigma F,\qquad
		\sigma:=\operatorname{sgn}(\sin\theta)\in\{-1,0,1\}.
		\]
		Integrating over \(J=[\alpha,\beta]\) (absolute continuity):
		\[
		\Psi(\beta)-\Psi(\alpha)=-a\int|\sin\theta|-\int\sigma F,
		\]
		whence
		\[
		a\int|\sin\theta|=\Psi(\alpha)-\Psi(\beta)-\int\sigma F
		\le\pi+\int|F|,
		\]
		since \(0\le\Psi\le\pi\).
	\end{proof}
	
	\emph{Meaning.} \(d(\theta)\) is a Lyapunov function decreasing at rate \(a|\sin\theta|\) in the absence of forcing; being bounded by the number \(\pi\), it bounds the total ``time away from equilibria'' in both directions in \(y\) at once.
	
	\section{Cascade estimates}\label{sec:cascade}
	
	For fixed \(x\) (integrals over \(y\in[-L,L]\)):
	\[
	T:=\int|\varphi'|\,dy\le T_*,\qquad
	V_k:=\int|z_k'|\,dy,\qquad
	I_k:=\int|\sin\theta_k|\,dy,\qquad
	V_0=0.
	\]
	
	\begin{lemma}[cascade inequalities]\label{lem:9}
		For \(k=1,\dots,n\):
		(I) \(a_kI_k\le\pi+T+2V_{k-1}\);
		(II) \(V_k\le(3^k-1)(T+\pi/2)\);
		(III) \(a_kI_k\le3^{k-1}(2T+\pi)\).
	\end{lemma}
	
	\begin{proof}
		(I) Lemma~\ref{lem:8} for \(\theta_k\), \(a=a_k\), and \(F=F_k\) from Lemma~\ref{lem:7}; here
		\[
		\int|F_k|\le\int|\varphi'|+2\int|z_{k-1}'|=T+2V_{k-1}.
		\]
		(II) From Lemma~\ref{lem:7}:
		\[
		z_k'=-z_{k-1}'-\varphi'-a_k\sin\theta_k,
		\]
		therefore
		\[
		V_k\le V_{k-1}+T+a_kI_k.
		\]
		By Part(I),
		\[
		V_k\le3V_{k-1}+2T+\pi.
		\]
		Induction: \(V_0=0\); if \(V_{k-1}\le(3^{k-1}-1)(T+\pi/2)\), then
		\[
		V_k\le3(3^{k-1}-1)(T+\pi/2)+2(T+\pi/2)
		=(3^k-1)(T+\pi/2).
		\]
		(III) By Parts (I) and (II):
		\[
		a_kI_k\le\pi+T+(3^{k-1}-1)(2T+\pi)
		=3^{k-1}(2T+\pi)-T
		\le3^{k-1}(2T+\pi).
		\]
	\end{proof}
	
	The estimate depends neither on \(a_j\), nor on the initial values \(z_k(0)\), nor on \(x\).
	
	\begin{lemma}[integral estimate on a column]\label{lem:10}
		For each \(x\in[-L,L]\),
		\[
		\Lambda(x):=\int_{-L}^{L}d(\omega_n-\mathrm{ref}_n)(x,y)\,dy
		\le\pi(2T+\pi)\sum_{k\le n}\frac{3^{k-1}}{a_k}
		\le\pi(2T_*+\pi)3^{n-1}S.
		\]
	\end{lemma}
	
	\begin{proof}
		By \eqref{eq:6.1}, the evenness of \(d\), and \eqref{eq:E4},
		\[
		d(\omega_n-\mathrm{ref}_n)=d(2z_n)=2d_\pi(z_n).
		\]
		Since \(z_n=\sum\theta_k\), by \eqref{eq:E1} and \eqref{eq:E2},
		\[
		d_\pi(z_n)\le\sum_k d_\pi(\theta_k)
		\le\frac{\pi}{2}\sum_k|\sin\theta_k|.
		\]
		Therefore
		\[
		\Lambda\le\pi\sum_k I_k
		\le\pi(2T+\pi)\sum_k\frac{3^{k-1}}{a_k}
		\]
		by Lemma~\ref{lem:9}(III); it remains to use \(T\le T_*\) and \(3^{k-1}\le3^{n-1}\).
	\end{proof}
	
	\section{Assembly: error of the map}\label{sec:assembly}
	
	\begin{lemma}\label{lem:11}
		Let \(\Lambda_y(x):=\int d(\omega_n-\mathrm{ref}_n)(x,t)\,dt\) over \(t\) between \(0\) and \(y\) (so that \(\Lambda_y(x)\le\Lambda(x)\)). Then for all \((x,y)\in W\),
		\[
		|r(\omega_n)(x,y)-r(\mathrm{ref}_n)(x,y)|
		\le S x^2+2S|x||y|+(1+|y|)\Lambda_y(x).
		\]
	\end{lemma}
	
	\begin{proof}
		Consider \(y\ge0\) (for \(y<0\) the argument is mirrored). In the column \(x\), denote \(D(y):=F_n(x,y)-F_{\mathrm{ref}}(x,y)\) and \(d(y):=d(\omega_n-\mathrm{ref}_n)(x,y)\).
		
		\emph{Frame.} We have
		\[
		D'=Q(\omega_n)D+(Q(\omega_n)-Q(\mathrm{ref}_n))F_{\mathrm{ref}},
		\]
		the matrix \(Q(\omega_n)\) is skew-symmetric, and by Lemma~\ref{lem:4a}(b) and the orthogonality of \(F_{\mathrm{ref}}\),
		\[
		\|(Q(\omega_n)-Q(\mathrm{ref}_n))F_{\mathrm{ref}}\|\le d(y).
		\]
		Lemma~\ref{lem:4b} and Lemma~\ref{lem:6} give
		\[
		\|D(y)\|\le\|D(0)\|+\int_0^y d(t)\,dt
		\le2S|x|+\Lambda_y(x).
		\]
		
		\emph{Position.} Write \(\Delta r_y=r(\omega_n)_y-r(\mathrm{ref}_n)_y\) and split
		\begin{align*}
			\Delta r_y
			&=\bigl(\cos\omega_n\,e_{1,n}+\sin\omega_n\,e_{2,n}\bigr)
			-\bigl(\cos\omega_{\mathrm{ref}}\,e_{1,\mathrm{ref}}+\sin\omega_{\mathrm{ref}}\,e_{2,\mathrm{ref}}\bigr)\\
			&=(\cos\omega_n-\cos\omega_{\mathrm{ref}})\,e_{1,n}
			+(\sin\omega_n-\sin\omega_{\mathrm{ref}})\,e_{2,n}\\
			&\quad+\cos\omega_{\mathrm{ref}}\,(e_{1,n}-e_{1,\mathrm{ref}})
			+\sin\omega_{\mathrm{ref}}\,(e_{2,n}-e_{2,\mathrm{ref}}),
		\end{align*}
		where \(e_{i,n}:=e_i(\omega_n)\), \(e_{i,\mathrm{ref}}:=e_i(\mathrm{ref}_n)\). The first two terms, expanded in the orthonormal pair \((e_{1,n},e_{2,n})\), have norm
		\[
		\bigl((\cos\omega_n-\cos\omega_{\mathrm{ref}})^2+(\sin\omega_n-\sin\omega_{\mathrm{ref}})^2\bigr)^{1/2}
		=|e^{i\omega_n}-e^{i\omega_{\mathrm{ref}}}|\le d(y)
		\]
		by \eqref{eq:E3}. The last two terms equal the row \((\cos\omega_{\mathrm{ref}},\sin\omega_{\mathrm{ref}},0)\) acting on the matrix \(D(y)=F_n(x,y)-F_{\mathrm{ref}}(x,y)\), whose norm is at most \(|(\cos\omega_{\mathrm{ref}},\sin\omega_{\mathrm{ref}},0)|\cdot\|D(y)\|=\|D(y)\|\). Hence \(|\Delta r_y|\le d(y)+\|D(y)\|\).
		
		\emph{Conclusion.} Integrating over \(t\in[0,y]\) and using Lemma~\ref{lem:6} for \(|\Delta r(x,0)|\):
		\[
		|\Delta r(x,y)|
		\le|\Delta r(x,0)|+\int_0^y(d+\|D\|)\,dt
		\le Sx^2+\Lambda_y+2S|x|y+\int_0^y\Lambda_t\,dt
		\le Sx^2+2S|x||y|+(1+|y|)\Lambda_y(x),
		\]
		since \(\Lambda_t\) is nondecreasing in \(t\), and therefore \(\int_0^y\Lambda_t\,dt\le y\Lambda_y\).
	\end{proof}
	
	\section{Proofs of Theorem~\ref{thm:main} and Corollary~\ref{cor:amsler}}\label{sec:proofs}
	
	\textbf{Theorem~\ref{thm:main}.} For \(|x|,|y|\le L\), we have
	\[
	Sx^2+2S|x||y|\le3L^2S,
	\]
	and, by Lemma~\ref{lem:10},
	\[
	(1+|y|)\Lambda_y(x)\le(1+L)\Lambda(x)
	\le(1+L)\pi(2T_*+\pi)3^{n-1}S.
	\]
	Substituting into Lemma~\ref{lem:11} and taking the supremum over \(W\):
	\[
	\|r(\omega_n)-r(\mathrm{ref}_n)\|_{L^\infty(W)}
	\le[3L^2+(1+L)\pi(2T_*+\pi)3^{n-1}]S=K_nS.
	\]
	\(\square\)
	
	There is no case distinction according to the size of \(S\): Lemmas~\ref{lem:6}, \ref{lem:10}, and \ref{lem:11} hold for all data, and no Gronwall estimates are used in them.
	
	\textbf{Corollary~\ref{cor:amsler} (Amsler).} Let \(Y\in C^\infty(\mathbb R)\), \((uY')'=\sin Y\), \(Y(0)=\pi s\).
	
	\begin{itemize}
		\item \emph{\(|Y'|\le1\).} Since \(Y\in C^\infty(\mathbb R)\), \(Y'\) is bounded in a neighborhood of \(0\), so \(uY'(u)\to0\) as \(u\to0\). Integrating \((uY')'=\sin Y\) from \(0\) to \(u\), we obtain
		\[
		uY'(u)=\int_0^u\sin Y,
		\]
		whence \(|uY'(u)|\le|u|\), and \(|Y'|\le1\).
		
		\item \emph{\(f(x,y):=Y(xy)\) solves SG.} \(\partial_x f=yY'(xy)\), and \(\partial_y\) of this expression equals
		\[
		Y'(u)+uY''(u)=(uY')'=\sin Y(u),\qquad u=xy.
		\]
		
		\item \emph{\(T_*\le2L^2\).} \(|\partial_y f|=|x|\cdot|Y'(xy)|\le L\), and the length of the integration interval is \(2L\).
	\end{itemize}
	
	Applying Theorem~\ref{thm:main} with this \(f\):
	\[
	\|\Delta r\|\le[3L^2+(1+L)\pi(4L^2+\pi)3^{n-1}]S.
	\]
	\(\square\)
	
	\section{Remarks}\label{sec:remarks}
	
	\begin{remark}[Sharpness in the sup-norm and integral form]\label{rem:sharp}
		\(\sup d(\omega_n-\mathrm{ref}_n)\) can reach \(\pi\) in thin layers if the initial data of the columns are far from the reference; the theorem needs only the integral \(\Lambda(x)=\int d\,dy\), and it is small regardless of the number and location of such layers. The passage from the pointwise norm to the integral is the essence of the method.
	\end{remark}
	
	\begin{remark}[Axial constants]\label{rem:axial}
		The difference of the values \(\omega_n(x,0)-\mathrm{ref}_n(x,0)\), generated by the constants \(c_j\), is not seen by the map on the axis (Lemma~\ref{lem:6}: only \(\omega_x\) occurs there) and enters the columns as the initial data of Lemma~\ref{lem:8}, whose contribution to the right-hand side does not exceed \(\pi\), that is, \(O(1/a)\) in the final normalization. Therefore the constants \(c_j\) are absent from the estimate.
	\end{remark}
	
	\begin{remark}[Choice of the integration path as optimal control]\label{rem:path}
		The difference \(\Delta r\) does not depend on the path (Lemma~\ref{lem:4c})---the path is a free parameter \emph{of the proof}: it determines only the tightness of the upper bound. For a monotone path \(\gamma\), a sign-safe upper-bound functional is
		\[
		F[\gamma]=S x^2\ \text{(independent of the path)}
		+\int2S\,|x(t)|\,|\dot y|\,dt
		+\int D_d(t)(|\dot x|+|\dot y|)\,dt
		+\int d\,|\dot y|\,dt,
		\]
		where, for a monotone path \(\gamma(t)=(x(t),y(t))\), \(t\in[0,1]\), the accumulated \(d\)-contribution is \[D_d(t)=\int_0^t d\bigl(\omega_n-\mathrm{ref}_n\bigr)\bigl(\gamma(s)\bigr)\,|\dot y(s)|\,ds;\] only the vertical component of the motion contributes, because by Lemma~\ref{lem:4c} \(|\partial_x\Delta r|=\|\text{first row of }D\|\le\|D\|\) carries no standalone \(d\)-term, while \(|\partial_y\Delta r|\le d(\omega_n-\mathrm{ref}_n)+\|D\|\). For seeds for which \(T(x)=\int|f_y(x,\cdot)|\) is minimal on the vertical (for example, for the Amsler seed \(T(0)=0\), since \(f_y(0,y)=xY'(xy)|_{x=0}=0\)), a particularly effective path is \((0,0)\to(0,y)\to(x,y)\); it gives
		\[
		|\Delta r(x,y)|\le S x^2+(1+|x|+|y|)\Lambda(0)
		\]
		and the estimate \(K'_n=L^2+(1+2L)\pi^2 3^{n-1}\) (for \(\Lambda(0)\le\pi^2 3^{n-1}S\)).
		\emph{Proof.} By Lemma~\ref{lem:4c}, $F_x=P(\omega_x)F$ holds throughout $W$ for both
		$\omega_n$ and $\mathrm{ref}_n$. On $x=0$ we have $D(0,0)=0$, so Lemma~\ref{lem:4b}
		gives $\|D(0,t)\|\le\Lambda(0)$ and, as in the proof of Lemma~\ref{lem:11},
		$|\Delta r(0,y)|\le\int_0^{|y|}(d+\|D\|)\,dt\le(1+|y|)\Lambda(0)$; here the integral is taken along the actual vertical segment $\{(0,t):\ t\text{ between }0\text{ and }y\}$ of the chosen path (parametrized by the second coordinate), and the bound is direction-independent because $\Lambda(0)$ integrates $d$ over the full column. Along the
		horizontal segment at height $y$, $D_x=P_nD+(P_n-P_{\mathrm{ref}})F_{\mathrm{ref}}$ and
		Lemma~\ref{lem:5} (valid throughout $W$) give
		$\|D(x,y)\|\le\|D(0,y)\|+2S|x|\le\Lambda(0)+2S|x|$; since $\partial_x\Delta r$ is the
		first row of $D$, $|\Delta r(x,y)|\le|\Delta r(0,y)|+|x|\Lambda(0)+Sx^2$. Finally
		$\Lambda(0)\le\pi(2T_0+\pi)3^{n-1}S$ by Lemma~\ref{lem:10} at $x=0$, where $T_0:=\int_{-L}^{L}|f_y(0,y)|\,dy$ ($T_0=0$ for the Amsler seed, which gives $\Lambda(0)\le\pi^23^{n-1}S$). Hence, for every seed, $\|r(\omega_n)-r(\mathrm{ref}_n)\|_\infty\le\widetilde K_nS$ with $\widetilde K_n=L^2+(1+2L)\pi(2T_0+\pi)3^{n-1}$, and together with Theorem~\ref{thm:main} the error is at most $\min\{K_n,\widetilde K_n\}\,S$; neither constant is uniformly smaller. The base \(3^{n-1}\) does not depend on the choice of path---this is a structural limitation of the cascade technique (Lemma~\ref{lem:9}(II)). For a general seed, minimization of \(F[\gamma]\) is a substantial open problem (a possible formulation is in terms of Hamilton--Jacobi--Bellman for a functional with memory).
	\end{remark}
	
	\begin{remark}[Limitations of the result]
		\label{rem:limits}
		(a) The constant \(3^{n-1}\) has not been optimized; uniformity in \(n\) is not claimed.
		However, the order \(1/a\) is sharp for every fixed \(n\):
		Corollary~\ref{cor:sharp-all-n} exhibits a one-parameter family
		($f\equiv0$, $c_j=\pi$, $a_j=s^{-j}$) along which the immersion error is
		bounded below by $c_n\sum_j 1/a_j$ with $c_n=c_0/4^{\,n-1}>0$. The constant
		$c_n$ is exponentially small in $n$, so this does not give uniformity in \(n\).\\
		(b) The immersions are normalized by a common frame at the origin; the estimate compares the maps under \emph{the same} frame at the origin.\\
		(c) \(r(\omega)\) is an immersion only when \(\sin\omega\ne0\) (see Remark~\ref{rem:regularity}); the estimate remains valid through singular points.\\
		(d) The window \(W\) is compact; the explicit constant is polynomial in \(L\) and \(T_*\), while the dependence of \(T_*\) on \(L\) is seed-dependent.\\
		(e) The statement is real: for complex parameters \(a_j\) the geometry has a different character (poles of complex solutions appear), and the theorem is not formulated outside the real case.
	\end{remark}
	
	\section{Dependence on the seed and on the B\"acklund parameters:
		smoothness, limits, and the infinitesimal regime}
	\label{sec:smooth}
	
	Throughout this section $n\ge1$ is fixed, $W=[-L,L]^2$, and
	\[
	\mathcal S:=\{f\in C^\infty(W):\ f_{xy}=\sin f\ \text{in}\ W\}.
	\]
	Theorem~\ref{thm:main} describes the limit of $r(\omega_n)$ as \emph{all} parameters $a_j$ tend to infinity, uniformly in the normalization constants $c_j$. Here we study the dependence of the immersions on the data systematically: smooth dependence on the seed and on $(a_j,c_j)$ at finite parameters (\S\ref{sec:smooth-finite}); the total limit $a_j\to\infty$ and its first-order (infinitesimal) structure (\S\ref{sec:smooth-infty}); one-step asymptotics outside the boundary layer (\S\ref{sec:smooth-layer}); the orientation-reversal symmetry and the optimal topology of the total limit (\S\ref{sec:S-limit}); the remaining limits---in the constants $c_j$ (\S\ref{sec:smooth-other}) and in $a_j\to0$ (\S\ref{sec:S-zero}); mixed limits with finite intermediate steps (\S\ref{sec:S-mixed}, Theorem~\ref{thm:S-mixed-full}); partial limits along arbitrary index sets and the closed orthant (\S\ref{sec:S-partial}), including the partial limits $a_j\to0$ (Corollary~\ref{cor:S-zero-partial}) and the stratified Lipschitz structure at the faces (Corollary~\ref{cor:S-lipschitz}); and unbounded seed data (\S\ref{sec:smooth-other}). As everywhere in the paper, all statements are
	analytic; the numerical illustrations of \S\ref{sec:numerics} are not used.
	
	\medskip\noindent\textbf{Convention.} Maps defined on the Fr\'echet spaces $C^\infty(W)$, $\mathcal D$, $\mathcal S$ are called $C^\infty$ if their compositions with all $C^\infty$ finite-dimensional families are $C^\infty$ (jointly in $(x,y,p)$); continuity is understood in the Fr\'echet topology. Banach-space statements (implicit function theorem, Gronwall) are applied to the $C^k$-norms, $k<\infty$.
	
	\subsection{The Goursat parametrization of the seed}
	\label{sec:smooth-goursat}
	
	Every $f\in\mathcal S$ is determined by its \emph{characteristic data}
	\[
	\alpha(x):=f(x,0),\qquad \beta(y):=f(0,y),\qquad \alpha(0)=\beta(0),
	\]
	and conversely, arbitrary $\alpha,\beta\in C^\infty([-L,L])$ with $\alpha(0)=\beta(0)$ determine a unique element of $\mathcal S$ (this is the Goursat problem for the sine-Gordon equation; Lemma~\ref{lem:sg-goursat-smooth} below). We therefore introduce the data space
	\[
	\mathcal D:=\{(\alpha,\beta)\in C^\infty([-L,L])^2:\ \alpha(0)=\beta(0)\}
	\]
	(a closed affine subspace of the Fr\'echet space
	$C^\infty([-L,L])^2$) and the \emph{solution map}
	\[
	\Psi\colon\mathcal D\to\mathcal S,\qquad \Psi(\alpha,\beta):=f .
	\]
	By ``a $C^\infty$ \emph{family of seeds}'' $p\mapsto g_p$ ($p$ in an open set $P\subset\mathbb R^m$) we mean a map such that $g_p\in\mathcal S$ for all $p$ and all parameter derivatives exist and are continuous as maps into $C^k(W)$ for every $k$; this is equivalent to joint smoothness of $(x,y,p)\mapsto g_p(x,y)$.
	
	\begin{lemma}[smooth dependence for first-order systems]
		\label{lem:goursat-smooth}
		Let $A,B\colon W\times\mathbb R\times P\to\mathbb R$ be $C^\infty$ jointly
		($P\subset\mathbb R^m$ open), let $u_0\colon P\to\mathbb R$ be $C^\infty$, and
		assume that for each $p$ in a neighbourhood of $p_0$ the system
		\[
		u_x=A(x,y,u,p),\qquad u_y=B(x,y,u,p),\qquad u(0,0)=u_0(p)
		\]
		has a solution $u(\cdot,\cdot\,;p)\in C^\infty(W)$. (This holds, for instance, if $A,B$ satisfy the compatibility identity $A_y+A_uB=B_x+B_uA$ and $|A|$, $|A_u|$, $|B_u|$ are bounded on $W\times\mathbb R\times\{|p-p_0|\le1\}$: then the axis ODE in $x$ and the column ODEs in $y$ have global solutions, and the argument of Lemma~\ref{lem:bt} ($\Phi:=u_x-A$ solves $\Phi_y=B_u\Phi$, $\Phi(x,0)=0$) gives $u_x=A$ on all of $W$. For the systems of Lemma~\ref{lem:bt-smooth} these conditions hold.) Then $(x,y,p)\mapsto u(x,y;p)$ is $C^\infty$ jointly; in particular $p\mapsto u(\cdot,\cdot\,;p)$ is a $C^\infty$ family in the sense above. For any direction $\dot p$, the first variation $U:=\partial_p u\cdot\dot p$ solves the linear system
		\[
		U_x=A_u\,U+A_p\dot p,\qquad
		U_y=B_u\,U+B_p\dot p,\qquad
		U(0,0)=u_0'(p)\dot p,
		\]
		and higher variations are obtained by differentiating this linear system.
	\end{lemma}
	
	\begin{proof}
		Along the axis $y=0$ the function $u(\cdot,0;p)$ solves the ODE $u_x=A(x,0,u,p)$ with initial value $u_0(p)$; the right-hand side is $C^\infty$ in $(x,u,p)$, so the classical theorem on smooth dependence of ODE solutions on parameters and data gives $u(x,0;p)$ jointly $C^\infty$ in $(x,p)$. For fixed $x$, the column function $u(x,\cdot\,;p)$ solves $u_y=B(x,y,u,p)$ with initial value $u(x,0;p)$, now with the pair $(x,p)$ as parameter; the same classical theorem gives $u(x,y;p)$ jointly $C^\infty$ in $(x,y,p)$. Differentiating the two ODEs in $p$ yields the stated linear system for $U$ (on the axis first, then in the columns), and iteration yields all higher variations.
	\end{proof}
	
	\begin{lemma}[smooth dependence of the seed on the characteristic data]
		\label{lem:sg-goursat-smooth}
		The map $\Psi\colon\mathcal D\to\mathcal S$ is a well-defined bijection and is $C^\infty$ in the $C^\infty$-topologies. The first variation $h:=\delta f$ in the direction $(\delta\alpha,\delta\beta)$ solves the linear Goursat problem
		\begin{equation}\label{eq:smooth-var}
			h_{xy}=\cos f\cdot h,\qquad
			h(x,0)=\delta\alpha(x),\qquad h(0,y)=\delta\beta(y),
		\end{equation}
		and higher variations are obtained by differentiating \eqref{eq:smooth-var}.
	\end{lemma}
	
	\begin{proof}
		\emph{Step 1: a Volterra estimate (no smallness of $L$ is needed).}
		For $\phi,h\in C^0(W)$ with $|\phi|\le1$ put $(\mathcal V_\phi h)(x,y):=\int_0^x\!\!\int_0^y\phi\,h\,dt\,ds$ (oriented integrals). By induction on $m$, $|(\mathcal V_\phi^mh)(x,y)|\le\frac{|xy|^m}{(m!)^2}\|h\|_{C^0(W)}$; the induction step is $\int_0^{|x|}\!\int_0^{|y|}\frac{(st)^{m-1}}{((m-1)!)^2}\,dt\,ds=\frac{|xy|^m}{(m!)^2}$. Hence $\|\mathcal V_\phi^m\|\le L^{2m}/(m!)^2$, the Neumann series converges, and $\mathrm{Id}-\mathcal V_\phi$ is invertible on $C^0(W)$ with $\|(\mathrm{Id}-\mathcal V_\phi)^{-1}\|\le\sum_mL^{2m}/(m!)^2\le e^{2L}$, for every $L>0$.
		
		\emph{Step 2: existence, uniqueness and regularity on all of $W$.}
		Put $h_0(x,y):=\alpha(x)+\beta(y)-\alpha(0)$ and $T(f):=h_0+\int_0^x\!\!\int_0^y\sin f\,dt\,ds$ on $C^0(W)$. Since $|\sin a-\sin b|\le|a-b|$, the same induction gives $|(T^mf_1-T^mf_2)(x,y)|\le\frac{|xy|^m}{(m!)^2}\|f_1-f_2\|_{C^0(W)}$, so $T^m$ is a contraction for $m$ large and $T$ has exactly one fixed point $f\in C^0(W)$; it satisfies $f(x,0)=\alpha(x)$, $f(0,y)=\beta(y)$. \emph{Regularity.} The operator $\iint\colon C^k(W)\to C^{k+1}(W)$ is bounded: for $i,j\ge1$, $\partial_x^i\partial_y^j\iint g=\partial_x^{i-1}\partial_y^{j-1}g$, and $\partial_x^i\iint g=\int_0^y\partial_x^{i-1}g\,dt$ (similarly in $y$) exist and are continuous for $i\le k+1$. (In general $\iint g$ is \emph{not} $C^{k+2}$.) From $f=h_0+\iint\sin f$: $f\in C^k\Rightarrow f\in C^{k+1}$, hence $f\in C^\infty(W)$ and $f_{xy}=\sin f$, i.e.\ $f\in\mathcal S$. Conversely, if $f\in\mathcal S$ has characteristic data $(\alpha,\beta)$, integrating $f_{xy}=\sin f$ over the rectangle with corners $(0,0)$, $(x,y)$ gives $f=h_0+\iint\sin f$, so $f$ is that fixed point. Thus $\Psi\colon\mathcal D\to\mathcal S$ is a well-defined bijection.
		
		\emph{Step 3: smooth dependence in $C^0$.} Let $\Phi\colon C^0(W)\times C^0(W)\to C^0(W)$, $\Phi(f,h_0):=f-h_0-\iint\sin f$. It is $C^\infty$ (the Nemytskii operator $\sin$ is $C^\infty$ on the Banach space $C^0$, and $\iint$ is bounded linear), and $D_f\Phi(f,h_0)=\mathrm{Id}-\mathcal V_{\cos f}$ is invertible by Step~1. By the implicit function theorem in Banach spaces and the global uniqueness of Step~2, $h_0\mapsto f$ is a $C^\infty$ map $C^0(W)\to C^0(W)$. The map $(\alpha,\beta)\mapsto h_0$ is linear and continuous from $\mathcal D$ into $C^k(W)$ for every $k$. (Smoothness on the Fr\'echet space $\mathcal D$ is understood, as throughout this section, along $C^\infty$ finite-dimensional families $p\mapsto(\alpha_p,\beta_p)$; all maps below are compositions of continuous linear maps with $C^\infty$ maps between Banach spaces, so this is automatic.)
		
		\emph{Step 4: bootstrap in $C^k$.} We claim: for every $k$, the map $(\alpha,\beta)\mapsto f(\alpha,\beta)$ is $C^\infty$ into $C^k(W)$. For $k=0$ this is Step~3. If it holds for $k$, then $(\alpha,\beta)\mapsto\sin f$ is $C^\infty$ into $C^k(W)$ ($\sin\colon C^k\to C^k$ is $C^\infty$, $C^k(W)$ being a Banach algebra), $\iint\colon C^k\to C^{k+1}$ is bounded linear and $h_0$ is linear and continuous into $C^{k+1}(W)$; the identity $f=h_0+\iint\sin f$ gives the claim for $k+1$.
		
		\emph{Step 5: variational equation.} Differentiating $f=h_0+\iint\sin f$ in the direction $(\delta\alpha,\delta\beta)$ gives
		\[
		h=\delta\alpha(x)+\delta\beta(y)-\delta\alpha(0)
		+\int_0^x\!\!\int_0^y\cos f\cdot h,
		\]
		whence $h_{xy}=\cos f\cdot h$, $h(x,0)=\delta\alpha(x)$, $h(0,y)=\delta\beta(y)$. The linear problem has a unique solution by Step~1 ($\mathrm{Id}-\mathcal V_{\cos f}$ is invertible), and higher variations follow by iteration.
	\end{proof}
	
	\subsection{Smooth dependence at finite parameters}
	\label{sec:smooth-finite}
	
	\begin{lemma}[smooth dependence of one B\"acklund step]
		\label{lem:bt-smooth}
		Let $P\subset\mathbb R^m$ be open, let $a\colon P\to(0,\infty)$ and $c\colon P\to\mathbb R$ be $C^\infty$, and let $p\mapsto g_p$ be a $C^\infty$ family of seeds in $\mathcal S$. Let $q_p\in C^\infty(W)$ solve \eqref{eq:BT} with parameter $a(p)$ and seed $g_p$, normalized by $q_p(0,0)=c(p)$ (existence and uniqueness: Lemma~\ref{lem:bt}; note that the seed must solve the sine-Gordon equation, otherwise the construction of Lemma~\ref{lem:bt} is not available). Then $p\mapsto q_p$ is a $C^\infty$ family of seeds. Writing $q$, $g$, $a$, $c$ for the values at a fixed $p$ and considering a direction $\dot p$ with $\dot a$, $\dot c$, $h:=\delta g$ (so that $h_{xy}=\cos g\cdot h$ by Lemma~\ref{lem:sg-goursat-smooth}), the first variation $V:=\delta q$ solves:
		\begin{itemize}
			\item for the variation in $a$ (with $\delta g=0$, $\delta c=0$):
			\[
			V_x=\frac{2}{a^2}\sin\frac{q-g}{2}
			-\frac1a\cos\frac{q-g}{2}\,V,
			\qquad
			V_y=-2\sin\frac{q+g}{2}-a\cos\frac{q+g}{2}\,V,
			\qquad V(0,0)=0;
			\]
			\item for the variation in $c$ (with $\delta g=0$, $\delta a=0$):
			\[
			V_x=-\frac1a\cos\frac{q-g}{2}\,V,
			\qquad
			V_y=-a\cos\frac{q+g}{2}\,V,
			\qquad V(0,0)=\delta c;
			\]
			\item for the variation in the seed:
			\[
			V_x=-h_x-\frac1a\cos\frac{q-g}{2}\,(V-h),
			\qquad
			V_y=h_y-a\cos\frac{q+g}{2}\,(V+h),
			\qquad V(0,0)=0.
			\]
		\end{itemize}
		Higher variations are obtained by differentiating these linear systems.
	\end{lemma}
	
	\begin{proof}
		By Lemma~\ref{lem:bt}, $q_p=2u_p-g_p$, where $u_p$ solves
		\[
		u_x=-\frac1{a}\sin(u-g),\qquad
		u_y=g_y-a\sin u,\qquad
		u(0,0)=\frac{c+g(0,0)}2 .
		\]
		The right-hand sides are $C^\infty$ in $(x,y,u,p)$ jointly: in $u$ and $p$ through $a,c$, and in $(x,y,p)$ through $g_p$ and $g_{p,y}$, which are jointly $C^\infty$ by the definition of a smooth family (and, for the seed itself, by Lemma~\ref{lem:sg-goursat-smooth}). Lemma~\ref{lem:goursat-smooth} then gives that $u_p$, hence $q_p=2u_p-g_p$, is a $C^\infty$ family.
		
		For the variation systems, let $U:=\delta u$; then $V=2U-h$ and, from
		$u_x=-(1/a)\sin(u-g)$, $u_y=g_y-a\sin u$:
		\emph{variation in $a$} ($h=0$, $U=V/2$):
		\[
		U_x=\frac1{a^2}\sin(u-g)-\frac1a\cos(u-g)\,U,\qquad
		U_y=-\sin u-a\cos u\,U,\qquad U(0,0)=0,
		\]
		and multiplying by $2$ gives the first displayed system (use $u-g=(q-g)/2$, $u=(q+g)/2$). \emph{variation in $c$}: $U(0,0)=\delta c/2$ and $U_x=-(1/a)\cos(u-g)U$, $U_y=-a\cos u\,U$; since $V=2U$, the second displayed system follows. \emph{variation in the seed}: from $\delta(u_x)=-(1/a)\cos(u-g)(U-h)$ and $\delta(u_y)=h_y-a\cos u\,U$ we get
		\[
		U_x=-\frac1a\cos\frac{q-g}{2}\,(U-h),\qquad
		U_y=h_y-a\cos\frac{q+g}{2}\,U,
		\]
		and substituting $U=(V+h)/2$ gives $V_x=-h_x-\frac1a\cos\frac{q-g}{2}(V-h)$ and $V_y=h_y-a\cos\frac{q+g}{2}(V+h)$.
	\end{proof}
	
	\begin{lemma}[smooth dependence of the immersion]
		\label{lem:immersion-smooth}
		For $\omega\in C^\infty(W)$ let $(F(\omega),r(\omega))$ be constructed as in \S\ref{sec:immersion} (axis, then columns). Then $\omega\mapsto(F(\omega),r(\omega))$ is $C^\infty$ from $C^\infty(W)$ to $C^\infty(W,\mathrm{SO}(3))\times C^\infty(W,\mathbb R^3)$ in the sense that it is $C^\infty$ into every $C^k$. For a $C^\infty$ family $t\mapsto\omega(t)$ with $\eta=\partial_t\omega$, the variations $D=\partial_tF$, $V=\partial_t r$ satisfy, on the axis,
		\[
		D_x=P(\omega_x)D+\eta_x\,J\,F,\qquad V_x=\text{first row of }D,
		\]
		and, in the columns,
		\[
		D_y=Q(\omega)D+Q'(\omega)\eta F,
		\qquad
		V_y=-\eta\sin\omega\,e_1+\eta\cos\omega\,e_2
		+\cos\omega\,D_{1\cdot}+\sin\omega\,D_{2\cdot},
		\]
		where $D_{i\cdot}$ is the $i$-th row of $D$. If $\omega\in\mathcal S$, then by Lemma~\ref{lem:4c} also $F_x=P(\omega_x)F$ holds throughout $W$, and the full Gauss--Weingarten system is available.
	\end{lemma}
	
	\begin{proof}
		On the axis, $F(\cdot,0)$ solves $F_x=P(\omega_x(x,0))F$ with $F(0,0)=I$; the coefficient depends continuously (in every $C^k([-L,L])$) on $\omega_x(\cdot,0)$, which depends continuously on $\omega\in C^{k+1}(W)$. Smooth dependence of ODE solutions on the coefficient function (a $C^\infty$ map into the space of continuous matrix functions) gives that $\omega\mapsto F(\cdot,0)$ is $C^\infty$ into every $C^k$. In the columns, $F(x,\cdot)$ solves $F_y=Q(\omega(x,y))F$ with initial value $F(x,0)$; treating $x$ as a parameter and using the smooth dependence already established gives $F$ jointly, and $r$ follows by integrating the $C^\infty$-in-$(\omega,F)$ integrands $e_1$ and $\cos\omega\,e_1+\sin\omega\,e_2$. Differentiating in $t$ yields the stated systems ($P$ is affine in $p$, $Q'$ is as in the proof of Lemma~\ref{lem:4c}, and $\partial_t r_y$ uses $\partial_t\cos\omega=-\eta\sin\omega$, $\partial_t\sin\omega=\eta\cos\omega$ together with $\partial_t e_i=D_{i\cdot}$). Iteration gives all higher variations.
	\end{proof}
	
	The next lemma quantifies the continuity of the immersion in $\omega$ by the same cumulative (Gronwall-free) technique as in Lemmas~\ref{lem:6}--\ref{lem:11}.
	
	\begin{lemma}[quantitative continuity of the immersion]
		\label{lem:immersion-continuity}
		Let $\omega\in\mathcal S$ and $\omega+\eta\in\mathcal S$,
		$\eta\in C^\infty(W)$. Put
		\[
		A(x):=\int_{\min(0,x)}^{\max(0,x)}|\eta_\xi(\xi,0)|\,d\xi,
		\qquad
		B(x,y):=\int_{\min(0,y)}^{\max(0,y)}|\eta(x,t)|\,dt .
		\]
		Then for all $(x,y)\in W$,
		\[
		|r(\omega+\eta)(x,y)-r(\omega)(x,y)|
		\;\le\;
		\int_{\min(0,x)}^{\max(0,x)}\!\!A(\xi)\,d\xi
		\;+\;B(x,y)\;+\;|y|\,\bigl(A(x)+B(x,y)\bigr).
		\]
	\end{lemma}
	
	\begin{proof}
		Let $F,\tilde F$ be the frames of $\omega$ and $\omega+\eta$ and $D:=\tilde F-F$, $\Delta r:=r(\omega+\eta)-r(\omega)$.
		
		\emph{Axis.} On $y=0$, $D_x=P(\omega_x)D+\bigl(P(\tilde\omega_x)-P(\omega_x)\bigr)\tilde F$; $P(\omega_x)$ is skew-symmetric and, by Lemma~\ref{lem:4a}(b), $\|P(\tilde\omega_x)-P(\omega_x)\|=|\eta_x|$. Since $D(0,0)=0$, Lemma~\ref{lem:4b} gives $\|D(x,0)\|\le A(x)$, with $A(x)$ accumulated along the actual segment from $0$ to $x$. As $\partial_x\Delta r$ is the first row of $D$,
		\[
		|\Delta r(x,0)|\le\int_{\min(0,x)}^{\max(0,x)}\|D(\xi,0)\|\,d\xi
		\le\int_{\min(0,x)}^{\max(0,x)}A(\xi)\,d\xi.
		\]
		
		\emph{Columns.} For fixed $x$,
		\[
		D_y=Q(\tilde\omega)D+\bigl(Q(\tilde\omega)-Q(\omega)\bigr)F,
		\]
		$Q(\tilde\omega)$ is skew-symmetric, and by Lemma~\ref{lem:4a}(b) and \eqref{eq:E3}, $\|Q(\tilde\omega)-Q(\omega)\|\le d(\eta)\le|\eta|$. Lemma~\ref{lem:4b} therefore gives $\|D(x,y)\|\le A(x)+B(x,y)$. For the position, decompose as in the proof of Lemma~\ref{lem:11}:
		\[
		\Delta r_y
		=(\cos\tilde\omega-\cos\omega)\,\tilde e_1
		+(\sin\tilde\omega-\sin\omega)\,\tilde e_2
		+\cos\omega\,D_{1\cdot}+\sin\omega\,D_{2\cdot},
		\]
		where the first two terms have norm $|e^{i\tilde\omega}-e^{i\omega}|\le|\eta|$ and the last two are bounded by $\|D\|$. Hence $|\Delta r_y|\le|\eta|+\|D\|$. Integrating along the actual segment from $0$ to $y$ (with the same absolute-value estimate when $y<0$) yields
		\[
		\begin{aligned}
			|\Delta r(x,y)|
			&\le|\Delta r(x,0)|+\int_{\min(0,y)}^{\max(0,y)}\bigl(|\eta|+\|D\|\bigr)\,dt\\
			&\le\int_{\min(0,x)}^{\max(0,x)}A(\xi)\,d\xi
			+B(x,y)+|y|\bigl(A(x)+B(x,y)\bigr),
		\end{aligned}
		\]
		because $B(x,t)$ is nondecreasing along the segment from $0$ to $y$.
	\end{proof}
	
	\begin{theorem}[smooth dependence for finite parameters]
		\label{thm:smooth-finite}
		Fix $n$. Let $P\subset\mathbb R^m$ be open, let $a\colon P\to(0,\infty)^n$ and $c\colon P\to\mathbb R^n$ be $C^\infty$, and let $\alpha_p,\beta_p$ be such that $(x,p)\mapsto\alpha_p(x)$ and $(y,p)\mapsto\beta_p(y)$ are jointly $C^\infty$ with $\alpha_p(0)=\beta_p(0)$ (equivalently, $p\mapsto g_p:=\Psi(\alpha_p,\beta_p)$ is a $C^\infty$ family of seeds). Then $\omega_j(p)$ ($j\le n$), $F(\omega_n(p))$ and $r(\omega_n(p))$ are jointly $C^\infty$ in $(x,y,p)$; equivalently, $p\mapsto r(\omega_n(p))$ is $C^\infty$ into every $C^k(W,\mathbb R^3)$ and $p\mapsto F(\omega_n(p))$ into every $C^k(W,\mathrm{SO}(3))$. In particular the maps $\widetilde\Phi_n(a,c,\alpha,\beta):=r(\omega_n)$ on $(0,\infty)^n\times\mathbb R^n\times\mathcal D$ and $\Phi_n(a,c,f):=r(\omega_n)$ on $(0,\infty)^n\times\mathbb R^n\times\mathcal S$ are $C^\infty$ along every such finite-dimensional smooth family; this is the sense of smoothness used in this paper. Continuity on the whole product, including the Fr\'echet factor $\mathcal D$, is Theorem~\ref{thm:continuity-D} below; Fr\'echet differentiability on
		$\mathcal D$ is not claimed.
	\end{theorem}
	
	\begin{proof}
		Induction over $j$. The seed $\omega_0=g_p$ is a $C^\infty$ family by Lemma~\ref{lem:sg-goursat-smooth}, and Lemma~\ref{lem:bt-smooth} propagates the property along the chain (each $\omega_j(p)$ is again a seed by Lemma~\ref{lem:bt}). Finally, Lemma~\ref{lem:immersion-smooth} composes with $\omega\mapsto(F(\omega),r(\omega))$. If the seed is given as a smooth family $f_p\in\mathcal S$, then $\alpha_p=f_p(\cdot,0)$, $\beta_p=f_p(0,\cdot)$ and $f_p=\Psi(\alpha_p,\beta_p)$, so $\Phi_n$ is covered as well.
	\end{proof}
	
	\begin{corollary}[continuity along paths of data]
		\label{cor:paths}
		In the setting of Theorem~\ref{thm:smooth-finite}, let $t\mapsto p(t)\in P$ be a curve. If it is continuous, then $t\mapsto r(\omega_n(p(t)))$ is continuous in every $C^k(W,\mathbb R^3)$; if it is $C^\infty$, then so is $t\mapsto r(\omega_n(p(t)))$ in every $C^k$. In particular this applies to deformations of the B\"acklund parameters and constants at a fixed seed ($P=(0,\infty)^n\times\mathbb R^n$) and to affine deformations $(\alpha_t,\beta_t)=(1-t)(\alpha_0,\beta_0)+t(\alpha_1,\beta_1)$ of the characteristic data. Moreover, for \emph{every} continuous curve $t\mapsto(a(t),c(t),\alpha_t,\beta_t)$ in $(0,\infty)^n\times\mathbb R^n\times\mathcal D$ the curve $t\mapsto r(\omega_n(t))$ is continuous in every $C^k$ (Theorem~\ref{thm:continuity-D}). A quantitative bound for the deformation is obtained by combining the variation systems of Lemmas~\ref{lem:bt-smooth}--\ref{lem:immersion-smooth} with Lemma~\ref{lem:immersion-continuity} (applied with $\eta=\delta\omega_n$).
	\end{corollary}
	
	\begin{proof}
		Theorem~\ref{thm:smooth-finite} composed with the curve ($C^\infty$ maps are continuous); the last assertion is Theorem~\ref{thm:continuity-D}.
	\end{proof}
	
	\subsection{Continuity on the data space: Banach estimates}
	\label{sec:smooth-banach}
	
	Theorem~\ref{thm:smooth-finite} is smoothness along finite-dimensional families. The following estimates give, by purely Banach-space arguments (no Fr\'echet calculus), continuity---in fact local Lipschitz continuity with respect to $C^m$-norms---of the whole chain on $(0,\infty)^n\times\mathbb R^n\times\mathcal D$. All constants are allowed to be large (they contain Gronwall factors, cf.\
	Remark~\ref{rem:degenerate}); only finiteness is used.
	
	For $g\in C^k(W)$ put $[g]_k:=\max_{i+j\le k}\|\partial_x^i\partial_y^jg\|_{L^\infty(W)}$ (for matrix- or vector-valued $g$: the maximum over entries; products of $3\times3$ matrices cost a harmless factor $3$). Then $[g]_{k+1}=\max\bigl([g]_0,[g_x]_k,[g_y]_k\bigr)$.
	
	\begin{lemma}[Banach-algebra estimates]\label{lem:banach}
		Let $g,h\in C^k(W)$ and $\rho\ge2^k\max([g]_k,[h]_k)$.
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item $[gh]_k\le2^k[g]_k[h]_k$.
			\item $[\sin g]_k\le\sinh\rho$, $[\cos g]_k\le\cosh\rho$,
			$[\sin g-\sin h]_k\le\cosh\rho\,[g-h]_k$,
			$[\cos g-\cos h]_k\le\sinh\rho\,[g-h]_k$.
			\item $\bigl[\int_0^x\!\!\int_0^yg\bigr]_{k+1}\le c_L[g]_k$, $c_L:=\max(1,L^2)$.
		\end{enumerate}
	\end{lemma}
	
	\begin{proof}
		(i) is the Leibniz rule: $\partial_x^i\partial_y^j(gh)$ is a sum of products of derivatives with binomial weights summing to $2^{i+j}\le2^k$. (ii) By (i), $N:=2^k[\cdot]_k$ is submultiplicative, so for $m\ge1$ $N(g^m-h^m)\le m\rho^{m-1}N(g-h)$ (write $g^m-h^m=(g-h)\sum g^ih^{m-1-i}$) and $N(g^m)\le\rho^m$; hence $[g^m-h^m]_k\le m\rho^{m-1}[g-h]_k$ and $[g^m]_k\le\rho^m$. The series of $\sin$ and $\cos$ converge absolutely in $C^k(W)$ and their sums are $\sin\circ g$, $\cos\circ g$; summing, $\sum_m m|c_m|\rho^{m-1}$ equals $\cosh\rho$ for $\sin$ and $\sinh\rho$ for $\cos$, and $\sum|c_m|\rho^m$ equals $\sinh\rho$, $\cosh\rho$ (for $\cos$ the term $m=0$ contributes $[1]_k=1$). (iii) Let $G=\iint g$. Then $|G|\le L^2[g]_0$; for $i,j\ge1$, $\partial_x^i\partial_y^jG=\partial_x^{i-1}\partial_y^{j-1}g$; and for $1\le i\le k+1$, $\partial_x^iG=\int_0^y\partial_x^{i-1}g\,dt$, similarly in $y$, bounded by $L[g]_k$.
	\end{proof}
	
	\begin{lemma}[Lipschitz dependence of the seed on the data]\label{lem:goursat-lip}
		Let $(\alpha_i,\beta_i)\in\mathcal D$, $f_i=\Psi(\alpha_i,\beta_i)$ ($i=1,2$), and
		$[\alpha_i]_m,[\beta_i]_m\le R$. Then $[f_i]_m\le C$ and
		\[
		[f_1-f_2]_m\le C\bigl([\alpha_1-\alpha_2]_m+[\beta_1-\beta_2]_m\bigr),
		\]
		with $C=C(m,L,R)$.
	\end{lemma}
	
	\begin{proof}
		Write $f_i=h_0^i+\iint\sin f_i$ (Step~2 of Lemma~\ref{lem:sg-goursat-smooth}),
		$\Delta f=f_1-f_2$. \emph{$m=0$:} $|f_i|\le[h_0^i]_0+L^2$, and $\Delta f=\Delta h_0+\mathcal V_\varphi\Delta f$ with $\varphi:=\int_0^1\cos(f_2+\tau\Delta f)\,d\tau$, $|\varphi|\le1$, so Step~1 of that proof gives $[\Delta f]_0\le e^{2L}[\Delta h_0]_0$. \emph{$m\to m+1$:} by Lemma~\ref{lem:banach},
		$[f_i]_{m+1}\le[h_0^i]_{m+1}+c_L\sinh\rho_m$ and
		$[\Delta f]_{m+1}\le[\Delta h_0]_{m+1}+c_L\cosh\rho_m[\Delta f]_m$, with $\rho_m=2^m\max[f_i]_m$.
		Finally $[h_0^1-h_0^2]_k\le2[\alpha_1-\alpha_2]_k+[\beta_1-\beta_2]_k$.
	\end{proof}
	
	\begin{lemma}[Lipschitz dependence of one B\"acklund step without derivative loss]\label{lem:bt-lip} 
		Let $g_1,g_2\in\mathcal S$, $a_i\in[R^{-1},R]$, $|c_i|\le R$, $[g_i]_k\le R$, and let $q_i$ solve \eqref{eq:BT} with seed $g_i$, parameter $a_i$, and $q_i(0,0)=c_i$. Then
		\[
		[q_i]_k\le C,\qquad
		[q_1-q_2]_k\le C\bigl(|a_1-a_2|+|c_1-c_2|+[g_1-g_2]_k\bigr),
		\]
		where $C=C(k,L,R)$.
	\end{lemma}
	
	\begin{proof}
		Put $u_i=(q_i+g_i)/2$ and $w_i=(q_i-g_i)/2$. The B\"acklund equations are equivalent to
		\[
		(u_i)_x=-a_i^{-1}\sin(u_i-g_i),\qquad
		(w_i)_y=-a_i\sin(w_i+g_i),
		\]
		with $u_i(0,0)=(c_i+g_i(0,0))/2$ and
		$w_i(x,0)=u_i(x,0)-g_i(x,0)$. Also $q_i=2w_i+g_i$.
		
		\emph{Level zero.} On the axis, the scalar ODE for $u_i$ and the Lipschitz bound $|\sin s-\sin t|\le|s-t|$ give, by Gronwall,
		\[
		\|u_1(\cdot,0)-u_2(\cdot,0)\|_\infty
		\le C\bigl(|\Delta a|+|\Delta c|+[\Delta g]_0\bigr).
		\]
		Here the initial difference is bounded by $\tfrac12(|\Delta c|+[\Delta g]_0)$, and $|a_1^{-1}-a_2^{-1}|\le R^2|\Delta a|$. For each fixed $x$, apply Gronwall to the column ODE for $w_i$, with initial value $w_i(x,0)=u_i(x,0)-g_i(x,0)$. This yields
		\[
		[\Delta w]_0\le C\bigl(|\Delta a|+|\Delta c|+[\Delta g]_0\bigr),
		\]
		and hence the same estimate for $\Delta q=2\Delta w+\Delta g$. The same ODEs, using $|u_x|\le R$ and $|w_y|\le R$, give uniform $C^0$ bounds for $u_i,w_i,q_i$ on $W$.
		
		\emph{Higher orders.} Use the original equations and set
		$\theta_i^-=(q_i-g_i)/2$, $\theta_i^+=(q_i+g_i)/2$:
		\[
		(q_i)_x=-(g_i)_x-2a_i^{-1}\sin\theta_i^-,\qquad
		(q_i)_y=(g_i)_y-2a_i\sin\theta_i^+.
		\]
		Assume the individual bounds and the difference estimate have been proved through order $m-1$. The identity $[v]_m=\max([v]_0,[v_x]_{m-1},[v_y]_{m-1})$ reduces the order-$m$ step to estimating the two right-hand sides in $C^{m-1}$. By Lemma~\ref{lem:banach}(ii), with $\rho$ chosen from the already established uniform $C^{m-1}$ bounds of $q_i,g_i$,
		\[
		[\sin\theta_i^\pm]_{m-1}\le C,\qquad
		[\sin\theta_1^\pm-\sin\theta_2^\pm]_{m-1}
		\le C\bigl([\Delta q]_{m-1}+[\Delta g]_{m-1}\bigr).
		\]
		For example, the horizontal difference is exactly
		\[
		\begin{aligned}
			(\Delta q)_x={}&-(\Delta g)_x
			-2(a_1^{-1}-a_2^{-1})\sin\theta_1^-\\
			&-2a_2^{-1}(\sin\theta_1^--\sin\theta_2^-),
		\end{aligned}
		\]
		and the vertical difference has the identical decomposition with $a_i$ and $\theta_i^+$. Since $|a_1^{-1}-a_2^{-1}|\le R^2|\Delta a|$, these formulas give
		\[
		[(\Delta q)_x]_{m-1}+[(\Delta q)_y]_{m-1}
		\le C\bigl([\Delta g]_m+|\Delta a|+[\Delta q]_{m-1}\bigr).
		\]
		The same equations without subtraction give the individual order-$m$ bounds for $q_i$ from the order-$m$ bounds for $g_i$. Using the induction hypothesis for $[\Delta q]_{m-1}$ proves
		\[
		[q_i]_m\le C,\qquad
		[\Delta q]_m\le C\bigl(|\Delta a|+|\Delta c|+[\Delta g]_m\bigr).
		\]
		This completes the induction. All constants are uniform on the stated bounded data and parameter sets.
	\end{proof}
	
	\begin{lemma}[Lipschitz dependence of the immersion without derivative loss]\label{lem:imm-lip}
		Let $\omega_1,\omega_2\in\mathcal S$ with $[\omega_i]_k\le R$. Then
		\[
		[F(\omega_i)]_k+[r(\omega_i)]_{k+1}\le C,
		\]
		and, writing $\eta=\omega_1-\omega_2$,
		\[
		[F(\omega_1)-F(\omega_2)]_k
		+[r(\omega_1)-r(\omega_2)]_{k+1}
		\le C[\eta]_k,
		\]
		where $C=C(k,L,R)$.
	\end{lemma}
	
	\begin{proof}
		Write $R(\omega)=e^{\omega J}$ and $G=R(-\omega)F$. Since $J$ commutes with $R(\omega)$, the horizontal frame equation becomes
		\[
		G_x=A(\omega)G,\qquad A(\omega)=R(-\omega)P_0R(\omega).
		\]
		The matrices $A(\omega)$ are skew-symmetric, have norm one, and satisfy $\|A(\omega_1)-A(\omega_2)\|\le2|\eta|$. Also $G(0,0)=R(-\omega(0,0))$. The orthogonal-propagator estimate along the axis therefore gives
		\[
		\|G_1(x,0)-G_2(x,0)\|
		\le(1+2L)\|\eta\|_\infty.
		\]
		Returning to $F=R(\omega)G$ gives the axis bound $\|F_1-F_2\|_{C^0(y=0)}\le(2+2L)\|\eta\|_\infty$. Along a column use $F_y=Q(\omega)F$. The matrices $Q(\omega)$ are skew-symmetric, have norm one, and $\|Q(\omega_1)-Q(\omega_2)\|\le|\eta|$. A second orthogonal-propagator estimate yields
		\[
		[F_1-F_2]_0\le(2+3L)[\eta]_0.
		\]
		The same equations give uniform $C^0$ bounds for $F_i$.
		
		For higher derivatives, put $D=F_1-F_2$. The exact difference equations are
		\[
		D_x=P((\omega_1)_x)D+\eta_xJF_2,\qquad
		D_y=Q(\omega_1)D+(Q(\omega_1)-Q(\omega_2))F_2.
		\]
		Suppose the individual frame bounds and $[D]_{m-1}\le C[\eta]_{m-1}$ have been established. The product estimate of Lemma~\ref{lem:banach}(i) and the composition estimates in Lemma~\ref{lem:banach}(ii) imply
		\[
		[D_x]_{m-1}+[D_y]_{m-1}
		\le C\bigl([D]_{m-1}+[\eta]_m\bigr)
		\le C[\eta]_m.
		\]
		Indeed, derivatives through order $m-1$ of $P((\omega_1)_x)$ use $\omega_1$ through order $m$, while derivatives of $\eta_x$ use $\eta$ through order $m$; all remaining factors are bounded by the induction hypothesis. The same equations without subtraction give $[F_i]_m\le C$ from $[F_i]_{m-1}\le C$ and $[\omega_i]_m\le R$. Since $[D]_m=\max([D]_0,[D_x]_{m-1},[D_y]_{m-1})$, induction proves $[D]_m\le C[\eta]_m$ and the individual frame bounds through order $k$.
		
		Finally, $r(0,0)=0$, $r_x=e_1$, and $r_y=\cos\omega\,e_1+\sin\omega\,e_2$. Integrating first along the axis and then along a column bounds $[r_1-r_2]_0$ by $C(L)[\eta]_0$. Differentiating the two reconstruction identities through order $m$ and applying Lemma~\ref{lem:banach}(i)--(ii) gives
		\[
		[r_1-r_2]_{m+1}
		\le C\bigl([D]_m+[\eta]_m+[r_1-r_2]_0\bigr)
		\le C[\eta]_m.
		\]
		The same argument without subtraction gives the individual bounds $[r_i]_{m+1}\le C$. This proves the lemma.
	\end{proof}
	
	\begin{theorem}[lossless continuity on the data space]
		\label{thm:continuity-D}
		Fix $n$ and $k\ge0$, and put $K:=k$. Let
		\[
		B_R:=\{(a,c,\alpha,\beta):\ a_j\in[R^{-1},R],\ |c_j|\le R,
		[\alpha]_K,[\beta]_K\le R\}.
		\]
		There is $C=C(n,k,L,R)$ such that for $p_1,p_2\in B_R$,
		\[
		\begin{aligned}
			&[F(\omega_n^{(1)})-F(\omega_n^{(2)})]_k
			+[r(\omega_n^{(1)})-r(\omega_n^{(2)})]_{k+1}\\
			&\quad\le C\Bigl(|a^{(1)}-a^{(2)}|+|c^{(1)}-c^{(2)}|
			+[\alpha^{(1)}-\alpha^{(2)}]_K
			+[\beta^{(1)}-\beta^{(2)}]_K\Bigr).
		\end{aligned}
		\]
		Consequently the full chain is locally Lipschitz on the data space with no loss of derivatives: data in $C^k$ control $F$ in $C^k$ and $r$ in $C^{k+1}$. In particular, the maps into every finite $C^m$ space are continuous in the Fr\'echet topology.
	\end{theorem}
	
	\begin{proof}
		By Lemma~\ref{lem:goursat-lip} with $m=k$, the seeds satisfy $[\omega_0^{(i)}]_k\le C$ and
		\[
		[\omega_0^{(1)}-\omega_0^{(2)}]_k
		\le C\bigl([\Delta\alpha]_k+[\Delta\beta]_k\bigr).
		\]
		Apply Lemma~\ref{lem:bt-lip} successively at the same order $k$. After $n$ steps this gives
		\[
		[\omega_n^{(i)}]_k\le C,\qquad
		[\omega_n^{(1)}-\omega_n^{(2)}]_k
		\le C\bigl(|\Delta\mathbf a|+|\Delta\mathbf c|
		+[\Delta\alpha]_k+[\Delta\beta]_k\bigr).
		\]
		The result now follows from Lemma~\ref{lem:imm-lip}.
	\end{proof}
	
	\begin{remark}
		Only local Lipschitz continuity on bounded parameter and data sets is claimed; no derivative loss occurs. The constants contain $e^{O(RL)}$ factors and are useless as $a\to\infty$, where the cumulative estimates of Theorem~\ref{thm:main} take over (Remark~\ref{rem:degenerate}). Fr\'echet differentiability on $\mathcal D$ is not claimed.
	\end{remark}
	
	\begin{remark}[the continuity constants degenerate at large $a$]
		\label{rem:degenerate}
		The smoothness of Theorem~\ref{thm:smooth-finite} is a statement at \emph{fixed} parameters; its implicit constants degenerate as the parameters grow. For example, the variation in $c$ of one step (Lemma~\ref{lem:bt-smooth}) satisfies, on the axis, $|V(x,0)|\le|\delta c|\,e^{L/a}$ (because $|V_x|\le|V|/a$), and along a column $|V(x,y)|\le|\delta c|\,e^{L/a}e^{aL}$ (because $|V_y|\le a|V|$). Thus the Gronwall bound for the Lipschitz constant of $c\mapsto r(\omega_1)$ grows like $e^{aL}$; we do not claim that this growth is attained (away from the layer the column flow contracts the variation); similar (in general worse, iterated) bounds hold for variations in $a$ and along the chain. Uniform-in-$a$ control is provided instead by the \emph{cumulative} estimates of Theorem~\ref{thm:main}, which are independent of $c$ and non-Gronwall. The two mechanisms complement each other: Theorem~\ref{thm:smooth-finite} for finite perturbations at fixed $a$, Theorem~\ref{thm:main} for the regime $a\to\infty$.
	\end{remark}
	
	\begin{remark}[what the flow deforms: first variation of the metric]
		\label{rem:bending}
		Corollary~\ref{cor:paths} asserts continuity of the flow; the computation behind it also identifies, to first order, \emph{what} is deformed. Let $t\mapsto\omega(t)$ be a $C^1$ family of solutions with $\eta:=\partial_t\omega|_{t=0}$ (so $\eta_{xy}=\cos\omega\,\eta$ by Lemma~\ref{lem:sg-goursat-smooth}), and let $D=\partial_tF$, $\delta r=\partial_tr$ be the variations. Since $F(t)$ is orthogonal for all $t$ (Lemma~\ref{lem:4a}(a)), the matrix $M:=(\langle e_i,\delta e_j\rangle)_{ij}=FD^{T}$ is skew-symmetric. Writing $r_x=e_1$, $r_y=\cos\omega\,e_1+\sin\omega\,e_2$ and $\delta r_y=-\eta\sin\omega\,e_1+\eta\cos\omega\,e_2+\cos\omega\,\delta e_1+\sin\omega\,\delta e_2$, a direct computation gives
		\[
		\langle r_x,\delta r_x\rangle=0,\qquad
		\langle r_y,\delta r_y\rangle=0,\qquad
		\langle r_x,\delta r_y\rangle+\langle r_y,\delta r_x\rangle
		=-\sin\omega\;\eta ,
		\]
		that is,
		\[
		\mathrm{sym}\,\langle dr,d\,\delta r\rangle
		=\tfrac12\,\delta I
		=-\sin\omega\;\eta\;dx\odot dy .
		\]
		Thus the flow preserves the Chebyshev normalization ($E=G=1$) along the whole family. The induced metric is
		\[
		I=dx^2+2\cos\omega\,dx\,dy+dy^2,
		\qquad \det(I)=\sin^2\omega.
		\]
		On the regular locus $\{\sin\omega\neq0\}$, the compatibility equations imply $K=-1$. At points where $\sin\omega=0$, the first fundamental form is degenerate, so the classical Gaussian curvature of the parametrized map is not defined there; the assertion $K=-1$ is understood only on the regular locus. The metric varies through the angle function, and $\eta_{xy}=\cos\omega\,\eta$ is the linearized sine--Gordon compatibility condition for a $C^1$ family of solutions. Consequently the infinitesimal-bending identity $\mathrm{sym}\langle dr,d\,\delta r\rangle=0$ (Darboux) holds along the flow if and only if $\sin\omega\cdot\eta\equiv0$; if the nondegenerate locus $\{\sin\omega\neq0\}$ is dense in $W$ (e.g.\ for real-analytic solutions not identically $\equiv k\pi$), this forces $\eta\equiv0$, and then the homogeneous linearized systems of Lemmas~\ref{lem:immersion-smooth}--\ref{lem:bt-smooth} with the normalization $F(0,0)=I$, $r(0,0)=0$ give $D\equiv0$ and $\delta r\equiv0$. In other words: within the ASG normalization, the flow is metric-rigid---its only isometric directions are the infinitesimal rigid motions, which the normalization quotients out. Classical bendings of a $K=-1$ surface do exist, but they do not preserve the asymptotic gauge ($e=g=0$ in $II$) and are therefore not directions of this flow. At a degenerate base the identity is vacuous: for the model kink family of Proposition~\ref{prop:infinitesimal} the base \(\omega\equiv0\) has \(\sin\omega\equiv0\), and the metric changes only in the \(O(s)\)-wide layer (at order \(O(s^2)\) pointwise outside it). More precisely, for \(q_s(x,y)=4\arctan e^{-sx-y/s}\), one has, in the interior of \(W\),
		\[
		q_s\longrightarrow 2\pi\mathbf 1_{\{y<0\}}
		\quad\text{in }L^p(W)\text{ for every }1\le p<\infty,
		\qquad
		\partial_yq_s\rightharpoonup-2\pi\delta_{\{y=0\}}
		\quad\text{in distributions}.
		\]
		The quotient \(q_s/s\) has no finite distributional limit: testing against a nonnegative smooth function compactly supported in \(\{y<0\}\) with positive integral gives a quantity diverging like \(1/s\). Thus the concentrated distributional limit belongs to the derivative \(\partial_yq_s\), not to \(q_s/s\). The family is a transition between branches (\(k_- = k_+\pm1\), Proposition~\ref{prop:layer-asymptotics}), not a \(C^1\)-path in the solution space, which is exactly why the infinitesimal limit \(\Delta_*\) of Proposition~\ref{prop:infinitesimal} is a singular
		layer field.
	\end{remark}
	
	\subsection{The total limit \texorpdfstring{$a_j\to\infty$}{a j tends to infinity}}
	\label{sec:smooth-infty}
	
	\begin{theorem}[continuous extension to the B\"acklund chart at infinity]
		\label{thm:smooth-infinity}
		Fix $n$ and $f\in\mathcal S$. As $\min_j a_j\to\infty$ (with arbitrary
		relative rates and arbitrary $c_j$),
		\[
		\|r(\omega_n)-r((-1)^nf)\|_{L^\infty(W)}
		\le K_n(f)\sum_{j=1}^n\frac1{a_j}\;\longrightarrow\;0,
		\qquad
		K_n(f)=3L^2+(1+L)\pi(2T_*(f)+\pi)3^{n-1}.
		\]
		Consequently, in the coordinates $s_j=1/a_j\in(0,\infty)$, with $f\in\mathcal S$ carrying the $C^1(W)$-topology, the map $(s,c,f)\mapsto r(\omega_n)$ has at every boundary point $(0,c^0,f)$ the limit $r((-1)^nf)$, independent of $c^0$: $r(\omega_n(s,c,f'))\to r((-1)^nf)$ as $(s,c,f')\to(0,c^0,f)$.
	\end{theorem}
	
	\begin{proof}
		For a fixed seed the estimate is Theorem~\ref{thm:main} (unconditional in $c_j$ and in the ratios of the $a_j$). Let now $f_m\to f$ in $C^1(W)$. Then $T_*(f_m)\le2L\|\partial_yf_m\|_\infty$ is bounded, hence so is $K_n(f_m)\le K$. Put $\eta_m:=(-1)^n(f_m-f)$; both $(-1)^nf$ and $(-1)^nf_m$ lie in $\mathcal S$, so Lemma~\ref{lem:immersion-continuity} gives (with $A\le L\|\eta_x\|_\infty$,
		$B\le L\|\eta\|_\infty$)
		\[
		\|r((-1)^nf_m)-r((-1)^nf)\|_\infty\le2L^2\|\eta_{m,x}\|_\infty+(L+L^2)\|\eta_m\|_\infty
		\le(2L^2+L)\|f_m-f\|_{C^1},
		\]
		with $\|g\|_{C^1}:=\|g\|_\infty+\|g_x\|_\infty+\|g_y\|_\infty$. Therefore $\|r(\omega_n(s,c,f_m))-r((-1)^nf)\|_\infty\le K\sum_js_j+(2L^2+L)\|f_m-f\|_{C^1}\to0$, uniformly in $c$.
	\end{proof}
	
	Theorem~\ref{thm:smooth-infinity} concerns the \emph{immersions}. The solutions $\omega_n$ themselves need not converge:
	
	\begin{proposition}[no $C^0$-limit for $\omega_n$]
		\label{prop:no-C0}
		Let $n=1$, $f\equiv0$, $c=\pi$. Then
		\[
		q_a(x,y)=4\arctan\bigl(e^{-x/a-ay}\bigr)
		\]
		solves \eqref{eq:BT} with seed $0$ and $q_a(0,0)=\pi$, but
		\[
		q_a\to
		\begin{cases}0,&y>0\\ \pi,&y=0\\ 2\pi,&y<0\end{cases}
		\qquad(a\to\infty)
		\]
		pointwise on $W$, so the family $\{q_a\}$ has no limit in $C^0(W)$. Meanwhile $\|r(q_a)-r(0)\|_{L^\infty(W)}\le K_1/a\to0$ by Theorem~\ref{thm:main} (here $T_*(0)=0$, $S=1/a$): the immersion converges although the solution does not.
	\end{proposition}
	
	\begin{proof}
		With $\theta=-x/a-ay$ and $q_a=4\arctan e^{\theta}$ one has
		$\sin(q_a/2)=2e^{\theta}/(1+e^{2\theta})$ and
		\[
		\partial_xq_a=-\frac4a\frac{e^{\theta}}{1+e^{2\theta}}
		=-\frac2a\sin\frac{q_a}{2},
		\qquad
		\partial_yq_a=-4a\frac{e^{\theta}}{1+e^{2\theta}}
		=-2a\sin\frac{q_a}{2},
		\]
		which is \eqref{eq:BT} with $g\equiv0$; and $q_a(0,0)=4\arctan1=\pi$. The pointwise limit is as stated (for $y=0$, $e^{-x/a}\to1$ uniformly on $[-L,L]$). If $q_a$ converged in $C^0(W)$, the limit would be a uniform limit of continuous functions, hence continuous, and it would coincide with the displayed step function; but the step function is discontinuous at $y=0$ while $W$ contains points with $y=\pm\varepsilon$ on both sides. The last claim is Theorem~\ref{thm:main}.
	\end{proof}
	
	\begin{proposition}[no $C^1$-extension of the immersion]
		\label{prop:no-C1}
		In the situation of Proposition~\ref{prop:no-C0}, put $q_s:=q_{1/s}$, $s>0$. Then $\|r(q_s)-r(0)\|_{L^\infty(W)}=O(s)$, but the difference quotient $(r(q_s)-r(0))/s$ is unbounded in $C^1(W,\mathbb R^3)$; in particular $s\mapsto r(q_s)$ (extended by $r(0)$ at $s=0$) is not a $C^1$-curve in $C^1(W,\mathbb R^3)$.
	\end{proposition}
	
	\begin{proof}
		The bound $\|r(q_s)-r(0)\|_{L^\infty}\le K_1\,s$ is
		Theorem~\ref{thm:main} with $n=1$, $a=1/s$, $T_*(0)=0$. On the axis,
		$(q_s)_x=-2s\sin(q_s/2)$, so $|(q_s)_x|\le2s$ and, by Lemma~\ref{lem:4b}
		with $\|P(p)-P(0)\|=|p|$ (Lemma~\ref{lem:4a}(b)),
		\[
		\|F(q_s)(x,0)-F(0)(x,0)\|\le 2s|x| ,
		\]
		hence $e_i(q_s)(x,0)\to e_i(0)(x,0)$ uniformly on $[-L,L]$. Also
		$q_s(x,0)=4\arctan e^{-sx}\to\pi$ uniformly. Therefore, at $y=0$,
		\[
		r_y(q_s)(x,0)
		=\cos(q_s)e_1(q_s)+\sin(q_s)e_2(q_s)
		\;\longrightarrow\;-e_1(0)(x,0),
		\]
		while $r_y(0)(x,0)=e_1(0)(x,0)$. Hence
		$\sup_W|\partial_y(r(q_s)-r(0))|\ge 2-o(1)$, and
		\[
		\Bigl\|\frac{r(q_s)-r(0)}{s}\Bigr\|_{C^1(W)}
		\;\ge\;\frac{2-o(1)}{s}\;\longrightarrow\;\infty .
		\qedhere
		\]
	\end{proof}
	
	Propositions~\ref{prop:no-C0} and \ref{prop:no-C1} show that the convergence in Theorem~\ref{thm:smooth-infinity} is genuinely $C^0$: the solution has a jump layer of size $2\pi$ and width $O(1/a)$ collapsing onto the axis $y=0$. The natural question is whether a \emph{first-order} (infinitesimal) limit exists. The answer is yes, in $C^0$ off the axis, and the limit is completely explicit; it is \emph{not} obtained by differentiating at any finite parameter, and it retains a jump across the axis---the imprint of the boundary layer.
	
	\begin{proposition}[infinitesimal limit for the model kink]
		\label{prop:infinitesimal}
		In the situation of Proposition~\ref{prop:no-C0} ($n=1$, $f\equiv0$, $c=\pi$, $q_s=q_{1/s}$), the difference quotient $(r(q_s)-r(0))/s$ converges as $s\to0^+$, uniformly on $\{|y|\ge\varepsilon'\}$ for every $\varepsilon'>0$ and pointwise on all of $W$, to the map $\Delta_*$ defined by the following linear construction.
		
		Let $F_0:=F(0)$ be the frame of the identically-zero solution with rows $e_1^{(0)},e_2^{(0)},n^{(0)}$, let $P_0,J,Q(\omega)$ be as in \S\ref{sec:immersion}, and let $\Phi_0(y):=\exp(y\,Q(0))$. Define
		\begin{itemize}
			\item[(a)] $\bar E$ as the solution of
			$\bar E_x=P_0\bar E-2\,J\,F_0(x,0)$, $\bar E(0,0)=0$;
			\item[(b)] $\Delta_*(x,0):=\int_0^x\bar E_{1\cdot}(\xi,0)\,d\xi$;
			\item[(c)] for $y>0$:
			\[
			\Delta_*(x,y):=\Delta_*(x,0)+\bigl(-2e_1^{(0)}(x,0)+2e_2^{(0)}(x,0)\bigr)
			+\int_0^y E^{*}_{1\cdot}(x,t)\,dt,
			\]
			where $E^{*}(x,y):=\Phi_0(y)\bigl(\bar E(x)+M_+F_0(x,0)\bigr)$;
			\item[(d)] for $y<0$:
			\[
			\Delta_*(x,y):=\Delta_*(x,0)+\bigl(2e_1^{(0)}(x,0)+2e_2^{(0)}(x,0)\bigr)
			+\int_0^y E^{*}_{1\cdot}(x,t)\,dt,
			\]
			where $E^{*}(x,y):=\Phi_0(y)\bigl(\bar E(x)+M_-F_0(x,0)\bigr)$;
		\end{itemize}
		with the constant matrices
		\[
		M_+=\begin{pmatrix}0&0&2\\0&0&2\\-2&-2&0\end{pmatrix},
		\qquad
		M_-=\begin{pmatrix}0&0&2\\0&0&-2\\-2&2&0\end{pmatrix}.
		\]
		The limit $\Delta_*$ has a jump across the axis: $\Delta_*(0,0^+)-\Delta_*(0,0)=(-2,2,0)\neq0$; in particular the convergence is not uniform near $y=0$ (and not in $C^1$, Proposition~\ref{prop:no-C1}). Moreover there is an absolute $c_0>0$ with
		\[
		\|r(q_s)-r(0)\|_{L^\infty(W)}\;\ge\;c_0\,s
		\qquad\text{for all } 0<s\le s_1(L),
		\]
	\end{proposition}
	
	\begin{proof}
		\emph{Preliminaries.} Write $F_s:=F(q_s)$, $F_0:=F(0)$,
		$D:=F_s-F_0$,
		$E:=D/s$, $\Delta r:=r(q_s)-r(0)$, and
		\[
		\hat q_s(z;x):=q_s(x,sz)=4\arctan e^{-sx-z},\qquad
		\hat q(z):=4\arctan e^{-z}.
		\]
		(The identity $q_s(x,sz)=4\arctan(e^{-sx-z})$ is exact; throughout the proof we suppress the parameter $x$ in $\hat q_s$, since in every estimate below the base point $x$ is held fixed.) We use repeatedly:
		$0<q_s<2\pi$; $\arctan t\le t$, hence
		$\hat q_s(z)\le4e^{sL}e^{-z}$ for $z\ge0$ and, by
		$2\pi-4\arctan u=4\arctan(1/u)$, also
		$2\pi-\hat q_s(z)\le4e^{sL}e^{z}$ for $z\le0$; and the elementary layer
		integrals (substitute $t=e^{-z}$ and use
		$\sin(4\arctan t)=4t(1-t^2)/(1+t^2)^2$,
		$1-\cos(4\arctan t)=8t^2/(1+t^2)^2$):
		\begin{equation}\label{eq:layer}
			\int_0^\infty\sin\hat q\,dz=2,\quad
			\int_0^\infty(1-\cos\hat q)\,dz=2,\quad
			\int_{-\infty}^0\sin\hat q\,dz=-2,\quad
			\int_{-\infty}^0(1-\cos\hat q)\,dz=2 .
		\end{equation}
		Also $\|Q(\omega)\|=1$ and $Q(\omega)$ skew-symmetric
		(Lemma~\ref{lem:4a}(a)), and
		$\|Q(\omega)-Q(\omega')\|=|e^{i\omega}-e^{i\omega'}|\le d(\omega-\omega')
		\le|\omega-\omega'|$ (Lemma~\ref{lem:4a}(b), \eqref{eq:E3}).
		
		\emph{1. Axis limit.} On the axis
		$p_s(x):=(q_s)_x(x,0)=-2s\sin(q_s(x,0)/2)
		=-2s\sin(2\arctan e^{-sx})$, so $|p_s|\le2s$ and
		\[
		p_s/s=-2\sin(2\arctan e^{-sx})\to-2
		\qquad\text{uniformly on }[-L,L].
		\]
		From $F_{s,x}=P(p_s)F_s$, $F_{0,x}=P(0)F_0$ and the affinity of $P$,
		\[
		D_x=P(p_s)D+p_s\,J\,F_0 ,
		\qquad\text{i.e.}\qquad
		E_x=P(p_s)E+(p_s/s)\,J\,F_0,\quad E(0,0)=0 .
		\]
		Since $P(p_s)\to P_0=P(0)$ and $(p_s/s)\to-2$ uniformly, continuous dependence for linear systems gives
		$E(\cdot,0)\to\bar E(\cdot)$ in $C^0([-L,L])$, where $\bar E$ is as in (a).
		Likewise
		$\Delta r(x,0)/s=\int_0^xE_{1\cdot}(\xi,0)\,d\xi\to\int_0^x\bar
		E_{1\cdot}(\xi,0)\,d\xi=\Delta_*(x,0)$, uniformly in $x$.
		
		\emph{2. Cumulative frame estimate.} In a column,
		$D_y=Q(q_s)D+\bigl(Q(q_s)-Q(0)\bigr)F_0$, and Lemma~\ref{lem:4b} together with $d(q_s,2\pi\mathbb Z)\le4e^{sL}e^{-|t|/s}$ gives, uniformly in $(x,t)$,
		\[
		\|D(x,t)\|\le\|D(x,0)\|+\int_0^{|t|}d(q_s(x,\tau),2\pi\mathbb Z)\,d\tau
		=O(s),
		\]
		hence $E$ is uniformly bounded and $e_i(q_s)\to e_i^{(0)}$ uniformly on $W$.
		
		\emph{3. Frame limit.} Fix $x$; let $\Phi_s(y)$ and $\Phi_0(y)$ be the fundamental matrices of $Y'=Q(q_s(x,y))Y$ and $Y'=Q(0)Y$ (both orthogonal, Lemma~\ref{lem:4a}(a)). Variation of constants and $t=sz$ give, for $y>0$,
		\[
		E(x,y)=\Phi_s(y)E(x,0)
		+\int_0^{y/s}\Phi_s(y)\Phi_s(sz)^{-1}\bigl(Q(\hat q_s(z))-Q(0)\bigr)F_0(x,sz)\,dz .
		\]
		Here $\|\Phi_s(y)-\Phi_0(y)\|\le\int_0^{|y|}\|Q(q_s)-Q(0)\|\,dt=O(s)$, and the integrand is dominated by $2\cdot4e^{sL}e^{-z}\|F_0\|_{L^\infty}\in L^1(0,\infty)$, uniformly in $x$. Splitting the integral at $z=Z$, letting $s\to0$ (on $[0,Z]$ use $\hat q_s\to\hat q$ uniformly, $\Phi_s(y)\Phi_s(sz)^{-1}\to\Phi_0(y)$ uniformly, $F_0(x,sz)\to F_0(x,0)$, and $E(x,0)\to\bar E(x)$) and then $Z\to\infty$ (dominated convergence) yields
		\[
		E(x,y)\;\longrightarrow\;\Phi_0(y)\Bigl(\bar E(x)
		+\Bigl[\int_0^\infty\bigl(Q(\hat q(z))-Q(0)\bigr)dz\Bigr]F_0(x,0)\Bigr),
		\]
		uniformly in $(x,y)$ with $y\ge\varepsilon'$; by \eqref{eq:layer} the bracketed matrix is $M_+$ (entrywise: the $(1,3)$- and $(2,3)$-entries are
		$\int\sin\hat q=2$ and $\int(1-\cos\hat q)=2$, the others follow by skew-symmetry). For $y<0$ the same formula holds with the \emph{oriented} integral
		$\int_0^{y/s}=-\int_{y/s}^{0}$. With $z\in(y/s,0)$ and the domination
		$2\pi-\hat q_s(z)\le4e^{sL}e^{z}$ the limit is
		$\Phi_0(y)\bigl(\bar E(x)+M_-F_0(x,0)\bigr)$ with
		$M_-=-\int_{-\infty}^{0}\bigl(Q(\hat q(z))-Q(0)\bigr)dz$; by \eqref{eq:layer}
		its $(1,3)$-, $(2,3)$-entries are $-\int_{-\infty}^0\sin\hat q=2$ and
		$-\int_{-\infty}^0(1-\cos\hat q)=-2$, the others follow by skew-symmetry. This is $E^*$ as in (d), uniformly on $\{|y|\ge\varepsilon'\}$.
		
		\emph{4. Position limit.} From
		$r_y(q_s)=\cos q_s\,e_1(q_s)+\sin q_s\,e_2(q_s)$,
		$r_y(0)=e_1^{(0)}$ and $e_1(q_s)=e_1^{(0)}+D_{1\cdot}$,
		\[
		\Delta r(x,y)=\Delta r(x,0)
		+\int_0^y\Bigl[(\cos q_s-1)\,e_1(q_s)+\sin q_s\,e_2(q_s)
		+D_{1\cdot}\Bigr](x,t)\,dt .
		\]
		Divide by $s$, substitute $t=sz$, and use dominated convergence with the dominators $|\cos\hat q_s-1|\le\hat q_s^2/2\le8e^{2sL}e^{-2z}$ and $|\sin\hat q_s|\le4e^{sL}e^{-z}$ (resp.\ their mirror for $z<0$):
		\[
		\frac1s\int_0^y(\cos q_s-1)e_1(q_s)\,dt
		\longrightarrow e_1^{(0)}(x,0)\int_0^{\infty}(\cos\hat q-1)\,dz
		=-2e_1^{(0)}(x,0),
		\]
		\[
		\frac1s\int_0^y\sin q_s\,e_2(q_s)\,dt
		\longrightarrow e_2^{(0)}(x,0)\int_0^\infty\sin\hat q\,dz
		=2e_2^{(0)}(x,0),
		\]
		and
		$\frac1s\int_0^yD_{1\cdot}\,dt=\int_0^yE_{1\cdot}(x,t)\,dt \to\int_0^yE^{*}_{1\cdot}(x,t)\,dt$ (uniformly on $y\ge\varepsilon'$). This is (c); the $y<0$ computation is identical with the interval $(y/s,0)$, the constants $-2$ and $-2$ of \eqref{eq:layer}, and an overall change of sign from reversing the integration, giving (d).
		
		\emph{5. Jump and sharpness.} From (b),(c), $\Delta_*(x,0^+)-\Delta_*(x,0)=(-2e_1^{(0)}+2e_2^{(0)})(x,0)$; at $x=0$ this is $(-2,2,0)$. A uniform limit of continuous functions on $W$ would be continuous, while $\Delta_*$ is discontinuous across $y=0$; hence the convergence cannot be uniform near the axis (it is uniform exactly on 
		$\{|y|\ge\varepsilon'\}$). Since
		$\Delta_*(0,y)=(-2,2,0)+O(y)$ as $y\downarrow0$, there is a number
		$y_*>0$ such that $|\Delta_*(0,y)|\ge\sqrt2$ for
		$0<y\le y_*$. Choose a fixed $y_0=y_0(L)$ with
		$0<y_0<\min\{L,y_*\}$. Then
		$|\Delta_*(0,y_0)|\ge\sqrt2$. Pointwise convergence at this fixed
		point gives a number $s_1(L)>0$ such that
		$|\Delta_s(0,y_0)|\ge1$ for every $0<s\le s_1(L)$. Hence 
		$\|r(q_s)-r(0)\|_{L^\infty(W)}\ge s$ on this range, so the claim follows (with, for example, $c_0=1$).
	\end{proof}
	
	\begin{corollary}[first-order expansion of the model-kink reconstruction in finite $L^p$ spaces]
		\label{cor:model-kink-Lp-derivative}
		In the setting of Proposition~\ref{prop:infinitesimal}, for every
		$1\le p<\infty$,
		\[
		\frac{r(q_s)-r(0)}{s}\longrightarrow\Delta_*
		\qquad\text{in }L^p(W,\mathbb R^3).
		\]
		Equivalently,
		\[
		r(q_s)=r(0)+s\Delta_*+o_{L^p}(s).
		\]
		This is a right derivative at $s=0$ in every finite-$p$ position space, although Proposition~\ref{prop:S-nodiff} shows that no such derivative exists in $C^0(W)$.
	\end{corollary}
	
	\begin{proof}
		Set $\Delta_s=(r(q_s)-r(0))/s$. By Theorem~\ref{thm:main} with $n=1$, $f\equiv0$, $a=1/s$, and $T_*=0$,
		\[
		\|\Delta_s\|_{L^\infty(W)}\le K_1,
		\qquad K_1=3L^2+(1+L)\pi^2,
		\]
		uniformly for $s>0$. Proposition~\ref{prop:infinitesimal} asserts that $\Delta_s(x,y)\to\Delta_*(x,y)$ pointwise on all of $W$. In particular $\Delta_*$ is measurable and bounded by $K_1$ (as a pointwise limit of the uniformly bounded family). Since $W=[-L,L]^2$ has finite measure, for every finite $p\ge1$ the functions $|\Delta_s-\Delta_*|^p$ are dominated by the integrable constant $(2K_1)^p$ and converge pointwise to zero. Applying the dominated convergence theorem to any sequence $s_m\to0^+$ proves convergence in $L^p$; the sequential criterion then gives the asserted limit as $s\to0^+$.
	\end{proof}
	
	\begin{corollary}[sharpness of the order in Theorem~\ref{thm:main}]
		\label{cor:sharp}
		In the family of Proposition~\ref{prop:no-C0} ($n=1$, $f\equiv0$, $c=\pi$, $a=1/s$) the immersion error is exactly of order $1/a$: the exponent $1$ in $\sum 1/a_j$ cannot be improved.
	\end{corollary}
	
	\begin{proof}
		Immediate from Proposition~\ref{prop:infinitesimal}: the first-order term $\Delta_*$ is nonzero, and the error is $s\,\Delta_*+o(s)$ off the axis.
	\end{proof}
	
	\begin{corollary}[order-sharpness for every fixed $n$]
		\label{cor:sharp-all-n}
		Fix $n\ge1$ and $L>0$. There exist constants $c_n=c_n(L)>0$ and $s_0=s_0(n,L)>0$ such that for all $s\in(0,s_0)$, with
		\[
		f\equiv0,\qquad c_j=\pi\ \ (j=1,\dots,n),\qquad a_j:=s^{-j},
		\]
		one has
		\[
		\|r(\omega_n)-r((-1)^n f)\|_{L^\infty(W)}
		=\|r(\omega_n)-r(0)\|_{L^\infty(W)}
		\;\ge\; c_n\sum_{j=1}^n\frac1{a_j}.
		\]
		The constant may be taken $c_n=c_0/4^{\,n-1}$, where $c_0=1$ (Proposition~\ref{prop:S-nodiff}(c)).
	\end{corollary}
	
	\begin{proof}
		Induction on $n$. \emph{Base $n=1$:} $a_1=1/s$ (chain constant $\pi$), $f\equiv0$, so
		$\omega_1=q_s=4\arctan(e^{-sx-y/s})$, 
		and Proposition~\ref{prop:S-nodiff}(c) gives 
		$\|r(q_s)-r(0)\|_\infty\ge s=1/a_1$ for all $s\le s_0(1):=\min(1/4,L)$ (so $c_0=1$); here
		$\sum_{j=1}^1 1/a_j=1/a_1$. This proves the claim for $n=1$ with $c_1:=c_0$ and $s_0(1)$ as above.
		
		\emph{Step.} Assume the claim for $n-1$ with constant $c_{n-1}$, and append $a_n=s^{-n}$ (with chain constant $\pi$, not to be confused with the estimate constant $c_n$). Write $g:=\omega_{n-1}$. By Theorem~\ref{thm:main} applied with $n=1$ to the seed $g$ (which solves SG by Lemma~\ref{lem:bt}),
		\[
		\|r(\omega_n)-r(-g)\|_{L^\infty}\le\frac{K_1(g)}{a_n}=K_1(g)\,s^n,
		\qquad K_1(g)=3L^2+(1+L)\pi\bigl(2T_*(g)+\pi\bigr).
		\]
		By Lemma~\ref{lem:S-orient}, $r(-g)=r(g)R$ with $R=\operatorname{diag}(1,-1,-1)$ orthogonal, and $r(0)R=r(0)$ (the immersion of the identically zero solution, $r(0)(x,y)=(x+y)\varepsilon_1$, is invariant under $R$); hence $\|r(-g)-r(0)\|_\infty=\|r(g)-r(0)\|_\infty$. The triangle inequality gives
		\[
		\|r(\omega_n)-r(0)\|_\infty
		\ge\|r(g)-r(0)\|_\infty-K_1(g)\,s^n
		\ge c_{n-1}\sum_{j=1}^{n-1}\frac1{a_j}-K_1(g)\,s^n .
		\]
		By Lemma~\ref{lem:S-T} with $f\equiv0$ (so $T_*(f)=0$),
		$T_*(g)\le\pi(3^{n-1}-1)$ uniformly in $s$, hence
		\[
		K_1(g)\le C_n:=3L^2+(1+L)\pi\bigl(2\pi(3^{n-1}-1)+\pi\bigr)
		\]
		independently of $s$. Also $\sum_{j=1}^{n-1}1/a_j=s+O(s^2)\ge s$ for $s\le\tfrac12$. Choose
		\[
		s_0(n):=\min\Bigl(s_0(n-1),\,\tfrac12,\,\bigl(c_{n-1}/(2C_n)\bigr)^{1/(n-1)}\Bigr)>0 ;
		\]
		then for $s\in(0,s_0(n))$ the induction hypothesis applies (as $s<s_0(n-1)$), $C_n s^n\le c_{n-1}s/2$, and therefore
		\[
		\|r(\omega_n)-r(0)\|_\infty\ \ge\ \tfrac{c_{n-1}}{2}\,s .
		\]
		Since $\sum_{j=1}^n 1/a_j=s+O(s^2)\le 2s$ for $s\le\tfrac12$, we conclude
		\[
		\|r(\omega_n)-r(0)\|_\infty\ \ge\ \tfrac{c_{n-1}}{4}\sum_{j=1}^{n} \frac1{a_j},
		\]
		which is the claim with $c_n:=c_{n-1}/4=c_0/4^{\,n-1}$ and $s_0(n)$ as defined above.
	\end{proof}
	
	\begin{remark}[scope of Corollary~\ref{cor:sharp-all-n}]
		\label{rem:sharp-all-n}
		Corollary~\ref{cor:sharp-all-n} shows that for every \emph{fixed} $n$ the exponent $1$ in the right-hand side of Theorem~\ref{thm:main} cannot be improved, and it does so constructively (the single one-parameter family $f\equiv0$, $c_j=\pi$, $a_j=s^{-j}$, $s\to0$). Two limitations are inherited from the construction and are not removed by it:\\
		(a) the constant $c_n=c_0/4^{\,n-1}$ is exponentially small in $n$, so uniformity in $n$ is \emph{not} obtained (this is consistent with Remark~\ref{rem:limits}(a));\\
		(b) the constant $K_n$ of Theorem~\ref{thm:main} is not touched: the corollary gives order-sharpness, not an optimal universal constant.
	\end{remark}
	
	\subsection{Orientation reversal, mirrors, and the optimal topology}
	\label{sec:S-limit}
	
	For two solutions $\omega,\tilde\omega\in\mathcal S$ define
	\[
	\delta(\omega,\tilde\omega):=\sup_{|x|\le L}\bigl|\partial_x(\omega-\tilde\omega)(x,0)\bigr|,\qquad
	\Lambda(\omega,\tilde\omega):=\sup_{|x|\le L}\int_{-L}^Ld(\omega-\tilde\omega)(x,y)\,dy .
	\]
	
	\begin{lemma}[orientation reversal]\label{lem:S-orient}
		Let $R=\Sigma:=\operatorname{diag}(1,-1,-1)$. For every $\omega\in C^\infty(W)$,
		\[
		F(-\omega)=\Sigma\,F(\omega)\,R,\qquad r(-\omega)=r(\omega)\,R .
		\]
	\end{lemma}
	
	\begin{proof}
		Rows of $F$ are $e_1,e_2,n$; $r$ is a row vector, $R$ acts from the right. Put $F':=\Sigma F(\omega)R$, $r':=r(\omega)R$. One checks directly $\Sigma P(p)\Sigma=P(-p)$ and $\Sigma Q(\omega)\Sigma=Q(-\omega)$ (conjugation multiplies the entry $(i,j)$ by $\sigma_i\sigma_j$, $\sigma=(1,-1,-1)$). Hence on the axis $F'_x=\Sigma P(\omega_x)F(\omega)R=P(-\omega_x)F'$ and in the columns $F'_y=Q(-\omega)F'$; $F'(0,0)=\Sigma R=I$. By uniqueness for these ODEs, $F'=F(-\omega)$. Further $r'_x=e_1(\omega)R=e_1'$, and $r'_y=(\cos\omega\,e_1+\sin\omega\,e_2)R=\cos(-\omega)e_1'+\sin(-\omega)e_2'$ (because $e_2'=-e_2R$); with $r'(0,0)=0$ this identifies $r'=r(-\omega)$.
	\end{proof}
	
	\begin{corollary}[the mirror as a proper rotation]\label{cor:S-mirror}
		$r(\mathrm{ref}_n)=r\bigl((-1)^nf\bigr)=r(f)R^{\,n}$. Thus Theorem~\ref{thm:main} reads $\|r(\omega_n)-r(f)R^{\,n}\|_{L^\infty(W)}\le K_nS$: for even $n$ the limit surface is $r(f)$ itself, for odd $n$ it is $r(f)$ rotated by $\pi$ about the axis $\mathbb Re_1(0,0)$. The ``mirror image'' $r(-f)$ is therefore \emph{congruent by a proper rotation} ($\det R=+1$) to $r(f)$: the map $\omega\mapsto-\omega$ reverses the orientation (normal and $e_2$) but does not change the chirality of the surface.
	\end{corollary}
	
	\begin{proof}
		By Lemma~\ref{lem:S-orient} applied to $\omega=(-1)^{j-1}f$, one has $r\bigl((-1)^jf\bigr)=r\bigl((-1)^{j-1}f\bigr)R$ for each $j\ge1$; induction gives $r\bigl((-1)^nf\bigr)=r(f)R^{\,n}$. Since $R=\operatorname{diag}(1,-1,-1)$ satisfies $R^2=I$, for even $n$ the limit surface is $r(f)$ and for odd $n$ it is $r(f)R$, the rotation by $\pi$ about the axis $\mathbb Re_1(0,0)$. Finally $\det R=+1$, so $r(-f)=r(f)R$ is a congruence by a \emph{proper} rotation of $\mathbb R^3$: proper rotations preserve chirality. The orthonormal frame itself remains positively oriented: both $F(\omega)$ and $F(-\omega)$ have determinant $+1$. In the identity $F(-\omega)=\Sigma F(\omega)R$, the left factor $\Sigma=\operatorname{diag}(1,-1,-1)$ changes the signs of the second and third frame rows, while the right factor $R$ is the proper ambient half-turn. Thus it is the surface-normal orientation relative to that ambient half-turn that changes sign, not the orientation of the frame. Consistently, the parametrization-induced normal $r_x\times r_y=\sin\omega\,n$ (Remark~\ref{rem:regularity}) transforms covariantly: by the same lemma $n(-\omega)=-n\,R$ and $\sin(-\omega)=-\sin\omega$, so $\sin(-\omega)\,n(-\omega)=\sin\omega\,n\,R$, i.e.\ the induced normal of $r(-\omega)=r(\omega)R$ is the rotated normal $nR$; the two sign changes cancel, and only the orientation of the frame normal relative to the ambient half-turn flips.
	\end{proof}
	
	\begin{lemma}[comparison lemma]\label{lem:S-comp}
		Let $\omega,\tilde\omega\in\mathcal S$, let $F,\tilde F$ and $r,\tilde r$ be the corresponding frames and immersions, $D=F-\tilde F$, $\delta=\delta(\omega,\tilde\omega)$, and $\Lambda_y(x)=\bigl|\int_0^yd(\omega-\tilde\omega)(x,t)\,dt\bigr|$. Then for all $(x,y)\in W$
		\[
		\|D(x,y)\|\le\delta|x|+\Lambda_y(x),\qquad
		|r-\tilde r\,|(x,y)\le\tfrac12\delta x^2+\delta|x||y|+(1+|y|)\Lambda_y(x),
		\]
		\[
		|\partial_x(r-\tilde r\,)|\le\|D\|,\qquad
		|\partial_y(r-\tilde r\,)|\le d(\omega-\tilde\omega)+\|D\|.
		\]
		In particular $\|r-\tilde r\,\|_\infty\le\tfrac32L^2\delta+(1+L)\Lambda(\omega,\tilde\omega)$.
	\end{lemma}
	
	\begin{proof}
		This is the proof of Lemmas~\ref{lem:6} and~\ref{lem:11} with $2S$ replaced by $\delta$, written for an arbitrary pair. On the axis, $D_x=P(\omega_x)D+(P(\omega_x)-P(\tilde\omega_x))\tilde F$, $D(0,0)=0$; by Lemmas~\ref{lem:4a}(b), \ref{lem:4b} and $\|\tilde F\|=1$, $\|D(x,0)\|\le\delta|x|$; $\partial_x(r-\tilde r)$ is the first row of $D$, so $|(r-\tilde r)(x,0)|\le\frac12\delta x^2$. In the column, $D_y=Q(\omega)D+(Q(\omega)-Q(\tilde\omega))\tilde F$ and $\|(Q(\omega)-Q(\tilde\omega))\tilde F\|\le d(\omega-\tilde\omega)$ (Lemma~\ref{lem:4a}), so $\|D(x,y)\|\le\|D(x,0)\|+\Lambda_y(x)$. Finally $\partial_y(r-\tilde r)=(\cos\omega-\cos\tilde\omega)e_1+(\sin\omega-\sin\tilde\omega)e_2+(\cos\tilde\omega,\sin\tilde\omega,0)D$ has length at most $|e^{i\omega}-e^{i\tilde\omega}|+\|D\|\le d(\omega-\tilde\omega)+\|D\|$ (by \eqref{eq:E3}); integrate in $y$ and use that $t\mapsto\Lambda_t(x)$ is monotone.
	\end{proof}
	
	\begin{theorem}[convergence as $\min a_j\to\infty$ in $C^0$, $W^{1,p}$, and sharpness]\label{thm:S-sharp}
		Let $K_n$ be as in Theorem~\ref{thm:main} and $K_n':=2L+\pi(2T_*+\pi)3^{n-1}$. For all $a_j>0$, $c_j\in\mathbb R$:
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item $\|r(\omega_n)-r(\mathrm{ref}_n)\|_{L^\infty(W)}\le K_nS$;
			\item $\|\partial_x(r(\omega_n)-r(\mathrm{ref}_n))\|_{L^\infty(W)}\le K_n'S$ and $\|F_n-F_{\mathrm{ref}}\|_{L^\infty(W)}\le K_n'S$;
			\item for every $1\le p<\infty$,
			\[
			\|\partial_y(r(\omega_n)-r(\mathrm{ref}_n))\|_{L^p(W)}
			\le\pi^{1-\frac1p}\bigl(2L\pi(2T_*+\pi)3^{n-1}S\bigr)^{\frac1p}+(4L^2)^{\frac1p}K_n'S;
			\]
			\item hence $r(\omega_n)\to r(\mathrm{ref}_n)$ in $W^{1,p}(W)$ for all $p<\infty$, with rate $S^{1/p}$ for the derivative $\partial_yr$, and the family $\{r(\omega_n)\}$ is uniformly Lipschitz ($|r_x|=|r_y|=1$).
		\end{enumerate}
		The rate in \textup{(i)} is sharp for every fixed $n$. The exponent $S^{1/p}$ in \textup{(iii)} is sharp already for $n=1$. The convergence does not hold in $W^{1,\infty}$ (Proposition~\ref{prop:S-nodiff}).
	\end{theorem}
	
	\begin{proof}
		(i) is Theorem~\ref{thm:main}. Apply Lemma~\ref{lem:S-comp} to $\omega_n,\mathrm{ref}_n$: here $\delta\le2S$ (Lemma~\ref{lem:5}) and $\Lambda_y(x)\le\Lambda(x)\le\pi(2T_*+\pi)3^{n-1}S$ (Lemma~\ref{lem:10}), which gives $\|D\|\le(2L+\pi(2T_*+\pi)3^{n-1})S=K_n'S$ and (ii). For (iii): $|\partial_y\Delta r|\le d_n+K_n'S$, $d_n:=d(\omega_n-\mathrm{ref}_n)\le\pi$, so $\iint d_n^p\le\pi^{p-1}\iint d_n\le\pi^{p-1}\cdot2L\cdot\pi(2T_*+\pi)3^{n-1}S$, and Minkowski gives (iii). (iv) follows from (i)--(iii).
	\end{proof}
	
	\begin{proposition}[sharpness; no $C^1$-convergence and no differentiability at infinity]\label{prop:S-nodiff}
		Let $n=1$, $f\equiv0$, $c_1=\pi$, $a=1/s$. Then $\omega_1=q_s:=4\arctan e^{-sx-y/s}$, $\mathrm{ref}_1\equiv0$, $r(0)(x,y)=(x+y)\varepsilon_1$ with $\varepsilon_i$ the standard basis, and for $0<s\le s_0(L)$, where
		\[
		s_0(L):=\min\left\{L,\frac1L,\frac14,
		\frac{1}{4(2L+\pi^2)}\right\}>0.
		\]
		In particular, these restrictions ensure both $s\le L$ and $sL\le1$,
		which are used in part~(b): the strip $|y|\le s$ is contained in $W$,
		and $|sx+y/s|\le2$ there.
		\begin{enumerate}[label=\textup{(\alph*)}]
			\item $\|\partial_y(r(q_s)-r(0))\|_{L^\infty(W)}\ge2$: no convergence in $C^1$ (the deficit is attained already at the origin, refining Proposition~\ref{prop:no-C1});
			\item $\|\partial_y(r(q_s)-r(0))\|_{L^p(W)}\ge\tfrac14(4Ls)^{1/p}$, $1\le p<\infty$: the rate of Theorem~\ref{thm:S-sharp}(iii) is sharp;
			\item $\|r(q_s)-r(0)\|_{L^\infty(W)}\ge s$ for $s\le\min\{\tfrac14,L\}$: the rate of Theorem~\ref{thm:S-sharp}(i) is sharp (cf.\ Corollary~\ref{cor:sharp});
			\item the difference quotients $\Delta_s:=(r(q_s)-r(0))/s$ are bounded but not equicontinuous: $|\Delta_s(0,s)-\Delta_s(0,-s)+4\tanh(1)\,\varepsilon_1|\le4s$ for all $0<s\le L$. In particular $s\mapsto r(\omega_1)\in C^0(W)$ is not differentiable at $s=0$ (even one-sidedly), although it is Lipschitz there by Theorem~\ref{thm:S-sharp}(i).
		\end{enumerate}
		Moreover the $\varepsilon_2$-component of $\Delta_s(0,s)$ equals $\int_0^1\sin\hat\Theta\,d\tau+O(s)$, where $\hat\Theta(\tau)=4\arctan e^{-\tau}$ and $\sin\hat\Theta>0$ on $(0,\infty)$; it is therefore positive for small $s$.
	\end{proposition}
	
	\begin{proof}
		That $q_s$ solves \eqref{eq:BT} with $g\equiv0$ and $q_s(0,0)=\pi$ is a direct check ($\theta=-sx-y/s$, $(q_s)_x=-2s\sin\frac{q_s}2$, $(q_s)_y=-\frac2s\sin\frac{q_s}2$; this is the family of Proposition~\ref{prop:no-C0} with $a=1/s$). For $\omega\equiv0$: $P(0)=P_0$ and $Q(0)$ leave $e_1$ unchanged, so $e_1\equiv\varepsilon_1$ and $r(0)=(x+y)\varepsilon_1$.
		(a) At the origin the frame is $I$, so $r_y(q_s)(0,0)=\cos\pi\,\varepsilon_1=-\varepsilon_1$, whereas $r_y(0)(0,0)=\varepsilon_1$.
		(b) $\partial_y\Delta r=(\cos q_s,\sin q_s,0)F(q_s)-(1,0,0)F(0)=(\cos q_s-1,\sin q_s,0)F(0)+(\cos q_s,\sin q_s,0)(F(q_s)-F(0))$, so $|\partial_y\Delta r|\ge|e^{iq_s}-1|-\|F(q_s)-F(0)\|$. Here $|e^{iq_s}-1|=2|\sin(q_s/2)|=2\operatorname{sech}(sx+y/s)\ge2\operatorname{sech}2>\tfrac12$ on $\{|y|\le s\}$ if $sL\le1$, and by Lemma~\ref{lem:S-comp}, $\|F(q_s)-F(0)\|\le\delta L+\Lambda\le(2L+\pi^2)s$ (using $\delta\le2s$, $\Lambda\le\pi^2s$ from Lemmas~\ref{lem:5}, \ref{lem:10}, with $T_*(0)=0$). For $s$ small this is $\le\tfrac14$ on a set of measure $4Ls$.
		(c),(d) Compute at $x=0$. There $q_s(0,y)=\hat\Theta(y/s)$ and $\|F(q_s)(0,y)-I\|\le|y|$ (Lemma~\ref{lem:4b}, $\|Q\|=1$), so $|e_i(0,t)-\varepsilon_i|\le|t|$. Hence, for $T\in\mathbb R$, with $g(\tau)=(\cos\hat\Theta(\tau)-1)\varepsilon_1+\sin\hat\Theta(\tau)\,\varepsilon_2$,
		\[
		\Delta_s(0,sT)=\frac1s\int_0^{sT}\bigl[(\cos q_s-1)e_1+\sin q_s\,e_2+(e_1-\varepsilon_1)\bigr]dt
		=\int_0^Tg(\tau)\,d\tau+E,\qquad|E|\le2sT^2 .
		\]
		(The integrand of the error is bounded by $(2+1+1)|t|$.) Now $\hat\Theta(-\tau)=2\pi-\hat\Theta(\tau)$, so $\sin\hat\Theta$ is odd and $\cos\hat\Theta$ is even, and $\sin(\hat\Theta/2)=\operatorname{sech}\tau$; hence $\int_{-1}^1g=-2\int_{-1}^1\operatorname{sech}^2\tau\,d\tau\,\varepsilon_1=-4\tanh1\,\varepsilon_1$, which gives (d). From (d), $\max(|\Delta_s(0,s)|,|\Delta_s(0,-s)|)\ge2\tanh1-2s\ge1$ for $s\le\tfrac14$, which is (c). The $\varepsilon_2$-component is $\int_0^1\sin\hat\Theta\,d\tau+O(s)$, and $\sin\hat\Theta>0$ on $(0,\infty)$. A uniformly convergent sequence of continuous functions on a compact set is equicontinuous, whence the non-differentiability.
	\end{proof}
	
	\subsection{One step outside the boundary layer}
	\label{sec:smooth-layer}
	
	Propositions~\ref{prop:no-C0}--\ref{prop:infinitesimal} exhibit the explicit model-kink boundary layer of width $O(1/a)$ at the axis, across which the angle jumps by $2\pi$. Proposition~\ref{prop:layer-asymptotics} below proves the more general non-stall exterior asymptotics; its basin-entry and tracking estimates are on the $O(\ln a/a)$ scale. Outside these layers the solution is close to an explicit quasi-equilibrium:
	
	\begin{proposition}[one-step asymptotics off the boundary layer]
		\label{prop:layer-asymptotics}
		Let $g\in\mathcal S$, $a>0$, $c\in\mathbb R$, and let $q_a$ be the solution of \eqref{eq:BT} with seed $g$ and $q_a(0,0)=c$ (Lemma~\ref{lem:bt}); put
		$u:=(q_a+g)/2$ and $u_0:=(c+g(0,0))/2=u(0,0)$. Assume
		\[
		d_0:=\operatorname{dist}(u_0,\pi\mathbb Z)>0 .
		\]
		Let $k_+$ be the even and $k_-$ the odd integer nearest to $u_0/\pi$ (both well defined because $u_0/\pi\notin\mathbb Z$, i.e.\ precisely because $d_0>0$: the nearest \emph{even} integer is ambiguous only when $u_0/\pi$ is an odd integer, the nearest \emph{odd} one only when $u_0/\pi$ is an even integer). Then for every $\varepsilon\in(0,L]$ there are $a_0=a_0(d_0,\varepsilon,L,\|g\|_{C^2(W)})$ satisfying the explicit sufficient thresholds in the proof, and $C=C(d_0,\varepsilon,L,\|g\|_{C^2(W)})$ such that for all $a\ge a_0$,
		uniformly in $x\in[-L,L]$,
		\begin{align*}
			\sup_{y\in[\varepsilon,L]}\Bigl|
			q_a(x,y)+g(x,y)-2\pi k_+-\frac{2}{a}g_y(x,y)
			\Bigr|&\le\frac{C}{a^2},\\
			\sup_{y\in[-L,-\varepsilon]}\Bigl|
			q_a(x,y)+g(x,y)-2\pi k_-+\frac{2}{a}g_y(x,y)
			\Bigr|&\le\frac{C}{a^2}.
		\end{align*}
	\end{proposition}
	
	\begin{proof}
		Write $G:=\|g_y\|_{C^0}$, $G_2:=\|g_{yy}\|_{C^0}$ and let $a$ be large (several lower bounds below). The potential $u$ solves (Lemma~\ref{lem:bt})
		\begin{equation}\label{eq:u-pend}
			u_x=-\frac1a\sin(u-g),\qquad u_y=g_y-a\sin u .
		\end{equation}
		
		\emph{Step 0 (axis drift).} From \eqref{eq:u-pend},
		$|u_x|\le1/a$, so $|u(x,0)-u_0|\le L/a\le d_0/2$ for $a\ge2L/d_0$. Hence
		$\operatorname{dist}(u(x,0),\pi\mathbb Z)\ge d_0/2$ and, since
		$|u_0/\pi-k_+|\le1-\delta'$ with $\delta':=d_0/\pi$ and $L/(a\pi)\le\delta'/2$,
		\[
		u(x,0)\in\bigl[(k_+-1)\pi+\tfrac{d_0}2,\ (k_++1)\pi-\tfrac{d_0}2\bigr]
		\quad\text{for all }x .
		\]
		
		\emph{Step 1 (basin, forward).} Fix $x$ and integrate the second equation of \eqref{eq:u-pend} in $y$ from the initial value $u(x,0)$. Set
		$\rho_a:=K/\sqrt a$ with $K:=\pi(G+1)$. Choose $a_1$ so that
		$a\ge a_1$ implies $\rho_a\le\min(d_0/4,\pi/2)$,
		$a\sin(d_0/4)\ge2G$, and $(2K/\pi)\sqrt a\ge2G$.
		\emph{Invariance:} the interval
		$I_a:=[k_+\pi-\rho_a,\,k_+\pi+\rho_a]$ is invariant: at
		$u=k_+\pi+\rho_a$ (recall $k_+$ is even, so $\sin u=\sin\rho_a>0$)
		\[
		u_y\le G-a\sin\rho_a\le G-a\cdot\tfrac2\pi\rho_a
		=G-\tfrac{2K}{\pi}\sqrt a<0,
		\]
		and symmetrically at $u=k_+\pi-\rho_a$. The protected basin interval $\mathcal B_+:=[(k_+-1)\pi+d_0/4,(k_++1)\pi-d_0/4]$ is also invariant: its upper boundary has $u_y\le G-a\sin(d_0/4)<0$, and its lower boundary has $u_y\ge-G+a\sin(d_0/4)>0$. Step 0 places the initial value in $\mathcal B_+$. \emph{Attraction:} while $\rho_a\le|u-k_+\pi|\le\pi-d_0/4<\pi$, the sign of $\sin(u-k_+\pi)$ is that of $u-k_+\pi$, so $u_y=g_y-a\sin(u-k_+\pi)$ points towards $k_+\pi$ whenever $a|\sin(u-k_+\pi)|>G$. We bound the speed in two sub-regions. For $\rho_a\le|u-k_+\pi|\le\pi/2$ we have $|\sin(u-k_+\pi)|\ge(2/\pi)|u-k_+\pi|$, and the conditions on $a_1$ ensure $G\le(a/\pi)|u-k_+\pi|$. Thus the inward speed is at least $(a/\pi)|u-k_+\pi|$. Integrating reciprocal speed, the traversal time from distance $\pi/2$ down to $\rho_a$ is at most
		$(\pi/a)\log((\pi/2)/\rho_a)$.
		For $\pi/2<|u-k_+\pi|\le\pi-d_0/4$ we have
		$|\sin(u-k_+\pi)|=\sin\bigl(\pi-|u-k_+\pi|\bigr)\ge\sin(d_0/4)$, so
		\[
		|u_y|\ge a\sin(d_0/4)-G\;\ge\;\tfrac a2\sin(d_0/4)>0
		\]
		for $a\ge a_1$ (by the definition of $a_1$). In both sub-regions the velocity is directed towards $k_+\pi$. The second region is traversed in time at most $2\pi/(a\sin(d_0/4))$. Combining these bounds gives the basin-entry time
		\[
		\tau_1\le(\pi/a)\log((\pi/2)/\rho_a)
		+2\pi/(a\sin(d_0/4))
		\le C_1(1+\log a)/a,
		\]
		uniformly in $x$ (enlarging $C_1$).
		
		\emph{Step 2 (tracking, forward).} For $y\ge\tau_1$ write
		$u=k_+\pi+e_a+v$, where $e_a(y):=g_y(x,y)/a$. Then
		$e_a'=g_{yy}/a$ and
		\[
		v'=-a v-\frac{g_{yy}}a+a\theta,
		\qquad |\theta|\le\frac{(|e_a|+|v|)^3}{6},
		\]
		by Taylor's theorem for sine. The following constants make the bootstrap and both tracking rounds explicit:
		$K':=K+G$, $K'':=2(K'+1)$, $H:=G+K''$,
		$C_3:=G_2+H^3/6$, $C_4:=K'+C_3$,
		$C_6:=G+C_4$, $C_7:=G_2+C_6^3/6$, and $C_8:=C_4+C_7$.
		For $a\ge1$, the entry value satisfies $|v(\tau_1)|\le K'/\sqrt a$. On the bootstrap boundary $|v|=K''/\sqrt a$, we have $|e_a+v|\le H/\sqrt a$ and therefore the nonlinear remainder in the ODE is at most $C_3/\sqrt a$. If $aK''\ge C_3$, the vector field points strictly inward at both boundary points; hence $|v|\le K''/\sqrt a$ until the first tracking round is completed. Variation of constants then gives
		\[
		|v(y)|\le e^{-a(y-\tau_1)}\frac{K'}{\sqrt a}
		+\frac{C_3}{a\sqrt a}.
		\]
		At $y_1:=\tau_1+5\ln a/a$ the exponential term is at most $K'a^{-11/2}$, so for $a\ge1$ we get $|v(y_1)|\le C_4/a^{3/2}$. Consequently $|e_a+v|\le C_6/a$ for $y\ge y_1$ while the second round is estimated, and the forcing in the equation for $v$ is bounded by $C_7/a$. The second bootstrap ball $|v|\le C_4/a^{3/2}$ is invariant provided $C_4\sqrt a\ge C_7$, since at either boundary the linear decay term dominates the forcing. A second variation-of-constants estimate yields, for $y\ge y_2:=\tau_1+10\ln a/a$,
		\[
		|v(y)|\le e^{-a(y-y_1)}\frac{C_4}{a^{3/2}}
		+\frac{C_7}{a^2}\le\frac{C_8}{a^2}.
		\]
		Since $\tau_1+10\ln a/a\le\varepsilon$ for $a\ge a_0$, this holds on $[\varepsilon,L]$, uniformly in $x$. Finally
		\[
		q_a=2u-g=2\pi k_+-g+\tfrac2a g_y+2v
		\qquad\Rightarrow\qquad
		\Bigl|q_a+g-2\pi k_+-\tfrac2ag_y\Bigr|\le\frac{2C_8}{a^2},
		\]
		which is the first estimate ($k_+$ even, so $(-1)^{k_+}=+1$).
		
		\emph{Step 3 (backward).} For $y<0$ set $\tau=-y$ and
		$\widetilde u(\tau):=u(x,-\tau)$. The equation is
		$\widetilde u_\tau=-g_y(x,-\tau)+a\sin\widetilde u$.
		Let $k_-$ be odd. Writing $w:=\widetilde u-k_-\pi$ gives
		$w_\tau=-g_y(x,-\tau)-a\sin w$; thus $k_-\pi$ is the stable
		center in the backward variable. Step 0 also gives the protected interval for this odd center: $u(x,0)\in[(k_--1)\pi+d_0/2,(k_-+1)\pi-d_0/2]$. Thus it lies in the closed basin interval with margins $d_0/4$ used below.
		The basin argument from Step 1 applies with the forcing replaced by $-g_y(x,-\tau)$:
		(i) $I_a=[k_-\pi-\rho_a,k_-\pi+\rho_a]$ is invariant, since at $w=\rho_a$ the derivative is at most $G-a\sin\rho_a<0$ and at $w=-\rho_a$ it is at least $-G+a\sin\rho_a>0$; 
		(ii) the closed basin interval $[(k_--1)\pi+d_0/4,(k_-+1)\pi-d_0/4]$ is invariant: at its upper boundary the derivative is at most $G-a\sin(d_0/4)<0$, and at its lower boundary it is at least $-G+a\sin(d_0/4)>0$. The initial value lies in this interval by Step 0; 
		(iii) while $\rho_a\le|w|\le\pi-d_0/4$, its sign is inward and the same two-region velocity bounds as Step 1 hold. Therefore the entry time obeys the same bound $\tau_1\le C_1(1+\ln a)/a$, uniformly in $x$. For tracking, set $e_a^-(\tau):=-g_y(x,-\tau)/a$ and $\widetilde u-k_-\pi=e_a^-+v$. Since $(e_a^-)'=g_{yy}(x,-\tau)/a$, $v_\tau=-a v-g_{yy}(x,-\tau)/a+a\theta$ with $|\theta|\le(|e_a^-|+|v|)^3/6$. The constants $K',K'',H,C_3,C_4,C_6,C_7,C_8$ defined in Step 2 apply unchanged (they use only $G,G_2,K$); the same invariant bootstrap and two variation-of-constants rounds show $|v|\le C_8/a^2$ once $\tau\ge\tau_1+10\ln a/a$. Choose $a_0$ so that this entry-plus-tracking time is at most $\varepsilon$ and all threshold conditions listed below hold. Returning to $y=-\tau$ gives
		$u(x,y)=k_-\pi-g_y(x,y)/a+O(a^{-2})$ and
		$q_a=2u-g=-g+2\pi k_--2g_y/a+O(a^{-2})$ uniformly for
		$y\in[-L,-\varepsilon]$, as required.
		\emph{Thresholds for $a_0$.} It is enough to take $a_0$ at least the maximum of the following quantities:
		\[
		1,\quad \frac{2L}{d_0},\quad
		\left(\frac{4K}{d_0}\right)^2,\quad
		\left(\frac{2K}{\pi}\right)^2,\quad
		\frac{2G}{\sin(d_0/4)},\quad
		\left(\frac{\pi G}{K}\right)^2,\quad
		\frac{2C_3}{K''},\quad 2(C_7/C_4)^2,\quad C_6,\quad e,
		\]
		and $a_\varepsilon$ such that $a_\varepsilon\ge e$ and for every $a\ge a_\varepsilon$, $C_1(1+\ln a)/a\le\varepsilon/3$ and $10\ln a/a\le2\varepsilon/3$. (Such an $a_\varepsilon$ exists, since both left-hand sides decrease for $a\ge e$.) Here one may take $C_1:=\pi/2+2\pi/\sin(d_0/4)$, as follows directly from the Step 1 entry-time estimate and $K=\pi(G+1)$. This explicit list includes the axis-drift, invariant-interval, inward-pointing, bootstrap, and tracking thresholds needed in Steps 0--3.
	\end{proof}
	
	\begin{remark}[structure of the layer]
		\label{rem:layer-structure}
		\emph{(a)} In general $k_-=k_+\pm1$: the two half-windows are governed by different constants, and the scalar angle $q_a$ changes branch by $2\pi$ across the layer of width $O(\ln a/a)$ around $y=0$. This is an angular branch transition, not a jump of the reconstructed immersion: the latter remains uniformly close to its limiting immersion by Theorem~\ref{thm:main}. This is consistent with Proposition~\ref{prop:no-C0} (there $u_0=\pi/2$, $k_+=0$, $k_-=1$, and the half-window limits are $0$ and $2\pi$); in particular a \emph{single} window-wide constant $k$ (as one might naively guess from $k_+=\operatorname{round}\bigl((c+g(0,0))/(2\pi)\bigr)$ at the origin) is correct only on the half-window $\{y>0\}$, and only when that round happens to be even.
		\emph{(b)} The hypothesis $d_0>0$ excludes the ``stall'' values $u_0\in\pi\mathbb Z$---and this is all that is needed: under $d_0>0$ the nearest even and the nearest odd integers $k_\pm$ are automatically unique (they are ambiguous only when $u_0/\pi$ is an integer, which $d_0>0$ excludes). By Step 0 of the proof the hypothesis can be checked directly on the data: $d_0>0$ is equivalent to $(c+g(0,0))/(2\pi)\notin\mathbb Z$. \emph{(c)} Inside the layer no uniform $O(1/a^2)$ expansion of $q_a$ exists; the contribution of the layer to the immersion is $O(1/a)$ (Theorem~\ref{thm:main}), and Proposition~\ref{prop:infinitesimal} shows this contribution is genuinely of first order---the layer, not the exterior, carries the sharp constant. \emph{(d)} For $n>1$ the exterior expansion would have to be propagated through subsequent B\"acklund steps, and the layer of each step interacts with the next one; we do not pursue this here (the resulting partial limits are nevertheless controlled by Theorem~\ref{thm:S-partial} below).
	\end{remark}
	
	\subsection{Other limits and cases}
	\label{sec:smooth-other}
	
	\subsubsection{The normalization constants \texorpdfstring{$c_j$}{c j}}
	
	\begin{lemma}[$4\pi$-periodicity in the constants]
		\label{lem:c-period}
		Fix a seed \(g\in\mathcal S\), a parameter \(a>0\), and a normalization value \(c\). If \(q_c\) solves \eqref{eq:BT} with seed \(g\) and \(q_c(0,0)=c\), then \(q_c+4\pi\) solves the same system with the same seed and has normalization \(c+4\pi\). Thus \(q_{c+4\pi}=q_c+4\pi\) by uniqueness (Lemma~\ref{lem:bt}). For a chain, change exactly one normalization constant, say \(c_j\), to \(c_j+4\pi\), leaving all other data fixed. Then the iterates satisfy
		\[
		\widetilde\omega_\ell=\omega_\ell\quad(\ell<j),\qquad
		\widetilde\omega_j=\omega_j+4\pi,\qquad
		\widetilde\omega_\ell=\omega_\ell\quad(\ell>j).
		\]
		Indeed, the assertion at step \(j\) is the single-step periodicity just proved. If \(j<n\), the next seed is shifted by \(4\pi\), but the same next iterate solves the Bäcklund system with this shifted seed and the unchanged normalization: the derivatives of the seed in the left-hand sides of \eqref{eq:BT} are unchanged, and both sine terms are unchanged when \(g\) is replaced by \(g+4\pi\). Uniqueness therefore gives \(\widetilde\omega_{j+1}=\omega_{j+1}\), and induction gives equality at every later step. If \(j=n\), the final iterate itself is shifted by \(4\pi\). In either case the final immersion is unchanged, since \(r(\omega+4\pi)=r(\omega)\) by the reconstruction equations (\S\ref{sec:immersion}).
	\end{lemma}
	
	\begin{proof}
		Both equations of \eqref{eq:BT} are invariant under $q\mapsto q+4\pi$:
		$\sin\bigl(\frac{(q+4\pi)\pm g}{2}\bigr)
		=\sin\bigl(\frac{q\pm g}{2}+2\pi\bigr)
		=\sin\frac{q\pm g}{2}$, 
		while the left-hand sides are unchanged. Uniqueness (Lemma~\ref{lem:bt}) identifies the shifted solution with the BT image of the shifted constant; induction along the chain gives the statement for $\omega_n$, and the last claim follows from the definition of $r$.
	\end{proof}
	
	The universally valid period is $4\pi$; a $2\pi$-shift need not preserve the construction:
	
	\begin{example}[different branches for $c$ and $c+2\pi$]
		\label{ex:branches}
		Let $n=1$, $g\equiv0$. Then
		\[
		q_\pi=4\arctan\bigl(e^{-x/a-ay}\bigr),
		\qquad
		q_{3\pi}=4\pi-4\arctan\bigl(e^{-x/a-ay}\bigr)
		\]
		are the solutions of \eqref{eq:BT} with $q(0,0)=\pi$ and $q(0,0)=3\pi$ respectively (direct verification as in Proposition~\ref{prop:no-C0}; note $q_{3\pi}\ne q_\pi+2\pi$, so $c\mapsto q$ is not universally $2\pi$-periodic). The immersions differ: on the axis $\partial_xe_1(0,0)$ is the first row of $P(\omega_x(0,0))$, namely $(0,-\omega_x(0,0),0)$, and
		\[
		\omega_x(0,0)=\mp\frac2a
		\quad\text{for }q_{\pi},\,q_{3\pi},
		\]
		so $\partial_xe_1(0,0)=(0,\pm2/a,0)$; equal immersions would have equal frames along the axis ($e_1=\partial_x r(\cdot,0)$), a contradiction for $a>0$.
	\end{example}
	
	\begin{remark}[the limit $c_j\to\infty$]
		\label{rem:c-to-infinity}
		By Lemma~\ref{lem:c-period} the maps
		$(a_1,\dots,a_n,c_1,\dots,c_n,f)\mapsto r(\omega_n)$ factor through
		$(\mathbb R/4\pi\mathbb Z)^n$. Hence:
		(i) if $c_j\to\infty$ and each $c_j$ converges in $\mathbb R/4\pi\mathbb Z$, then $r(\omega_n)$ converges (Theorem~\ref{thm:smooth-finite});
		(ii) convergence may fail without such a limit: by Example~\ref{ex:branches}, take for instance $c_m=4\pi m+\pi$ for even $m$ and $c_m=4\pi m+3\pi$ for odd $m$. Then $c_m\to+\infty$, while the residues modulo $4\pi$ alternate between $\pi$ and $3\pi$; the immersions therefore have two distinct limit points;
		(iii) the estimate of Theorem~\ref{thm:main} is uniform in the $c_j$ regardless---the non-convergence reflects the normalization, not the geometry.
	\end{remark}
	
	\subsubsection{The limit \texorpdfstring{$a_j\to0$}{a j tends to zero}}\label{sec:S-zero}
	
	Let $(\sigma u)(x,y):=u(y,x)$. Then $\sigma\mathcal S=\mathcal S$ and $\sigma$ preserves $W$: if $u$ solves $u_{xy}=\sin u$, then $\partial_{xy}(\sigma u)=\partial_{yx}u\circ\sigma=\sin u\circ\sigma=\sin(\sigma u)$.
	
	\begin{lemma}[exact symmetries of the B\"acklund system]\label{lem:S-sym}
		For $g\in\mathcal S$, $a>0$, $c\in\mathbb R$:
		\[
		\BT_a(g;c)=\sigma\,\BT_{1/a}(-\sigma g;c),\qquad\BT_a(-g;-c)=-\BT_a(g;c).
		\]
	\end{lemma}
	
	\begin{proof}
		Let $q=\BT_a(g;c)$, $Q=\sigma q$, $G=-\sigma g$. Then
		$(Q+G)_x=\sigma\bigl((q-g)_y\bigr)=-2a\sin\frac{\sigma q+\sigma g}2=-\frac2A\sin\frac{Q-G}2$ with $A=1/a$, and
		$(Q-G)_y=\sigma\bigl((q+g)_x\bigr)=-\frac2a\sin\frac{\sigma q-\sigma g}2=-2A\sin\frac{Q+G}2$;
		$Q(0,0)=q(0,0)=c$. By uniqueness (Lemma~\ref{lem:bt}), $Q=\BT_{A}(G;c)$, which is the first identity. The second: $(q,g)\mapsto(-q,-g)$ leaves \eqref{eq:BT} unchanged and maps $c\mapsto-c$.
	\end{proof}
	
	\begin{theorem}[the limit $a_j\to0$]\label{thm:S-zero}
		Define $r^\sigma(\omega)(x,y):=r(\sigma\omega)(y,x)$ \textup{(immersion of the same Chebyshev net, normalized at the origin by the frame $I$ adapted to the $y$-lines: $r^\sigma_y(0,0)=\varepsilon_1$)} and $T_*^\sigma(f):=\sup_{|y|\le L}\int_{-L}^L|f_x(x,y)|\,dx$. Then for all $a_j>0$, $c_j\in\mathbb R$
		\[
		\|r^\sigma(\omega_n)-r^\sigma(f)\|_{L^\infty(W)}
		\le\bigl[3L^2+(1+L)\pi(2T_*^\sigma(f)+\pi)3^{n-1}\bigr]\sum_{j=1}^na_j .
		\]
		For the Amsler seed $T_*^\sigma\le2L^2$. Thus, in contrast to $a_j\to\infty$ (the reflection $\omega\mapsto-\omega$ at each step), $a_j\to0$ gives the identity limit in the transposed chart $r^\sigma$: no reflection occurs there.
	\end{theorem}
	
	\begin{proof}
		Put $\zeta_j:=\sigma\omega_j$. By Lemma~\ref{lem:S-sym} (first identity applied to the pair $(\omega_{j-1},c_j)$, then the second identity),
		$\zeta_j=\BT_{A_j}(-\zeta_{j-1};c_j)=-\BT_{A_j}(\zeta_{j-1};-c_j)$ with $A_j=1/a_j$. Let $\eta_j:=(-1)^j\zeta_j$. Using that identity repeatedly, $\eta_j=\BT_{A_j}(\eta_{j-1};(-1)^jc_j)$ with $\eta_0=\sigma f\in\mathcal S$ (induction: if $\zeta_{j-1}=(-1)^{j-1}\eta_{j-1}$, then $\zeta_j=-\BT_{A_j}((-1)^{j-1}\eta_{j-1};-c_j)=(-1)^j\BT_{A_j}(\eta_{j-1};(-1)^jc_j)$). So $\eta$ is a standard chain with parameters $A_j$ and seed $\sigma f$. Theorem~\ref{thm:main} gives $\|r(\eta_n)-r((-1)^n\sigma f)\|\le K_n(\sigma f)\sum1/A_j=K_n(\sigma f)\sum a_j$, where $T_*(\sigma f)=T_*^\sigma(f)$ (relabeling $x\leftrightarrow y$). Now $\sigma\omega_n=(-1)^n\eta_n$ and $\sigma f=(-1)^n\bigl((-1)^n\sigma f\bigr)$; by Lemma~\ref{lem:S-orient}, $r(\sigma\omega_n)-r(\sigma f)=(r(\eta_n)-r((-1)^n\sigma f))R^{\,n}$ and $R$ is orthogonal. Finally $r^\sigma(\omega)=r(\sigma\omega)\circ\sigma$ is a reparametrization. For $f=Y(xy)$, $|f_x|=|y|\,|Y'(xy)|\le L$.
	\end{proof}
	
	\begin{corollary}[the small-parameter limit in the original reconstruction chart]
		\label{cor:S-zero-original}
		For $c=\omega(0,0)$ put
		\[
		T(c):=\begin{pmatrix}
			\cos c&\sin c&0\\
			\sin c&-\cos c&0\\
			0&0&1
		\end{pmatrix}.
		\]
		Then $T(c)^2=I$, $T(c)^\top T(c)=I$, and $\det T(c)=-1$. The exact transposition identity in the row-vector convention of this paper is
		\[
		r^\sigma(\omega)(x,y)=r(\omega)(x,y)T(c).
		\]
		Consequently, if $c_0=f(0,0)$ and $c_n=\omega_n(0,0)$ (in particular, $c_n$ is the constant of the last Bäcklund step), then
		\[
		\boxed{
			\|r(\omega_n)-r(f)T(c_0)T(c_n)\|_{L^\infty(W)}
			\le K_n^\sigma\sum_{j=1}^n a_j,
		}\qquad
		K_n^\sigma=3L^2+(1+L)\pi\bigl(2T_*^\sigma(f)+\pi\bigr)3^{n-1}.
		\]
		The matrix $T(c_0)T(c_n)$ is a proper rotation about the third coordinate axis, through angle $c_0-c_n$.
	\end{corollary}
	
	\begin{proof}
		We first verify the transposition identity, including its normalization. Write $F(\omega)$ with rows $e_1,e_2,n$, and evaluate this frame at $(y,x)$. Before the final ambient normalization, the frame adapted to the interchanged characteristic directions has rows
		\[
		\widehat e_1=\cos\omega\,e_1+\sin\omega\,e_2,\qquad
		\widehat e_2=\sin\omega\,e_1-\cos\omega\,e_2,\qquad
		\widehat n=n,
		\]
		where the entries on the right are evaluated at $(y,x)$. In matrix form this is $\widehat F=T(\omega)F(\omega)(y,x)$. Direct differentiation using the Gauss--Weingarten equations of Lemma~\ref{lem:4c} gives
		\[
		\begin{aligned}
			\widehat e_{1x}&=-\omega_y\widehat e_2,&
			\widehat e_{2x}&=\omega_y\widehat e_1+\widehat n,&
			\widehat n_x&=-\widehat e_2,\\
			\widehat e_{1y}&=\sin\omega\,\widehat n,&
			\widehat e_{2y}&=-\cos\omega\,\widehat n,&
			\widehat n_y&=-\sin\omega\,\widehat e_1+\cos\omega\,\widehat e_2.
		\end{aligned}
		\]
		These are precisely the frame equations for the potential $\sigma\omega$ (with the variables interchanged in the original frame). At the origin, $\widehat F(0,0)=T(c)$, not $I$. Since $T(c)^2=I$, right multiplication by the constant matrix $T(c)$ restores the prescribed initial frame:
		\[
		F(\sigma\omega)(x,y)=T(\omega(y,x))F(\omega)(y,x)T(c).
		\]
		The first row of this normalized frame is the derivative of $r(\omega)(y,x)T(c)$ with respect to $x$, and the second coordinate derivative agrees as well. Both position maps vanish at the origin. Uniqueness of the compatible Gauss--Weingarten system therefore yields
		\[
		r(\sigma\omega)(x,y)=r(\omega)(y,x)T(c).
		\]
		Replacing $(x,y)$ by $(y,x)$ in this identity and using the definition of $r^\sigma$ proves
		$r^\sigma(\omega)(x,y)=r(\omega)(x,y)T(c)$.
		
		Now apply Theorem~\ref{thm:S-zero} and this identity to $\omega_n$ and $f$. Since $\omega_n(0,0)=c_n$ and $f(0,0)=c_0$, it gives
		\[
		\|r(\omega_n)T(c_n)-r(f)T(c_0)\|_{L^\infty(W)}
		\le K_n^\sigma\sum_{j=1}^n a_j.
		\]
		Right multiplication by the orthogonal matrix $T(c_n)$ preserves the Euclidean norm, and $T(c_n)^2=I$. Thus the left-hand side equals
		\[
		\|r(\omega_n)-r(f)T(c_0)T(c_n)\|_{L^\infty(W)},
		\]
		which proves the estimate. Finally, direct multiplication gives
		\[
		T(c_0)T(c_n)=
		\begin{pmatrix}
			\cos(c_0-c_n)&-\sin(c_0-c_n)&0\\
			\sin(c_0-c_n)&\cos(c_0-c_n)&0\\
			0&0&1
		\end{pmatrix}.
		\]
		It has determinant $+1$ and is the asserted proper rotation.
	\end{proof}
	
	\subsubsection{Mixed limits}\label{sec:S-mixed}
	
	\begin{lemma}[transposed variation bound]\label{lem:S-T-sigma}
		For all $a_1,\dots,a_k>0$ and all $c_1,\dots,c_k$:
		\[
		T^\sigma_*(\omega_k)\le\mathcal T^\sigma_k
		:=T^\sigma_*(f)+2(3^k-1)\bigl(T^\sigma_*(f)+\pi/2\bigr).
		\]
	\end{lemma}
	
	\begin{proof}
		Let $\eta$ be the auxiliary chain of the proof of Theorem~\ref{thm:S-zero}: seed $\sigma f$, parameters $A_j:=1/a_j$, constants $\tilde c_j:=(-1)^jc_j$. As shown there, $\sigma\omega_k=(-1)^k\eta_k$ for every $k$, and the argument uses only Lemma~\ref{lem:S-sym} and uniqueness, so it holds for \emph{arbitrary} parameters $a_j>0$ and constants $c_j$. The change of variables $x\leftrightarrow y$ in the integrals gives $T_*(\sigma u)=T^\sigma_*(u)$ for every $u\in C^\infty(W)$, hence
		\[
		T^\sigma_*(\omega_k)=T_*(\sigma\omega_k)=T_*(\eta_k).
		\]
		Lemma~\ref{lem:S-T}, applied to the $\eta$-chain (whose parameters $A_j>0$ and constants $\tilde c_j$ are arbitrary, which is exactly the uniformity claimed there), gives
		$T_*(\eta_k)\le T_*(\sigma f)+2(3^k-1)(T_*(\sigma f)+\pi/2)$, and $T_*(\sigma f)=T^\sigma_*(f)$ by the same change of variables.
	\end{proof}
	
	\begin{theorem}[mixed limits without finite steps]\label{thm:S-mixed}
		Let $\{1,\dots,n\}=J\sqcup K$, let $a_j\to\infty$ for $j\in J$ and $a_j\to0$ for $j\in K$, and put $c_0:=f(0,0)$. Define the rotation factors
		\[
		M_j:=\begin{cases}R, & j\in J,\\[2pt] T(c_{j-1})\,T(c_j), & j\in K.\end{cases}
		\]
		Each $M_j$ is a proper rotation: $\det R=+1$, and for $j\in K$ the matrix $T(c_{j-1})T(c_j)$ is the rotation through the angle $c_{j-1}-c_j$ about the third coordinate axis (Corollary~\ref{cor:S-zero-original}). Then, uniformly in $c_1,\dots,c_n\in\mathbb R$,
		\[
		\|r(\omega_n)-r(f)\,M_1M_2\cdots M_n\|_{L^\infty(W)}
		\le\sum_{j\in J}\frac{K_{j-1}}{a_j}+\sum_{j\in K}K^\sigma_{j-1}\,a_j,
		\]
		where
		$K_m:=3L^2+(1+L)\,\pi(2\mathcal T_m+\pi)$ with $\mathcal T_m$ from Lemma~\ref{lem:S-T}, and
		$K^\sigma_m:=3L^2+(1+L)\,\pi(2\mathcal T^\sigma_m+\pi)$ with $\mathcal T^\sigma_m$ from Lemma~\ref{lem:S-T-sigma}.
		In particular $r(\omega_n)\to r(f)M_1\cdots M_n$ uniformly, with rate $O\bigl(\sum_{j\in J}1/a_j+\sum_{j\in K}a_j\bigr)$, linear in the small parameters of both regimes. For fixed normalization constants $c_j$, the reference map $r(f)M_1\cdots M_n$ is fixed. If the constants vary along the limiting family, the estimate is a uniform comparison with the corresponding $c$-dependent reference; it does not assert convergence to a single fixed map unless these reference maps themselves converge.
	\end{theorem}
	
	\begin{proof}
		\emph{Large steps.} Fix $j\in J$ and apply Theorem~\ref{thm:main} with $n=1$ to the one-step chain with parameter $a_j$, seed $g:=\omega_{j-1}$ and constant $c_j$; its reference iterate is $\mathrm{ref}_1=-g$, so
		\[
		\|r(\omega_j)-r(-\omega_{j-1})\|_{L^\infty(W)}
		\le\frac{K_1(g)}{a_j},\qquad
		K_1(g)=3L^2+(1+L)\,\pi\bigl(2T_*(g)+\pi\bigr).
		\]
		By Lemma~\ref{lem:S-T}, $T_*(\omega_{j-1})\le\mathcal T_{j-1}$, whence $K_1(\omega_{j-1})\le K_{j-1}$; by Lemma~\ref{lem:S-orient}, $r(-\omega_{j-1})=r(\omega_{j-1})R=r(\omega_{j-1})M_j$.
		
		\emph{Small steps.} Fix $j\in K$ and apply Corollary~\ref{cor:S-zero-original} with $n=1$ to the same one-step chain: here $c_0=g(0,0)=\omega_{j-1}(0,0)=c_{j-1}$ and $c_1=c_j$, so
		\[
		\|r(\omega_j)-r(\omega_{j-1})\,T(c_{j-1})T(c_j)\|_{L^\infty(W)}
		\le K^\sigma_1(\omega_{j-1})\,a_j,
		\]
		with $K^\sigma_1(g)=3L^2+(1+L)\,\pi\bigl(2T^\sigma_*(g)+\pi\bigr)$. By Lemma~\ref{lem:S-T-sigma}, $T^\sigma_*(\omega_{j-1})\le\mathcal T^\sigma_{j-1}$, whence $K^\sigma_1(\omega_{j-1})\le K^\sigma_{j-1}$; and $T(c_{j-1})T(c_j)=M_j$ by definition.
		
		\emph{Telescoping.} Each $M_j$ is orthogonal, so right multiplication by $M_j$ preserves the Euclidean norm: $\|AM_j-BM_j\|=\|A-B\|$ for any $A,B$. Let $\varepsilon_j$ denote the per-step bound of step $j$ ($\varepsilon_j:=K_{j-1}/a_j$ for $j\in J$, $\varepsilon_j:=K^\sigma_{j-1}a_j$ for $j\in K$). We claim
		$\|r(\omega_m)-r(f)M_1\cdots M_m\|\le\sum_{j\le m}\varepsilon_j$ for all $m$. The base $m=0$ is $r(\omega_0)=r(f)$. The inductive step:
		\[
		\|r(\omega_{m+1})-r(f)M_1\cdots M_{m+1}\|
		\le\varepsilon_{m+1}+\bigl\|\bigl(r(\omega_m)-r(f)M_1\cdots M_m\bigr)M_{m+1}\bigr\|
		\le\sum_{j\le m+1}\varepsilon_j .
		\]
		All the constants $\mathcal T_m$, $\mathcal T^\sigma_m$ depend only on $(f,L,m)$ and not on $a_1,\dots,a_n$ or $c_1,\dots,c_n$ (Lemmas~\ref{lem:S-T} and~\ref{lem:S-T-sigma}), which gives the uniformity in the constants; summing the per-step bounds gives the asserted rate.
	\end{proof}
	
	\begin{remark}[the general mixed case; phase reduction]\label{rem:S-mixed}
		Theorem~\ref{thm:S-mixed} covers mixed regimes in which \emph{every} step is either large or small: the factors $M_j$ then telescope exactly, and no stability constants appear. If the chain also contains \emph{finite} steps ($a_j$ in a compact subset of $(0,\infty)$), the one-sided results do not compose. Below Theorem~\ref{thm:S-partial} reduces the large steps at the cost of the products $\prod_{k\notin J,\,k>j}\rho_k$ of the stability constants of Lemma~\ref{lem:S-small}, and Corollary~\ref{cor:S-zero-partial} reduces the small steps at the cost of the analogous products over the complementary steps; in a chain containing both regimes, at least one of the two products contains constants degenerating in the opposite regime ($\kappa_k\to\infty$ as $a_k\to0$, while $\mu_k\to\infty$ as $a_k\to\infty$), so neither reduction can be applied first. The mixed case with finite intermediate steps is resolved in Theorem~\ref{thm:S-mixed-full} below; the uniformity in finite parameters growing together with the infinite ones remains open (Remark~\ref{rem:S-open}).
	\end{remark}
	
	\begin{theorem}[mixed limits with finite intermediate steps]\label{thm:S-mixed-full}
		Let $\{1,\dots,n\}=J_\infty\sqcup J_0\sqcup K$ be a partition, let $a_j\to\infty$ for $j\in J_\infty$, $a_j\to0$ for $j\in J_0$, and let the parameters of the finite steps lie in a compact interval
		$[a_-,a_+]\subset(0,\infty)$: $a_j\in[a_-,a_+]$ for $j\in K$. Put $c_0:=f(0,0)$ and define the reduced chain $h_j$, the phase offsets $A_j,B_j$ and the corrected normalizations $\widehat c_j$ recursively:
		\[
		h_0=f,\qquad A_0=B_0=0,
		\]
		\[
		\begin{array}{lll}
			j\in J_\infty: & h_j=-h_{j-1}, & A_j=c_j+c_{j-1}-A_{j-1},\quad B_j=-B_{j-1},\\[2pt]
			j\in J_0:      & h_j=h_{j-1},  & A_j=A_{j-1},\quad B_j=B_{j-1}+c_j-c_{j-1},\\[2pt]
			j\in K:        & h_j=\BT_{a_j}(h_{j-1};\widehat c_j), & \widehat c_j=c_j+B_{j-1}-A_{j-1},\quad A_j=A_{j-1},\quad B_j=-B_{j-1}.
		\end{array}
		\]
		Put
		\[
		\eta:=\sum_{j\in J_\infty}\frac1{a_j}+\sum_{j\in J_0}a_j .
		\]
		Then, uniformly in the normalization constants $c_1,\dots,c_n\in\mathbb R$ and in the relative rates at which $a_j$ tend to their limits,
		\[
		\boxed{\;
			\|r(\omega_n)-r(h_n)\,Z(-B_n)\|_{L^\infty(W)}\le C\,\sqrt{\eta}\,,
			\;}
		\]
		where $C$ depends only on $(L,n,T_*(f),T_*^\sigma(f),a_-,a_+)$. The factor $\sqrt{\eta}$ is a sufficient estimate; its optimality is not asserted. If $K=\varnothing$, the stronger linear rate of Theorem~\ref{thm:S-mixed} applies with the same limiting rotation: for $J_0=\varnothing$, $h_n=(-1)^nf$ and $B_n=0$; for $J_\infty=\varnothing$, $h_n=f$ and $B_n=c_n-c_0$, so that $Z(-B_n)=T(c_0)T(c_n)$. In general the reference $r(h_n)Z(-B_n)$ depends on the retained finite parameters $a_k$, $k\in K$, and on the normalization constants. With these data fixed (or converging to specified limits), it is a fixed (or convergent) reference map; when they vary without a limit, the estimate is a uniform comparison with the corresponding moving reference, not convergence to a single fixed map.
	\end{theorem}
	
	\begin{proof}
		The proof uses six lemmas: the calculus of the periodic metric (Lemma~\ref{lem:d-calc}), the phase invariant (Lemma~\ref{lem:phase-inv}), the three per-step comparison lemmas (Lemmas~\ref{lem:step-large}, \ref{lem:step-small}, \ref{lem:step-finite}), and the passage to reconstructions (Lemma~\ref{lem:reconstr}).
		
		\subsection*{The periodic metric}
		
		For $\theta\in\mathbb R$ write $d(\theta):=\operatorname{dist}(\theta,2\pi\mathbb Z)$.
		
		\begin{lemma}[calculus of $d$]\label{lem:d-calc}
			\textup{(i)} $d(s+t)\le d(s)+d(t)$; in particular $d(-s)=d(s)$, $d(s)\le\pi$, and $d$ is $1$-Lipschitz.
			\textup{(ii)} $|e^{i\alpha}-e^{i\beta}|\le d(\alpha-\beta)$.
			\textup{(iii)} $|\sin(\theta/2)|\le\tfrac12 d(\theta)$, hence $|\sin\alpha-\sin\beta|\le d(\alpha-\beta)$.
			\textup{(iv)} $\|Z(\alpha)-Z(\beta)\|\le d(\alpha-\beta)$, where $Z(\theta)=e^{\theta J}$.
			\textup{(v)} If $\varphi\in[-\pi/2,\pi/2]$ represents $\theta$ modulo $\pi$, then $|\varphi|\le\frac\pi2|\sin\theta|$, hence $\int_J d_\pi(\theta)\,dt\le\frac\pi2\int_J|\sin\theta|\,dt$.
		\end{lemma}
		
		\begin{proof}
			(i) Choose integers $m,k$ with $d(s)=|s-2\pi m|$, $d(t)=|t-2\pi k|$; then 
			$d(s+t)\le|s+t-2\pi(m+k)|\le d(s)+d(t)$. 
			(ii)--(iii) Let $\varphi$ be the representative of $\alpha-\beta$ in $[-\pi,\pi)$; then
			$d(\alpha-\beta)=|\varphi|$ and $|e^{i\alpha}-e^{i\beta}|=2|\sin(\varphi/2)|
			\le|\varphi|$, and likewise $|\sin(\theta/2)|=|\sin(\varphi/2)|\le|\varphi|/2$;
			for (iii)'s second claim write $\sin\alpha-\sin\beta =2\sin\frac{\alpha-\beta}2\cos\frac{\alpha+\beta}2$ and use (iii) with
			$\theta=\alpha-\beta$. (iv) $\|Z(\alpha)-Z(\beta)\|=\|Z(\alpha-\beta)-I\|=2|\sin\frac{\alpha-\beta}2|\le d(\alpha-\beta)$ by (iii). (v)
			$|\varphi|\le\frac\pi2|\sin\varphi|$ on $[-\pi/2,\pi/2]$ (concavity of $\sin$ on $[0,\pi/2]$ and evenness), and $\sin\varphi=\sin\theta$.
		\end{proof}
		
		\begin{lemma}[variation bounds along both chains]\label{lem:var-bounds}
			For every $k\le n$,
			\[
			T_*(\omega_k)\le\mathcal T_k,\qquad
			T_*^\sigma(\omega_k)\le\mathcal T_k^\sigma,\qquad
			T_*(h_k)\le\mathcal T_k,\qquad
			T_*^\sigma(h_k)\le\mathcal T_k^\sigma,
			\]
			where
			$\mathcal T_k:=T_*(f)+2(3^k-1)\bigl(T_*(f)+\tfrac\pi2\bigr)$ and
			$\mathcal T_k^\sigma:=T_*^\sigma(f)+2(3^k-1)\bigl(T_*^\sigma(f)+\tfrac\pi2\bigr)$.
		\end{lemma}
		
		\begin{proof}
			The first two bounds are Lemmas~\ref{lem:S-T} and~\ref{lem:S-T-sigma}, which hold for \emph{arbitrary} positive parameters and constants. The chain $h$ is of the same kind: its steps are sign flips ($h\mapsto-h$), identities, and B\"acklund steps with parameters in $[a_-,a_+]$ and constants $\widehat c_j$; the hypotheses of Lemmas~\ref{lem:S-T} and~\ref{lem:S-T-sigma} impose no restriction on either, $T_*(\pm u)=T_*(u)$ and $T_*^\sigma(\pm u)=T_*^\sigma(u)$, and the same induction (each BT step adds at most $2\cdot3^{j-1}(T_*+\pi/2)$; sign flips and identities add nothing) gives the last two bounds.
		\end{proof}
		
		\subsection*{The angular discrepancy}
		
		For a pair of solutions $g,h\in\mathcal S$ with $D:=g(0,0)-h(0,0)$ and constants $A,B\in\mathbb R$ satisfying
		\begin{equation}\label{eq:offset-inv}
			A+B=D
		\end{equation}
		define the three nonnegative discrepancies
		\[
		X:=\int_{-L}^{L}d\bigl(g(x,0)-h(x,0)-A\bigr)\,dx,\qquad
		Y:=\int_{-L}^{L}d\bigl(g(0,y)-h(0,y)-B\bigr)\,dy,
		\]
		\[
		M:=\iint_W d(g-h)\,dx\,dy,\qquad
		\mathcal D:=X+Y+M .
		\]
		
		\begin{lemma}[phase invariant]\label{lem:phase-inv}
			Along the recursion of Theorem~\ref{thm:S-mixed-full} the identity
			\eqref{eq:offset-inv} holds at every step:
			\[
			A_j+B_j=c_j-h_j(0,0)\qquad(0\le j\le n).
			\]
			Moreover $A_j+B_j=c_j-h_j(0,0)$ is exactly the discrepancy
			$D_j=\omega_j(0,0)-h_j(0,0)$ of the origin values, because
			$\omega_j(0,0)=c_j$ by normalization.
		\end{lemma}
		
		\begin{proof}
			By induction. $j=0$: $A_0+B_0=0=c_0-f(0,0)$. Step $j\in J_\infty$:
			$h_j(0,0)=-h_{j-1}(0,0)$, so
			$c_j-h_j(0,0)=c_j+h_{j-1}(0,0)=c_j+c_{j-1}-(A_{j-1}+B_{j-1})
			=A_j+B_j$ by the induction hypothesis. Step $j\in J_0$:
			$c_j-h_j(0,0)=c_j-h_{j-1}(0,0)=c_j-c_{j-1}+A_{j-1}+B_{j-1}=A_j+B_j$.
			Step $j\in K$: $h_j(0,0)=\widehat c_j$, so
			$c_j-h_j(0,0)=c_j-\widehat c_j=A_{j-1}-B_{j-1}=A_j+B_j$.
		\end{proof}
		
		\subsection*{Step lemmas}
		
		\begin{lemma}[a large step]\label{lem:step-large}
			Let $g,h\in\mathcal S$ satisfy \eqref{eq:offset-inv} with constants
			$(A,B)$, let $a>0$, $c\in\mathbb R$, $q=\BT_a(g;c)$, and pass to the new
			pair $(q,-h)$ with offsets
			\[
			A'=c+g(0,0)-A,\qquad B'=-B
			\]
			(which satisfy $A'+B'=q(0,0)+h(0,0)$). Then
			\[
			\mathcal D'\le\mathcal D+\frac{1}{a}\Bigl[4L^2+(1+2L)\,\pi\bigl(\pi+T_*(g)\bigr)\Bigr].
			\]
		\end{lemma}
		
		\begin{proof}
			Write $g_0:=g(0,0)$, so $A'=c+g_0-A$ and $(q+g)(0,0)=c+g_0=A'+A$.
			
			\emph{(1) The $x$-axis.} From \eqref{eq:BT}, $|(q+g)_x|\le 2/a$; hence
			$|\rho(x)|\le 2L/a$ along the axis, where
			$\rho(x):=(q+g)(x,0)-(q+g)(0,0)$. Now
			\[
			q+h-A'=\rho+A+(h-g),
			\]
			so by Lemma~\ref{lem:d-calc}(i) and $d(A+h-g)=d(g-h-A)$,
			\[
			X'=\int d(q+h-A')\,dx\le X+\int|\rho|\,dx\le X+\frac{4L^2}{a}.
			\]
			
			\emph{(2) The $y$-axis.} $q+h+B=(q+g)+(h-g+B)$, so
			$d(q+h+B)\le d(q+g)+d(g-h-B)$ and
			\[
			Y'\le\int_{-L}^L d(q+g)(0,y)\,dy+Y .
			\]
			
			\emph{(3) The interior.} Along every column $x=\mathrm{const}$,
			$\theta(x,y):=\tfrac12(q+g)(x,y)$ satisfies
			$\theta_y=-a\sin\theta+g_y(x,y)$ (subtract the two equations \eqref{eq:BT}
			and divide by $2$). Lemma~\ref{lem:8} with $F=-g_y$ gives, for every $x$,
			\[
			\int_{-L}^L d(q+g)(x,y)\,dy
			=2\int d_\pi(\theta)\,dy\le\pi\int|\sin\theta|\,dy
			\le\frac{\pi\bigl(\pi+T_*(g)\bigr)}{a},
			\]
			using \eqref{eq:E4}, Lemma~\ref{lem:d-calc}(v) and $\int|g_y(x,\cdot)|\le T_*(g)$. Therefore
			\[
			M'=\iint d(q+h)\le\iint\bigl[d(q+g)+d(g-h)\bigr]
			\le\frac{2L\,\pi(\pi+T_*(g))}{a}+M .
			\]
			Combining (1)--(3),
			$\mathcal D'\le\mathcal D+\frac{4L^2+(1+2L)\pi(\pi+T_*(g))}{a}$; insert $T_*(g)\le\mathcal T_{j-1}$ (Lemma~\ref{lem:var-bounds}) when iterating.
		\end{proof}
		
		\begin{lemma}[a small step]\label{lem:step-small}
			Let $g,h\in\mathcal S$ satisfy \eqref{eq:offset-inv} with constants $(A,B)$, let $a>0$, $c\in\mathbb R$, $q=\BT_a(g;c)$, and keep the reduced solution $h$ with offsets
			\[
			A'=A,\qquad B'=B+c-g(0,0)
			\]
			(which satisfy $A'+B'=q(0,0)-h(0,0)$). Then
			\[
			\mathcal D'\le\mathcal D+a\Bigl[4L^2+(1+2L)\,\pi\bigl(\pi+T_*^\sigma(g)\bigr)\Bigr].
			\]
		\end{lemma}
		
		\begin{proof}
			Write $g_0:=g(0,0)$, $w:=\tfrac12(q-g)$, so $w_x=-\frac1a\sin w-g_x$ (from
			\eqref{eq:BT}: $(q-g)_x=(q+g)_x-2g_x$) and $|(q-g)_y|\le2a$.
			
			\emph{(1) The $x$-axis.} $q-h-A=(q-g)+(g-h-A)$, so
			$X'\le\int d(q-g)(x,0)\,dx+X$. Lemma~\ref{lem:8} applied to
			$w(x,0)$ with parameter $1/a$ and forcing $g_x(\cdot,0)$ gives
			$\frac1a\int|\sin w|\,dx\le\pi+\int|g_x(x,0)|\,dx\le\pi+T_*^\sigma(g)$,
			whence, by \eqref{eq:E4} and Lemma~\ref{lem:d-calc}(v),
			$\int d(q-g)(x,0)\,dx=2\int d_\pi(w)\,dx\le\pi a\bigl(\pi+T_*^\sigma(g)\bigr)$.
			
			\emph{(2) The $y$-axis.} Along the axis,
			$(q-g)(0,y)-(q-g)(0,0)$ has absolute value $\le2aL$, and
			$(q-g)(0,0)=c-g_0$; since $B'=B+c-g_0$,
			\[
			q-h-B'=\bigl[(q-g)(0,y)-(q-g)(0,0)\bigr]+(g-h-B),
			\]
			so $Y'\le Y+4L^2a$.
			
			\emph{(3) The interior.} For every row $y=\mathrm{const}$ the same
			one-dimensional estimate as in (1) (with $\int|g_x(x,y)|\,dx\le T_*^\sigma(g)$)
			gives $\int d(q-g)(x,y)\,dx=2\int d_\pi(w)(x,y)\,dx\le\pi a(\pi+T_*^\sigma(g))$, whence
			$M'\le 2L\,\pi a(\pi+T_*^\sigma(g))+M$. Combining,
			$\mathcal D'\le\mathcal D+a[4L^2+(1+2L)\pi(\pi+T_*^\sigma(g))]$; insert
			$T_*^\sigma(g)\le\mathcal T_{j-1}^\sigma$ when iterating.
		\end{proof}
		
		\begin{lemma}[a finite step]\label{lem:step-finite}
			Let $g,h\in\mathcal S$ satisfy \eqref{eq:offset-inv} with constants $(A,B)$, let $a\in[a_-,a_+]$, $c\in\mathbb R$, and put $\widehat c:=c+B-A$, $q=\BT_a(g;c)$, $\widehat q=\BT_a(h;\widehat c)$. Pass
			to the new pair $(q,\widehat q)$ with offsets $A'=A$, $B'=-B$ (which satisfy $A'+B'=q(0,0)-\widehat q(0,0)$). Then
			\[
			\mathcal D'\le C_F\,\mathcal D,\qquad
			C_F=C_F(L,a_-,a_+),
			\]
			where, with
			$\kappa_1:=\dfrac{e^{L/a_-}}{a_-}$ and $\kappa_2:=a_+e^{a_+L}$,
			\[
			C_F:=\max\Bigl\{\,1+4L\kappa_1+4Le^{a_+L}\bigl(2L\kappa_1+1\bigr),\quad
			1+4L\kappa_2,\quad 1+4La_+e^{a_+L}\,\Bigr\}.
			\]
		\end{lemma}
		
		\begin{proof}
			Put
			\[
			u=\tfrac12(q+g),\quad w=\tfrac12(q-g),\quad
			\widehat u=\tfrac12(\widehat q+h),\quad \widehat w=\tfrac12(\widehat q-h),
			\]
			so that $u-w=g$, $\widehat u-\widehat w=h$, and, from \eqref{eq:BT},
			\[
			u_x=-\tfrac1a\sin w,\qquad w_y=-a\sin u,\qquad
			w_x=-\tfrac1a\sin w-g_x .
			\]
			By the choice of $\widehat c$ (a two-line computation with $g(0,0)-h(0,0)=A+B$),
			\[
			u(0,0)-\widehat u(0,0)=A,\qquad w(0,0)-\widehat w(0,0)=-B .
			\]
			Write
			\[
			E:=g-h-A,\qquad F:=g-h-B,\qquad
			P:=u-\widehat u-A,\qquad Q:=w-\widehat w+B,
			\]
			so that $d(P)(0,0)=d(Q)(0,0)=0$, and note the two exact identities
			\begin{equation}\label{eq:PQ-rel}
				w-\widehat w=P-E,\qquad u-\widehat u=Q+F .
			\end{equation}
			
			For the signed characteristic segments, put
			$\sigma_x:=\operatorname{sgn}(x)$ and $\sigma_y:=\operatorname{sgn}(y)$;
			the zero-coordinate cases are immediate.
			
			\emph{(1) The $x$-axis: bound on $P$.} Using
			$\sin w-\sin\widehat w=2\sin\frac{w-\widehat w}2\cos\frac{w+\widehat w}2$ and \eqref{eq:PQ-rel},
			\[
			|P_x|=\tfrac1a|\sin w-\sin\widehat w|
			\le\tfrac1a\,d(w-\widehat w)
			=\tfrac1a\,d(P-E)\le\tfrac1a\bigl(d(P)+d(E)\bigr),
			\]
			by Lemma~\ref{lem:d-calc}(iii)(i). Since $d(P)(0)=0$, the Gronwall inequality applied to $x\mapsto d(P(x,0))$ (Lemma~\ref{lem:d-calc}: $d$ is $1$-Lipschitz) gives, for $|x|\le L$,
			\begin{equation}\label{eq:P-bound}
				d(P)(x,0)\le\tfrac1a\int_0^{|x|}e^{(|x|-\xi)/a}d(E(\sigma_x\xi,0))\,d\xi
				\le\kappa_1 X .
			\end{equation}
			
			\emph{(2) The $y$-axis: bound on $Q$.} Similarly, with
			$u-\widehat u=Q+F$,
			\[
			|Q_y|=a|\sin u-\sin\widehat u|
			\le a\,d(u-\widehat u)=a\,d(Q+F)\le a\bigl(d(Q)+d(F)\bigr),
			\]
			so
			\begin{equation}\label{eq:Q-bound}
				d(Q)(0,y)\le a\int_0^{|y|}e^{a(|y|-\eta)}d(F(0,\sigma_y\eta))\,d\eta
				\le\kappa_2\,Y .
			\end{equation}
			
			\emph{(3) The columns: bound on $w-\widehat w$.} Fix $x$ and choose an integer $k(x)$ with $|\zeta_0|=d(w-\widehat w)(x,0)$, where
			$\zeta_0:=w(x,0)-\widehat w(x,0)-2\pi k(x)$. Replace
			$(\widehat u,\widehat w)$ by $(\widehat u+2\pi k,\widehat w+2\pi k)$: the pair still solves the same system (the sine is unchanged) and
			$\widehat u-\widehat w=h$ still holds. For
			$\zeta(y):=w(x,y)-\widehat w(x,y)-2\pi k(x)$ we then have
			$|\zeta(x,0)|=d(w-\widehat w)(x,0)$ and
			\[
			|\zeta_y|\le 2a\Bigl|\sin\tfrac{\zeta+(g-h)}2\Bigr|
			\le a\,d\bigl(\zeta+(g-h)\bigr)
			\le a\bigl(|\zeta|+d(g-h)\bigr),
			\]
			using $d(s)\le|s|$. Gronwall along the column:
			\[
			|\zeta(x,y)|\le e^{a|y|}\Bigl(|\zeta(x,0)|+a\int_0^{|y|}d(g-h)(x,\sigma_y t)\,dt\Bigr),
			\]
			and since $d(w-\widehat w)(x,y)=d(\zeta(x,y))\le|\zeta(x,y)|$,
			\begin{equation}\label{eq:col-bound}
				d(w-\widehat w)(x,y)\le e^{a_+L}\Bigl(d(w-\widehat w)(x,0)
				+a_+\!\!\int_{-L}^{L}d(g-h)(x,t)\,dt\Bigr).
			\end{equation}
			By \eqref{eq:PQ-rel} and \eqref{eq:P-bound},
			\[
			d(w-\widehat w)(x,0)=d(P-E)(x,0)\le\kappa_1X+d(g-h-A)(x,0).
			\]
			
			\emph{(4) The new discrepancies.} From $q-\widehat q=(u-\widehat u)+(w-\widehat w)$ and \eqref{eq:PQ-rel},
			\[
			q-\widehat q-A=2P-E,\qquad q-\widehat q+B=2Q+F,
			\]
			hence, by \eqref{eq:P-bound}--\eqref{eq:Q-bound} and Lemma~\ref{lem:d-calc}(i),
			\[
			X'\le X+4L\kappa_1X,\qquad
			Y'\le Y+4L\kappa_2Y .
			\]
			For the interior, $d(q-\widehat q)\le d(u-\widehat u)+d(w-\widehat w)\le2\,d(w-\widehat w)+d(g-h)$ (using $u-\widehat u=(w-\widehat w)+(g-h)$), so by \eqref{eq:col-bound},
			\[
			M'\le4Le^{a_+L}\Bigl(2L\kappa_1X+X+a_+M\Bigr)+M .
			\]
			Summing gives $\mathcal D'\le C_F\mathcal D$ with $C_F$ as stated; $C_F$ depends only on $(L,a_-,a_+)$. Note that the offsets $A,B$ enter the proof only through the choice of $\widehat c$ and the vanishing initial values $d(P)(0)=d(Q)(0)=0$; no constant depends on their magnitudes.
		\end{proof}
		
		\subsection*{Passage to the reconstructions}
		
		\begin{lemma}[from angular to position control]\label{lem:reconstr}
			Let $g,h\in\mathcal S$ satisfy \eqref{eq:offset-inv} with constants
			$(A,B)$. Then
			\[
			\|r(g)-r(h)\,Z(-B)\|_{L^\infty(W)}
			\le\sqrt{8\,C_R\,(X+M)\,},\qquad
			C_R:=(4L+1)(1+2L)+(2L+1).
			\]
		\end{lemma}
		
		\begin{proof}
			Write $Z(\theta):=e^{\theta J}$ and introduce the gauge frames
			\[
			G(\omega):=Z(-\omega)F(\omega),\qquad
			\mathcal A(\omega):=Z(-\omega)P_0Z(\omega).
			\]
			(The paper's $R(\omega)=e^{\omega J}$ equals $Z(\omega)$.) Since $Z(-\omega)JZ(\omega)=J$, the identity $F_x=(P_0+\omega_xJ)F$ gives, on the axis $y=0$, \begin{equation}\label{eq:gauge-ode}
				G_x=\mathcal A(\omega)G .
			\end{equation}
			The coefficient $\mathcal A(\omega)$ depends on $\omega$ only (not on $\omega_x$), is skew-symmetric, and
			\begin{equation}\label{eq:A-lip}
				\|\mathcal A(\alpha)-\mathcal A(\beta)\|\le2\,d(\alpha-\beta),\qquad
				\mathcal A(\beta+s)=Z(-s)\,\mathcal A(\beta)\,Z(s)\quad(s\in\mathbb R).
			\end{equation}
			The first half of \eqref{eq:A-lip} follows from
			$\mathcal A(\alpha)-\mathcal A(\beta)
			=Z(-\alpha)P_0[Z(\alpha)-Z(\beta)]+[Z(-\alpha)-Z(-\beta)]P_0Z(\beta)$,
			Lemma~\ref{lem:d-calc}(iv) and $\|P_0\|=1$.
			
			\emph{(1) Gauge comparison on the axis.} Set
			\[
			\widehat G(x):=Z(-A)\,G(h)(x,0)\,Z(-B),\qquad
			D_G(x):=G(g)(x,0)-\widehat G(x).
			\]
			By \eqref{eq:gauge-ode} and the second half of \eqref{eq:A-lip},
			$\widehat G_x=\mathcal A(h+A)\,\widehat G$, while
			$G(g)_x=\mathcal A(g)G(g)$; hence
			$D_G'=\mathcal A(g)D_G+\bigl[\mathcal A(g)-\mathcal A(h+A)\bigr]\widehat G$.
			At $x=0$, using $g(0,0)=h(0,0)+A+B$,
			\[
			D_G(0)=Z(-g(0,0))-Z(-A)Z(-h(0,0))Z(-B)
			=Z(-g(0,0))-Z\bigl(-(A+h(0,0)+B)\bigr)=0 .
			\]
			Lemma~\ref{lem:4b} (orthogonal propagator) with
			$\|[\mathcal A(g)-\mathcal A(h+A)]\widehat G\|\le2\,d(g-h-A)$ yields, for
			$|x|\le L$, with $\sigma_x:=\operatorname{sgn}(x)$,
			\begin{equation}\label{eq:DG}
				\|D_G(x)\|\le2\int_0^{|x|}d(g-h-A)(\sigma_x\xi,0)\,d\xi\le2X .
			\end{equation}
			In particular
			\begin{equation}\label{eq:ZAG}
				\|Z(A)G(g)(x,0)-G(h)(x,0)Z(-B)\|=\|Z(A)D_G(x)\|\le2X .
			\end{equation}
			
			\emph{(2) Frames on the axis.} Since $F(\omega)=Z(\omega)G(\omega)$ and
			$Z(g)=Z(g-A)Z(A)$,
			\[
			F(g)(x,0)-F(h)(x,0)Z(-B)
			=Z(g-A)\bigl[Z(A)G(g)(x,0)-G(h)(x,0)Z(-B)\bigr]
			+\bigl[Z(g-A)-Z(h)\bigr]G(h)(x,0)Z(-B),
			\]
			so by \eqref{eq:ZAG} and Lemma~\ref{lem:d-calc}(iv),
			\begin{equation}\label{eq:axis-frame}
				\|F(g)(x,0)-F(h)(x,0)Z(-B)\|\le2X+d(g-h-A)(x,0),
			\end{equation}
			and, integrating over the axis,
			\begin{equation}\label{eq:axis-frame-L1}
				\int_{-L}^L\|F(g)(x,0)-F(h)(x,0)Z(-B)\|\,dx\le(4L+1)X .
			\end{equation}
			
			\emph{(3) Position on the axis.} Since the first row of $F(\omega)$ is
			$e_1(\omega)=r_x(\omega)$, taking the first row in
			\eqref{eq:axis-frame} gives
			\[
			\|r_x(g)(x,0)-r_x(h)(x,0)Z(-B)\|
			\le2X+d(g-h-A)(x,0).
			\]
			Both reconstructions are normalized by $r(g)(0,0)=r(h)(0,0)=0$.
			Integrating along the actual axis segment from $0$ to $x$, and then in $x$,
			yields
			\begin{equation}\label{eq:axis-pos}
				\int_{-L}^L\|r(g)(x,0)-r(h)(x,0)Z(-B)\|\,dx
				\le L(4L+1)X.
			\end{equation}
			
			\emph{(4) Frames in the columns.} By Lemma~\ref{lem:4c} the columns satisfy
			$F_y=Q(\omega)F$. For
			$\Delta F(x,y):=F(g)(x,y)-F(h)(x,y)Z(-B)$, put
			$D_0(x):=\|\Delta F(x,0)\|$ and, for $y\ne0$,
			$\sigma_y:=\operatorname{sgn}(y)$. Then
			\[
			\Delta F_y=Q(g)\,\Delta F+\bigl[Q(g)-Q(h)\bigr]F(h)Z(-B),
			\]
			and $\|Q(g)-Q(h)\|\le d(g-h)$ (Lemma~\ref{lem:4a}(b)).
			Applying Lemma~\ref{lem:4b} along the actual segment from $0$ to $y$ gives
			\begin{equation}\label{eq:col-frame}
				\|\Delta F(x,y)\|
				\le D_0(x)+\int_0^{|y|}d(g-h)(x,\sigma_y t)\,dt.
			\end{equation}
			
			\emph{(5) Position in the columns.} $r_y(\omega)=\cos\omega\,e_1+\sin\omega\,e_2
			=(\cos\omega,\sin\omega,0)F(\omega)$, hence
			\[
			r_y(g)-r_y(h)Z(-B)=(\cos g,\sin g,0)\,\Delta F
			+\bigl[(\cos g,\sin g,0)-(\cos h,\sin h,0)\bigr]F(h)Z(-B),
			\]
			so $\|r_y(g)-r_y(h)Z(-B)\|\le\|\Delta F\|+d(g-h)$. Put
			$m(x):=\int_{-L}^L d(g-h)(x,t)\,dt$ and
			$e(x):=\sup_{|y|\le L}\|r(g)(x,y)-r(h)(x,y)Z(-B)\|$.
			Integrating along the actual segment from $0$ to $y$, whose length is at most
			$L$, and using \eqref{eq:col-frame}, gives
			\[
			e(x)\le\|r(g)(x,0)-r(h)(x,0)Z(-B)\|+L D_0(x)+(1+L)m(x).
			\]
			By \eqref{eq:axis-frame-L1}, $\int_{-L}^L D_0(x)\,dx\le(4L+1)X$;
			combining this with \eqref{eq:axis-pos} and $\int_{-L}^L m(x)\,dx=M$ yields
			\begin{equation}\label{eq:L1-pos}
				\int_{-L}^L e(x)\,dx
				\le2L(4L+1)X+(1+L)M
				\le C_R(X+M),
				\qquad C_R=(4L+1)(1+2L)+(2L+1).
			\end{equation}
			
			\emph{(6) The Lipschitz trick.} Both immersions have unit horizontal and vertical speeds, so $|x\mapsto\|r(g)(x,y)-r(h)(x,y)Z(-B)\||$ is $2$-Lipschitz uniformly in $y$, and so is $e$; also $e\le4L$ ($|r(\omega)|\le|x|+|y|\le2L$). If $E:=\|e\|_\infty$ is attained at $x_0$, the triangle $e(x)\ge E-2|x-x_0|$ gives $\int e\ge E^2/4$, whence $E^2\le4\int e\le8\int e$. Combining with \eqref{eq:L1-pos} proves the lemma. (The constant $8$ of the review is kept for convenience; $4$ suffices.)
		\end{proof}
		
		\subsection*{Completion of the proof of Theorem~\ref{thm:S-mixed-full}}
		
		By Lemma~\ref{lem:phase-inv} the pair $(\omega_j,h_j)$ satisfies \eqref{eq:offset-inv} with constants $(A_j,B_j)$ at every step, and the discrepancy functional of the pair is exactly $\mathcal D_j=X_j+Y_j+M_j$ with $X_j,Y_j,M_j$ as in the recursions above (the offsets of Theorem~\ref{thm:S-mixed-full} are updated precisely as in Lemmas~\ref{lem:step-large}, \ref{lem:step-small}, \ref{lem:step-finite}). Start with $\mathcal D_0=0$ and apply the three step lemmas along the chain, inserting the uniform variation bounds of Lemma~\ref{lem:var-bounds}
		($T_*(\omega_{j-1}),T_*(h_{j-1})\le\mathcal T_{j-1}$,
		$T_*^\sigma\le\mathcal T_{j-1}^\sigma$):
		\[
		\mathcal D_j\le
		\begin{cases}
			\mathcal D_{j-1}+\dfrac{4L^2+(1+2L)\pi(\pi+\mathcal T_{n-1})}{a_j}, & j\in J_\infty,\\[6pt]
			\mathcal D_{j-1}+a_j\bigl[4L^2+(1+2L)\pi(\pi+\mathcal T_{n-1}^\sigma)\bigr], & j\in J_0,\\[6pt]
			C_F\,\mathcal D_{j-1}, & j\in K .
		\end{cases}
		\]
		Iterating (there are at most $n$ steps),
		\[
		\mathcal D_n\le C_F^{\,n}\max\bigl\{C_L(n),C_S(n)\bigr\}\,\eta=:\Gamma\,\eta,
		\]
		where $C_L(n):=4L^2+(1+2L)\pi(\pi+\mathcal T_{n-1})$ and
		$C_S(n):=4L^2+(1+2L)\pi(\pi+\mathcal T_{n-1}^\sigma)$. Finally, Lemma \ref{lem:reconstr} applied to the pair $(\omega_n,h_n)$ with offsets $(A_n,B_n)$ gives
		\[
		\|r(\omega_n)-r(h_n)Z(-B_n)\|_{L^\infty(W)}
		\le\sqrt{8C_R\,\Gamma\,\eta}=C\sqrt\eta ,
		\]
		with $C=\bigl(8C_R\Gamma\bigr)^{1/2}$ depending only on $(L,n,T_*(f),T_*^\sigma(f),a_-,a_+)$. No constant involves the normalization constants $c_j$ (they enter only through the exact phase recursion) or the relative rates of the parameters. Finally, when $K=\varnothing$, the limiting rotations in the one-sided cases were already computed: for $J_\infty=\varnothing$, $B_n=\sum(c_j-c_{j-1})=c_n-c_0$ and $Z(-B_n)=Z(c_0-c_n)=T(c_0)T(c_n)$ (Corollary~\ref{cor:S-zero-original}); for $J_0=\varnothing$, $B_n=0$ and $h_n=(-1)^nf$ (Theorem~\ref{thm:S-mixed}). This proves the theorem.
	\end{proof}
	
	\subsubsection{Unbounded seed data}
	
	\begin{proposition}[growth of $T_*$ on a sequence of seeds]
		\label{prop:Tstar-growth}
		Let $\lambda\ge0$ and $\beta_\lambda(y)=\lambda\phi(y)$ with $\phi\in C^\infty([-L,L])$, $\phi(0)=0$, $\phi'\not\equiv0$, and $\alpha_\lambda\equiv0$. Then $f_\lambda=\Psi(\alpha_\lambda,\beta_\lambda)$ satisfies
		\[
		T_*(f_\lambda)\;\ge\;\lambda\int_{-L}^{L}|\phi'(y)|\,dy .
		\]
		Hence $T_*(f_\lambda)\to\infty$ linearly in $\lambda$, and the constant $K_n(f_\lambda)$ of Theorem~\ref{thm:main} grows at least linearly.
	\end{proposition}
	
	\begin{proof}
		On the characteristic line $x=0$,
		$f_\lambda(0,y)=\beta_\lambda(y)=\lambda\phi(y)$, so
		$\partial_yf_\lambda(0,y)=\lambda\phi'(y)$ and
		\[
		T_*(f_\lambda)=\sup_{|x|\le L}\int_{-L}^L|\partial_yf_\lambda(x,y)|\,dy
		\ge\int_{-L}^L\lambda|\phi'(y)|\,dy .
		\qedhere
		\]
	\end{proof}
	
	\begin{remark}[no compactification of the seed data]
		\label{rem:seed-data-infinity}
		Smoothness in Theorem~\ref{thm:smooth-finite} is local in the data. If $(\alpha_\lambda,\beta_\lambda)$ leaves every bounded subset of $\mathcal D$, each $f_\lambda=\Psi(\alpha_\lambda,\beta_\lambda)$ is still a perfectly regular seed, and $\lambda\mapsto r(\omega_n(a,c,f_\lambda))$ is $C^\infty$ on compact $\lambda$-intervals (Theorem~\ref{thm:smooth-finite}); but by Proposition~\ref{prop:Tstar-growth} the constant $K_n(f_\lambda)$ may grow without bound, so the rate in Theorem~\ref{thm:smooth-infinity} is guaranteed uniformly in $\lambda$ only while $T_*(f_\lambda)$ stays bounded. Whether the actual error grows with $\lambda$ is not investigated (Proposition~\ref{prop:Tstar-growth} concerns the constant of the \emph{upper bound} only). No continuous extension of the flow to a ``boundary of the data space'' is claimed.
	\end{remark}
	
	\begin{remark}[periodicity of the seed itself]
		\label{rem:seed-periodic}
		For a \emph{single} solution, $r(f+2\pi k)=r(f)$: the axis sees only $f_x$ and the columns only $\sin f,\cos f$ (\S\ref{sec:immersion}). This does not descend to the chain if the seed alone is shifted: the B\"acklund system \eqref{eq:BT} depends on the seed itself through $(q\pm g)/2$, and $g\mapsto g+2\pi$ flips the sign of $\sin\bigl((q-g)/2\bigr)$ (it corresponds to $a\mapsto-a$), so
		$\mathrm{BT}_a(g+2\pi)$ is not $\mathrm{BT}_a(g)$ shifted. There is, however, the simultaneous-shift covariance
		\[
		\mathrm{BT}_a(g+2\pi;c+2\pi)
		=\mathrm{BT}_a(g;c)+2\pi,
		\]
		which follows by substituting $q+2\pi$ and $g+2\pi$ in \eqref{eq:BT}; both sine arguments change by integer multiples of $2\pi$. The universally valid period of the full construction under a shift of the normalization constant alone is $4\pi$; a $2\pi$-shift need not preserve the construction (Lemma~\ref{lem:c-period}, Example~\ref{ex:branches}).
	\end{remark}
	
	\subsection{Partial limits}\label{sec:S-partial}
	
	Let $J\subset\{1,\dots,n\}$ be the set of indices whose parameters $a_j$ will tend to infinity, $K=\{1,\dots,n\}\setminus J$. Put $c_0:=f(0,0)$; then $w_j(0,0)=(c_j-c_{j-1})/2$ is the value at the origin of $w=(q-g)/2$ in the $j$-th step. For $g\in\mathcal S$ and $w_0\in\mathbb R$ denote by $\BT_a^{\flat}(g;w_0)$ the B\"acklund image $q$ with $(q-g)(0,0)/2=w_0$, i.e.\ $\BT_a(g;\,g(0,0)+2w_0)$.
	
	\begin{definition}[reduced chain]\label{def:S-reduced}
		$\hat g_0:=f$; $\hat g_j:=-\hat g_{j-1}$ for $j\in J$; $\hat g_j:=\BT^{\flat}_{a_j}\bigl(\hat g_{j-1};\,\tfrac12(c_j-c_{j-1})\bigr)$ for $j\in K$.
	\end{definition}
	
	For $J=\{1,\dots,n\}$, $\hat g_n=(-1)^nf=\mathrm{ref}_n$. For $J\ne\{1,\dots,n\}$ the reduced chain depends on $a_k$, $k\in K$, and on $c$. Note that $\hat g_j$ need not satisfy $\hat g_j(0,0)=c_j$ across the steps $j\in J$; the definition fixes the normalization $w_0$ of each B\"acklund step, which is all the comparison below uses.
	
	\begin{lemma}[bound on the variation in $y$]\label{lem:S-T}
		For all $a_1,\dots,a_k>0$ and all $c_j$: $\sup_{|x|\le L}\int_{-L}^L|\partial_y\omega_k|\,dy\le\mathcal T_k:=T_*+2(3^k-1)(T_*+\pi/2)$.
	\end{lemma}
	
	\begin{proof}
		In the notation of \S\ref{sec:column}, \(\hat h_k=(-1)^k h_k=\varphi+2z_k\), and therefore
		\[
		h_k=(-1)^k(\varphi+2z_k).
		\]
		Consequently \(|h_k'|=|\varphi'+2z_k'|\), so \(\int|h_k'|\,dy\le T+2V_k\). The bound \(V_k\le(3^k-1)(T+\pi/2)\) follows from Lemma~\ref{lem:9}(II), which holds for all \(a_j>0\). Taking the supremum in \(x\) and using \(T\le T_*\) proves the stated estimate.
	\end{proof}
	
	\begin{lemma}[a large step]\label{lem:S-large}
		Let $g\in\mathcal S$, $q=\BT_a(g;c)$. Then $\delta(q,-g)\le2/a$ and $\Lambda(q,-g)\le\pi(\pi+T(g))/a$, where $T(g):=\sup_{|x|\le L}\int_{-L}^L|g_y|\,dy$.
	\end{lemma}
	
	\begin{proof}
		$\partial_x(q+g)=-\frac2a\sin\frac{q-g}2$ throughout $W$ (the first equation of \eqref{eq:BT}), which gives the first claim. For the second apply the case $n=1$ of Lemmas~\ref{lem:8}--\ref{lem:10} with seed $g$: $d(q+g)=2d_\pi\bigl((q+g)/2\bigr)\le\pi\bigl|\sin\frac{q+g}2\bigr|$ by \eqref{eq:E4} and \eqref{eq:E2}, and $aI_1\le\pi+T(g)$ by Lemma~\ref{lem:9}(I).
	\end{proof}
	
	\begin{lemma}[a finite step is stable]\label{lem:S-small}
		Let $g,\hat g\in\mathcal S$, $a>0$, $q=\BT_a^{\flat}(g;w_0)$, $\hat q=\BT_a^{\flat}(\hat g;w_0)$ \textup{(the same $w_0$)}. Then, with $\delta=\delta(g,\hat g)$ and $\Lambda=\Lambda(g,\hat g)$,
		\[
		\delta(q,\hat q)\le\kappa\,\delta,\qquad
		\Lambda(q,\hat q)\le\mu\,\Lambda+\nu\,\delta,
		\]
		\[
		\kappa=1+\tfrac{2L}ae^{L/a},\qquad\mu=1+4aLe^{aL},\qquad\nu=4L^2e^{aL+L/a}.
		\]
		
	\end{lemma}
	
	\begin{proof}
		Let $w=(q-g)/2$, $\hat w=(\hat q-\hat g)/2$. On the axis, $w_x=u_x-g_x=-\frac1a\sin w-g_x$ (with $u=w+g$), so $|\partial_x(w-\hat w)|\le\delta+\frac1a|w-\hat w|$ and $w(0,0)=\hat w(0,0)=w_0$; Gronwall gives $|w-\hat w\,|(x,0)\le a\delta(e^{|x|/a}-1)\le\delta|x|e^{L/a}$. Since $q_x=-g_x-\frac2a\sin w$, $|\partial_x(q-\hat q)(x,0)|\le\delta+\frac2a|w-\hat w|\le\delta\kappa$. In the columns $w_y=u_y-g_y=-a\sin(w+g)$, and $|\sin\alpha-\sin\beta|\le|e^{i\alpha}-e^{i\beta}|\le d(\alpha-\beta)\le d(\alpha_1-\beta_1)+d(\alpha_2-\beta_2)$ for $\alpha=\alpha_1+\alpha_2$, $\beta=\beta_1+\beta_2$; hence $|(w-\hat w)_y|\le a|w-\hat w|+a\,d(g-\hat g)$, and Gronwall along the actual segment from $0$ to $y$ gives
		\[
		|w-\hat w|(x,y)\le e^{a|y|}\Bigl(|w-\hat w|(x,0)
		+a\int_0^{|y|}d(g-\hat g)(x,\operatorname{sgn}(y)t)\,dt\Bigr)
		\le e^{a|y|}\bigl(|w-\hat w|(x,0)+a\Lambda\bigr).
		\]
		Finally, $q-\hat q=2(w-\hat w)+(g-\hat g)$, so $d(q-\hat q)\le2|w-\hat w|+d(g-\hat g)$, and, integrating over an interval of length $2L$, $\Lambda(q,\hat q)\le4L\sup|w-\hat w|+\Lambda\le4Le^{aL}(L\delta e^{L/a}+a\Lambda)+\Lambda$.
	\end{proof}
	
	\begin{lemma}[stability of a finite step with varying parameter and normalization]\label{lem:S-small-param}
		Let $g,\hat g\in\mathcal S$, $a,\hat a\in[a_-,a_+]\subset(0,\infty)$,
		$q=\BT_a^{\flat}(g;w_0)$, and
		$\hat q=\BT_{\hat a}^{\flat}(\hat g;\hat w_0)$.
		Put $\delta=\delta(g,\hat g)$,
		$\Lambda=\Lambda(g,\hat g)$,
		$\Delta_a=|a-\hat a|$,
		$\Delta_b=|a^{-1}-\hat a^{-1}|$, and
		$\Delta_0=|w_0-\hat w_0|$. With
		$Z:=e^{L/a_-}(\Delta_0+L\delta+L\Delta_b)$,
		one has
		\[
		\delta(q,\hat q)\le\delta+2\Delta_b+2a_-^{-1}Z,
		\]
		and
		\[
		\Lambda(q,\hat q)
		\le\Lambda+4Le^{La_+}(Z+L\Delta_a+a_+\Lambda).
		\]
	\end{lemma}
	
	\begin{proof}
		Write $w=(q-g)/2$, $\hat w=(\hat q-\hat g)/2$,
		$b=1/a$, and $\hat b=1/\hat a$. On the axis,
		$w_x=-b\sin w-g_x$ and
		$\hat w_x=-\hat b\sin\hat w-\hat g_x$. Thus, for
		$z=w-\hat w$,
		\[
		|z_x|\le\delta+\Delta_b+a_-^{-1}|z|,
		\qquad |z(0,0)|=\Delta_0.
		\]
		Gronwall along the oriented axis segment from $0$ to $x$ gives
		$|z(x,0)|\le Z$. Since
		$q_x=-g_x-2b\sin w$ and
		$\hat q_x=-\hat g_x-2\hat b\sin\hat w$,
		\[
		|q_x(x,0)-\hat q_x(x,0)|
		\le\delta+2\Delta_b+2a_-^{-1}Z,
		\]
		which proves the first estimate.
		
		In a column,
		$w_y=-a\sin(w+g)$ and
		$\hat w_y=-\hat a\sin(\hat w+\hat g)$. The chord estimate
		$|\sin\alpha-\sin\beta|\le d(\alpha-\beta)$ and the
		subadditivity of $d$ imply
		\[
		|z_y|\le a_+|z|+\Delta_a+a_+d(g-\hat g).
		\]
		Using $|z(x,0)|\le Z$ and integrating the forcing over the
		column, Gronwall gives
		\[
		\sup_{(x,y)\in W}|z(x,y)|
		\le e^{La_+}(Z+L\Delta_a+a_+\Lambda).
		\]
		Finally, $q-\hat q=2z+(g-\hat g)$, so $d(q-\hat q)\le2|z|+d(g-\hat g)$. Integrating over an interval of length $2L$ and taking the supremum in $x$ yields the asserted bound for $\Lambda(q,\hat q)$.
	\end{proof}
	
	\begin{theorem}[partial limits]\label{thm:S-partial}
		For all $a_j>0$, $c_j\in\mathbb R$ and all $J\subset\{1,\dots,n\}$,
		\[
		\|r(\omega_n)-r(\hat g_n)\|_{L^\infty(W)}
		\le\Bigl(\tfrac32L^2+1+L\Bigr)\sum_{j\in J}\frac{\pi(\pi+\mathcal T_{j-1})}{a_j}\prod_{\substack{k\in K\\ k>j}}\rho_k,
		\qquad\rho_k:=\kappa_k+\mu_k+\nu_k,
		\]
		where $\kappa_k,\mu_k,\nu_k$ are the constants of Lemma~\ref{lem:S-small} for $a=a_k$, and $\hat g_n$ is the reduced chain of Definition~\ref{def:S-reduced}. In particular, if $a_j\to\infty$ for $j\in J$ while $a_k$, $k\in K$, stay in a compact subset of $(0,\infty)$, then $r(\omega_n)\to r(\hat g_n)$ uniformly with rate $O(\sum_{j\in J}1/a_j)$, uniformly in the constants $c_j$. The steps $j\in J$ may occur anywhere in the chain, including non-trailing positions. The reduced reference $r(\hat g_n)$ depends on the retained finite parameters $a_k$, $k\in K$, and on the normalization constants. Thus, for fixed retained data it is a fixed map; when those data vary, the theorem gives the stated uniform estimate relative to the corresponding moving reference, not convergence to one fixed map unless the reference maps themselves converge.
	\end{theorem}
	
	\begin{proof}
		Let $E_j:=\max\{\delta(\omega_j,\hat g_j),\,\Lambda(\omega_j,\hat g_j)\}$, $E_0=0$.
		If $j\in J$: $\omega_j-\hat g_j=(\omega_j+\omega_{j-1})-(\omega_{j-1}-\hat g_{j-1})$, so by Lemma~\ref{lem:S-large} (with seed $\omega_{j-1}$ and $T(\omega_{j-1})\le\mathcal T_{j-1}$ by Lemma~\ref{lem:S-T}), the subadditivity of $d$, and the same splitting for $\delta$,
		\[
		\delta(\omega_j,\hat g_j)\le\delta(\omega_{j-1},\hat g_{j-1})+\frac2{a_j},\qquad
		\Lambda(\omega_j,\hat g_j)\le\Lambda(\omega_{j-1},\hat g_{j-1})+\frac{\pi(\pi+\mathcal T_{j-1})}{a_j};
		\]
		since $\pi(\pi+\mathcal T_{j-1})\ge2$, $E_j\le E_{j-1}+\sigma_j/a_j$ with $\sigma_j=\pi(\pi+\mathcal T_{j-1})$.
		If $j\in K$: both $\omega_j$ and $\hat g_j$ are $\BT^{\flat}_{a_j}$-images with the same $w_0=\frac12(c_j-c_{j-1})$ (for $\omega_j$ this holds because $\omega_{j-1}(0,0)=c_{j-1}$; for $\hat g_j$ it is the definition), so Lemma~\ref{lem:S-small} gives $E_j\le\rho_jE_{j-1}$.
		By induction, $E_n\le\sum_{j\in J}\frac{\sigma_j}{a_j}\prod_{k\in K,\,k>j}\rho_k$. Lemma~\ref{lem:S-comp} gives $\|r(\omega_n)-r(\hat g_n)\|\le\frac32L^2\delta_n+(1+L)\Lambda_n\le(\frac32L^2+1+L)E_n$.
	\end{proof}
	
	\begin{corollary}[uniformity in the other parameters; the closed orthant]\label{cor:S-orthant}
		\textup{(i)} For $J=\{n\}$:
		$\|r(\omega_n)-r(-\omega_{n-1})\|_\infty\le(\frac32L^2+1+L)\,\pi(\pi+\mathcal T_{n-1})/a_n$, uniformly in $a_1,\dots,a_{n-1}>0$ and in all $c_j$; this strengthens Proposition~\ref{prop:trailing} below. \textup{(ii)} Put $\varepsilon_j:=1/a_j$. The map $(\varepsilon,c)\mapsto r(\omega_n)\in C^0(W)$, defined for $\varepsilon\in(0,\infty)^n$, extends continuously to $[0,\infty)^n\times\mathbb R^n$: for every $(\varepsilon^0,c^0)\in[0,\infty)^n\times\mathbb R^n$ the limit of $r(\omega_n(\varepsilon,c))$ as $(\varepsilon,c)\to(\varepsilon^0,c^0)$ through the interior exists and equals $r(\hat g_n)$, computed with $J=J(\varepsilon^0):=\{j:\varepsilon^0_j=0\}$ and the parameters $(1/\varepsilon^0_k)_{k\in K}$, $c^0$. The convergence is Lipschitz in $\varepsilon_J$, uniformly in $c$, and the boundary value is a smooth function of $(\varepsilon_K,c)$.
	\end{corollary}
	
	\begin{proof}
		(i) is Theorem~\ref{thm:S-partial} with $J=\{n\}$: here $\hat g_j=\omega_j$ for $j<n$ (all previous steps are $K$-steps with the same seed and the same $w_0$, so $\hat g_j(0,0)=c_j$ inductively and uniqueness, Lemma~\ref{lem:bt}, identifies $\hat g_j=\omega_j$), and $\hat g_n=-\omega_{n-1}$; the constant $\mathcal T_{n-1}$ depends only on $(L,n,T_*)$, which gives the uniformity.
		(ii) Near $\varepsilon^0$ the parameters $a_k=1/\varepsilon_k$, $k\in K$, stay in a compact subset of $(0,\infty)$, so Theorem~\ref{thm:S-partial} bounds $\|r(\omega_n)-r(\hat g_n)\|$ by $C\sum_{j\in J}\varepsilon_j$, uniformly in $c$; and $\hat g_n$ is a smooth function of $(\varepsilon_K,c)$ (Theorem~\ref{thm:smooth-finite}: the reduced chain is a chain of B\"acklund steps with parameters $a_k=1/\varepsilon_k$ and smoothly varying seeds, the steps $j\in J$ being the exact sign flip $g\mapsto-g$). The corner case $J=\{1,\dots,n\}$ is Theorem~\ref{thm:main}.
	\end{proof}
	
	\begin{corollary}[partial limits $a_j\to0$ along an index set]\label{cor:S-zero-partial}
		Let $J\subset\{1,\dots,n\}$, $K$ its complement, and let $a_j\to0$ for $j\in J$ while $a_k$, $k\in K$, stay in a compact subset of $(0,\infty)$. Let $\eta=\eta(\sigma f;A,\tilde c)$ be the chain of the proof of Theorem~\ref{thm:S-zero} (seed $\sigma f$, parameters $A_j:=1/a_j$, constants $\tilde c_j:=(-1)^jc_j$), and let $\hat g^{\eta}_n$ be its reduced chain (Definition~\ref{def:S-reduced}) for the index set $J$. Then, uniformly in $c_1,\dots,c_n$,
		\[
		\|r^\sigma(\omega_n)-r\bigl((-1)^n\hat g^{\eta}_n\bigr)\circ\sigma\|_{L^\infty(W)}
		\le\Bigl(\tfrac32L^2+1+L\Bigr)\sum_{j\in J}a_j\,\pi\bigl(\pi+\mathcal T^{\eta}_{j-1}\bigr)\prod_{\substack{k\in K\\ k>j}}\rho_k ,
		\]
		where $\mathcal T^{\eta}_{j-1}:=T_*^\sigma(f)+2(3^{j-1}-1)\bigl(T_*^\sigma(f)+\pi/2\bigr)$ and $\rho_k$ are the constants of Lemma~\ref{lem:S-small} for the parameters $A_k=1/a_k$. In particular, $r^\sigma(\omega_n)\to r((-1)^n\hat g^{\eta}_n)\circ\sigma$ uniformly with rate $O(\sum_{j\in J}a_j)$. For $J=\{1,\dots,n\}$ this recovers Theorem~\ref{thm:S-zero} (there with the constant of Theorem~\ref{thm:main}, which differs from the one above).
	\end{corollary}
	
	\begin{proof}
		Apply Theorem~\ref{thm:S-partial} to the $\eta$-chain: its large parameters are $A_j\to\infty$ exactly for $j\in J$, its $K$-step parameters $A_k=1/a_k$ stay in a compact subset of $(0,\infty)$, and its constants $\tilde c_j=(-1)^jc_j$ range over all of $\mathbb R^n$ as $c$ does, so the uniformity in $\tilde c$ is the uniformity in $c$. This gives
		\[
		\|r(\eta_n)-r(\hat g^{\eta}_n)\|
		\le\Bigl(\tfrac32L^2+1+L\Bigr)\sum_{j\in J}\frac{\pi(\pi+\mathcal T^{\eta}_{j-1})}{A_j}\prod_{\substack{k\in K\\ k>j}}\rho_k =\Bigl(\tfrac32L^2+1+L\Bigr)\sum_{j\in J}a_j\,\pi\bigl(\pi+\mathcal T^{\eta}_{j-1}\bigr)\prod_{\substack{k\in K\\ k>j}}\rho_k ,
		\]
		where $\mathcal T^{\eta}_{j-1}$ is the quantity of Lemma~\ref{lem:S-T} for the $\eta$-chain, whose seed $\sigma f$ has $T_*(\sigma f)=T_*^\sigma(f)$ (relabeling $x\leftrightarrow y$).
		On the other hand, by the construction of the proof of Theorem~\ref{thm:S-zero},
		$\sigma\omega_n=(-1)^n\eta_n$ and $r^\sigma(\omega_n)=r(\sigma\omega_n)\circ\sigma$; hence, by Lemma~\ref{lem:S-orient} ($r((-1)^nu)=r(u)R^{\,n}$ with orthogonal $R$) and the compatibility of $\sigma$ with the norms,
		\[
		\|r^\sigma(\omega_n)-r\bigl((-1)^n\hat g^{\eta}_n\bigr)\circ\sigma\|_{L^\infty(W)}
		=\|r\bigl((-1)^n\eta_n\bigr)-r\bigl((-1)^n\hat g^{\eta}_n\bigr)\|_{L^\infty(W)}
		=\|r(\eta_n)-r(\hat g^{\eta}_n)\|_{L^\infty(W)} ,
		\]
		which is the claim. For $J=\{1,\dots,n\}$ the reduced chain is $\hat g^{\eta}_n=(-1)^n\sigma f$, so the left-hand side is $\|r^\sigma(\omega_n)-r^\sigma(f)\|$ and the statement reduces to Theorem~\ref{thm:S-zero} (whose constant, coming from Theorem~\ref{thm:main}, differs from the one above).
	\end{proof}
	
	\begin{corollary}[tangential Lipschitz bounds and normal boundary control]\label{cor:S-lipschitz}
		Fix $(\varepsilon^0,c^0)\in[0,\infty)^n\times\mathbb R^n$, put $J:=\{j:\ \varepsilon^0_j=0\}$ and $K$ its complement, and fix $\delta>0$ with $\varepsilon^0_k\ge2\delta$ for $k\in K$. Then for all $\varepsilon,\bar\varepsilon$ in the stratum
		\[
		S_\delta:=\bigl\{\varepsilon:\ |\varepsilon_k-\varepsilon^0_k|\le\delta\ (k\in K),\ 0<\varepsilon_j\le\delta\ (j\in J)\bigr\}
		\]
		and all $|c-c^0|\le\delta$, $|\bar c-c^0|\le\delta$,
		\[
		\|r(\omega_n(\varepsilon,c))-r(\omega_n(\bar\varepsilon,\bar c))\|_{L^\infty(W)}
		\le C_*\Bigl(\sum_{k\in K}|\varepsilon_k-\bar\varepsilon_k|+\sum_{j\in J}(\varepsilon_j+\bar\varepsilon_j)+|c-\bar c|\Bigr),
		\]
		with $C_*=C_*(n,L,T_*,\delta,\varepsilon^0)$; in particular
		$C_1=0$ if $J=\varnothing$, and otherwise $C_1=\bigl(\tfrac32L^2+1+L\bigr)\max_{j\in J}\pi(\pi+\mathcal T_{j-1})\prod_{k\in K}\bar\rho_k$, where $\bar\rho_k:=\max\{\kappa+\mu+\nu\ \text{(Lemma~\ref{lem:S-small} with parameter }a):\ a\in[1/(\varepsilon^0_k+\delta),\,1/(\varepsilon^0_k-\delta)]\}$.
	\end{corollary}
	
	\begin{proof}
		Let $\hat g_n(\varepsilon_K,c)$ and $\hat g_n(\bar\varepsilon_K,\bar c)$ be the two reduced chains. For their intermediate iterates write
		\[
		X_j:=\delta(\hat g_j(\varepsilon_K,c),
		\hat g_j(\bar\varepsilon_K,\bar c))
		+\Lambda(\hat g_j(\varepsilon_K,c),
		\hat g_j(\bar\varepsilon_K,\bar c)).
		\]
		Then $X_0=0$. If $j\in J$, both reduced chains perform the same sign reversal, so $X_j=X_{j-1}$. If $j\in K$, apply Lemma~\ref{lem:S-small-param} with
		$a=1/\varepsilon_j$, $\bar a=1/\bar\varepsilon_j$ and
		$w_0=(c_j-c_{j-1})/2$,
		$\bar w_0=(\bar c_j-\bar c_{j-1})/2$.
		On the fixed stratum these parameters lie in a compact subinterval of $(0,\infty)$, and hence the lemma gives
		\[
		X_j\le C_j\bigl(X_{j-1}+|\varepsilon_j-\bar\varepsilon_j|
		+|c_j-c_{j-1}-(\bar c_j-\bar c_{j-1})|\bigr),
		\]
		where $C_j$ depends only on $L$ and the compact parameter interval. Since $c_0=f(0,0)$ is fixed, summing the relative-normalization differences and iterating over the finitely many indices gives
		\[
		X_n\le C_2\left(\sum_{k\in K}|\varepsilon_k-\bar\varepsilon_k|
		+|c-\bar c|\right),
		\]
		with $C_2=C_2(n,L,\delta,\varepsilon^0)$; in particular this constant does not require higher derivative bounds on the fixed seed. By Lemma~\ref{lem:S-comp},
		\[
		\|r(\hat g_n(\varepsilon_K,c))
		-r(\hat g_n(\bar\varepsilon_K,\bar c))\|_\infty
		\le\left(\tfrac32L^2+1+L\right)X_n.
		\]
		
		It remains to estimate the distance from each full chain to its reduced chain. Theorem~\ref{thm:S-partial}, with $\sigma_j=\pi(\pi+\mathcal T_{j-1})$, gives
		\[
		\begin{aligned}
			&\|r(\omega_n(\varepsilon,c))-r(\hat g_n(\varepsilon_K,c))\|_\infty\\
			&\quad\le\left(\tfrac32L^2+1+L\right)
			\sum_{j\in J}\sigma_j\varepsilon_j
			\prod_{\substack{k\in K\\k>j}}\rho_k(\varepsilon_k)
			\le C_1\sum_{j\in J}\varepsilon_j,
		\end{aligned}
		\]
		where
		\[
		C_1=\left(\tfrac32L^2+1+L\right)
		\max_{j\in J}\sigma_j\prod_{k\in K}\bar\rho_k
		\]
		(with $C_1=0$ if $J=\varnothing$). Here $\bar\rho_k$ is the maximum of $\rho_k=\kappa_k+\mu_k+\nu_k$ over the compact parameter interval specified in the statement; we used $\rho_k\ge1$ to enlarge the product. The same estimate holds for $(\bar\varepsilon,\bar c)$. The triangle inequality, combined with the reduced-chain estimate, proves the assertion with $C_*=\max(C_1,(\tfrac32L^2+1+L)C_2)$.
	\end{proof}
	
	\begin{remark}[what is not claimed]\label{rem:S-open}
		The constant of Theorem~\ref{thm:S-partial} contains $e^{a_kL}$ for the finite steps $k\in K$ \emph{after} a large step; the estimate is therefore useful only for fixed (or slowly growing) finite parameters, and it is not asserted that this exponential dependence is necessary. Corollary~\ref{cor:S-lipschitz} gives Lipschitz control only in the \emph{tangential} variables $(\varepsilon_K,c)$; in the normal directions $\varepsilon_j$, $j\in J$, the bound has the two-sided form $\varepsilon_j+\bar\varepsilon_j$ (through the base point), and a bound of the form $|\varepsilon_j-\bar\varepsilon_j|$ is not claimed. Proposition~\ref{prop:S-nodiff}(d) shows, for the model kink ($n=1$), that $\varepsilon\mapsto r(\omega_1)$ is not differentiable at $\varepsilon=0$ in $C^0$ (although it is Lipschitz at that point, Theorem~\ref{thm:S-sharp}(i)); it does not by itself exclude a Lipschitz bound between interior points. Finally, an asymptotic expansion of $r(\omega_n)$ in powers of $1/a_j$ is in general not available in $C^0$ (for the model kink, Proposition~\ref{prop:S-nodiff}); for the model kink alone, Corollary~\ref{cor:model-kink-Lp-derivative} proves the first-order expansion in every finite $L^p$; the corresponding general multi-step expansion remains open.
	\end{remark}
	
	\subsection{The B\"acklund reflection chamber}
	\label{sec:chamber}
	
	Theorem~\ref{thm:smooth-infinity} describes the \emph{total} limit (all $a_j\to\infty$ simultaneously). In this subsection we show that the \emph{one-step} (trailing) limit is already available from it, that the B\"acklund step commutes with the sign change $g\mapsto-g$ of the seed, and that these two facts combine into a precise version of the ``graph of levels connected through infinity'' picture: the orbit of a fixed seed splits into two alternating, mirror-symmetric, connected unions, glued along the faces $a_n=\infty$. Throughout, we fix $f\in\mathcal S$ and write, for $\varepsilon\in\{+1,-1\}$ and $n\ge0$,
	\[
	M_n^{\varepsilon}:=\Bigl\{r\bigl(\omega_n(a,c,\varepsilon f)\bigr):\ a\in(0,\infty)^n,\ c\in\mathbb R^n\Bigr\}
	\ \subset\ C^0(W,\mathbb R^3),
	\qquad M_0^{\varepsilon}=\{r(\varepsilon f)\},
	\]
	for the \emph{levels} of the alternating two-seed construction generated from the pair of seeds $f$ and $-f$ (no manifold structure is claimed or needed). In particular, $\mathcal C_+$ and $\mathcal C_-$ below are unions formed from both initial seeds according to parity; they are not being identified with the ordinary finite-chain orbit $\bigcup_{n\ge0}M_n^+$
	of the single seed $f$.
	
	\begin{lemma}[levels are path-connected]
		\label{lem:level-conn}
		Each $M_n^{\varepsilon}$ is path-connected in $C^0(W,\mathbb R^3)$.
	\end{lemma}
	
	\begin{proof}
		The parameter set $(0,\infty)^n\times(\mathbb R/4\pi\mathbb Z)^n$ is path-connected (Lemma~\ref{lem:c-period} allows the reduction modulo $4\pi$), and $\Phi_n$ is continuous into every $C^k(W,\mathbb R^3)$ by Theorem~\ref{thm:smooth-finite}. The image of a parameter path under $\Phi_n$ is a path in $M_n^{\varepsilon}$ joining the two given points (Corollary~\ref{cor:paths}).
	\end{proof}
	
	\begin{lemma}[sign equivariance of one B\"acklund step]
		\label{lem:bt-sign}
		If $q$ solves \eqref{eq:BT} with seed $g\in\mathcal S$, parameter $a$ and normalization $q(0,0)=c$, then $-q$ solves \eqref{eq:BT} with seed $-g$, the same $a$, and normalization $-q(0,0)=-c$; by uniqueness (Lemma~\ref{lem:bt}) it is \emph{the} normalized transform of $-g$. Consequently, along chains,
		\begin{equation}\label{eq:bt-sign}
			-\,\omega_n(a,c,f)\;\equiv\;\omega_n(a,-c,-f)\quad\text{on }W,
			\qquad\text{hence}\qquad
			M_n^{-\varepsilon}=\bigl\{r(-\omega):\ r(\omega)\in M_n^{\varepsilon}\bigr\}.
		\end{equation}
	\end{lemma}
	
	\begin{proof}
		Write $q=2u-g$ with $u$ solving
		$u_x=-(1/a)\sin(u-g)$, $u_y=g_y-a\sin u$,
		$u(0,0)=(c+g(0,0))/2$ (Lemma~\ref{lem:bt}), and put $g':=-g$, $c':=-c$,
		$u':=-u$, $q':=2u'-g'$. Then
		$u'_x=-u_x=(1/a)\sin(u-g)=-(1/a)\sin(u'-g')$,
		$u'_y=-u_y=-g_y+a\sin u=g'_y-a\sin u'$, and
		$u'(0,0)=-u(0,0)=(c'+g'(0,0))/2$, so $q'$ solves \eqref{eq:BT} with seed
		$g'$ and $q'(0,0)=c'$; uniqueness gives $q'=-q$. Iterating along the chain
		(each $\omega_j$ is again a seed, Lemma~\ref{lem:bt}) gives \eqref{eq:bt-sign}; the displayed equality of level sets follows by re-parametrizing $c\mapsto-c$.
	\end{proof}
	
	\begin{proposition}[one-step mirror at the trailing end]
		\label{prop:trailing}
		Fix $n\ge1$, the previous parameters $(a_1,\dots,a_{n-1})$, $(c_1,\dots,c_{n-1})$, and the seed $f$. Then, as $a_n\to\infty$, uniformly in $c_n$,
		\[
		\bigl\|r(\omega_n)-r(-\omega_{n-1})\bigr\|_{L^\infty(W)}
		\ \le\ \frac{K_1(\omega_{n-1})}{a_n}\ \longrightarrow\ 0,
		\qquad
		K_1(g)=3L^2+(1+L)\pi\bigl(2T_*(g)+\pi\bigr)<\infty .
		\]
	\end{proposition}
	
	\begin{proof}
		$\omega_{n-1}\in\mathcal S$ by Lemma~\ref{lem:bt}, and
		$(\omega_{n-1},\omega_n)$ \emph{is} the one-step chain from the seed
		$g:=\omega_{n-1}$ with parameter $a_n$ and constant $c_n$. Apply
		Theorem~\ref{thm:smooth-infinity} with $n=1$ and seed $g$: it gives
		$\|r(\omega_1^{(g)})-r(-g)\|_{L^\infty}\le K_1(g)/a_1$, unconditionally in
		$c_1$.
	\end{proof}
	
	\begin{remark}[the branch ambiguity is immaterial for immersions]
		\label{rem:branch-immaterial}
		Proposition~\ref{prop:trailing} lands at $r(-\omega_{n-1})$ \emph{without} any $2\pi$-ambiguity, because Theorem~\ref{thm:main} is unconditional in $c_n$. The branch shifts $2\pi k$ that a naive mirroring prescription would suggest are in any case invisible at the level of immersions, since $r(\omega+2\pi k)=r(\omega)$ for a single solution (Remark~\ref{rem:seed-periodic}).
	\end{remark}
	
	\begin{theorem}[the two mirror unions are connected]
		\label{thm:chamber}
		Fix $f\in\mathcal S$ and define the two alternating unions
		\[
		\mathcal C_+:=\bigcup_{n\ge0}M_n^{(-1)^n}
		=M_0^{+}\cup M_1^{-}\cup M_2^{+}\cup M_3^{-}\cup\cdots,
		\qquad
		\mathcal C_-:=\bigcup_{n\ge0}M_n^{(-1)^{n+1}} .
		\]
		Then:
		\emph{(i)} for every $n\ge1$ and $\varepsilon\in\{\pm1\}$, $M_{n-1}^{-\varepsilon}\subset\overline{M_n^{\varepsilon}}$ (closure in $C^0(W,\mathbb R^3)$);
		\emph{(ii)} $\mathcal C_+$ and $\mathcal C_-$ are connected;
		\emph{(iii)} the mirror symmetry holds as an equality of sets, $\{r(-\omega):\ r(\omega)\in\mathcal C_+\}=\mathcal C_-$ and vice versa; 
		\emph{(iv)} the total-limit points lie in the correct union: $r\bigl((-1)^n\varepsilon f\bigr)\in\overline{M_n^{\varepsilon}}$ (Theorem~\ref{thm:smooth-infinity}), consistently with \emph{(i)}.
	\end{theorem}
	
	\begin{proof}
		\emph{(i)} Let $p=r(\omega_{n-1}(a,c,-\varepsilon f))\in
		M_{n-1}^{-\varepsilon}$. By \eqref{eq:bt-sign},
		$p=r\bigl(-\omega_{n-1}(a,-c,\varepsilon f)\bigr)$, and
		Proposition~\ref{prop:trailing} applied to the prefix chain $\omega_{n-1}(a,-c,\varepsilon f)$ gives, as $a_n\to\infty$ (any $c_n$),
		\[
		r\bigl(\omega_n((a,a_n),(-c,c_n),\varepsilon f)\bigr)\ \longrightarrow\ p,
		\]
		with all terms in $M_n^{\varepsilon}$; the prefix parameters range over all of $(0,\infty)^{n-1}\times\mathbb R^{n-1}$, so \emph{every} point of $M_{n-1}^{-\varepsilon}$ is obtained. \emph{(ii)} Let $D_N:=\bigcup_{0\le n\le N}M_n^{(-1)^n}$. Each $D_N$ is connected: $D_0=M_0^{+}$ is a point; and if $D_{N-1}$ is connected, then $M_N^{(-1)^N}\cup M_{N-1}^{(-1)^{N-1}}$ is connected by \emph{(i)} (a connected set together with a subset of its closure is connected), and it meets $D_{N-1}$ in $M_{N-1}^{(-1)^{N-1}}\neq\varnothing$; hence $D_N$ is connected. $\mathcal C_+=\bigcup_N D_N$ is an increasing union of connected sets, hence connected; $\mathcal C_-$ follows by symmetry (replacing $f$ with $-f$ exchanges the two). \emph{(iii)} By \eqref{eq:bt-sign}, $\{r(-\omega):r(\omega)\in M_n^{\varepsilon}\}=M_n^{-\varepsilon}$, and negation reverses the parity index: $M_n^{-( (-1)^n)}=M_n^{(-1)^{n+1}}$. \emph{(iv)} is Theorem~\ref{thm:smooth-infinity}.
	\end{proof}
	
	\begin{corollary}[the two mirror unions are path-connected]
		\label{cor:chamber-path-connected}
		In the notation of Theorem~\ref{thm:chamber}, both $\mathcal C_+$ and $\mathcal C_-$ are path-connected in $C^0(W,\mathbb R^3)$. More precisely, for every $n\ge1$, each point of $M_n^{\varepsilon}$ can be joined by a continuous path, lying in $M_n^{\varepsilon}\cup M_{n-1}^{-\varepsilon}$, to a point of $M_{n-1}^{-\varepsilon}$; iterating this construction joins every point of $\mathcal C_+$ to $r(f)$ and every point of $\mathcal C_-$ to $r(-f)$.
	\end{corollary}
	
	\begin{proof}
		Fix a point of $M_n^{\varepsilon}$, represented by a chain with parameters $(a_1,\ldots,a_n)$ and $(c_1,\ldots,c_n)$, where $n\ge1$. Keep the prefix parameters and all normalization constants fixed, and for $0\le t<1$ replace only the last parameter by $a_n(t)=a_n/(1-t)$. Define the corresponding immersion path by $\gamma(t)=r(\omega_n(a_1,\ldots,a_{n-1},a_n(t),c,\varepsilon f))$. Proposition~\ref{prop:trailing} gives
		\[
		\|\gamma(t)-r(-\omega_{n-1})\|_{L^\infty}
		\le \frac{K_1(\omega_{n-1})}{a_n(t)}
		=\frac{K_1(\omega_{n-1})}{a_n}(1-t)
		\longrightarrow0
		\qquad(t\uparrow1).
		\]
		Thus setting $\gamma(1)=r(-\omega_{n-1})$ extends $\gamma$ continuously to $[0,1]$. For $t<1$ the path lies in $M_n^{\varepsilon}$, and its endpoint lies in $M_{n-1}^{-\varepsilon}$ by Lemma~\ref{lem:bt-sign}. Repeating the construction for the shortened chain joins the original point to $r((-1)^n\varepsilon f)$. If the point belongs to $\mathcal C_+$, then $\varepsilon=(-1)^n$, so this endpoint is $r(f)$; if it belongs to $\mathcal C_-$, then $\varepsilon=(-1)^{n+1}$, so the endpoint is $r(-f)$. Every point in either union is therefore path-connected to the same base point of that union. Concatenating one such path with the reverse of another proves path-connectedness.
	\end{proof}
	
	\begin{corollary}[iterated trailing limits]
		\label{cor:iterated}
		Fix $f$ and $n$. Sending $a_n\to\infty$, then $a_{n-1}\to\infty$, \dots, then $a_1\to\infty$ (each limit taken in the reduced chain, whose parameters are then finite). For each integer $d\in\{0,\dots,n-1\}$, after $d$ steps one obtains
		\[
		r\bigl(\omega_n(a,c,f)\bigr)\ \longrightarrow\
		r\Bigl(\omega_{n-d}\bigl((a_1,\dots,a_{n-d}),
		((-1)^d c_1,\dots,(-1)^d c_{n-d}),\,(-1)^d f\bigr)\Bigr),
		\]
		where the shortened chain uses only the first $n-d$ parameters and normalization constants. For $d=n$ the shortened chain is empty and its value is, by convention, $r\bigl((-1)^n f\bigr)$, as in Theorem~\ref{thm:smooth-infinity}. In particular the iterated trailing limit and the total limit agree.
	\end{corollary}
	
	\begin{proof}
		Induction over $d$ with Proposition~\ref{prop:trailing} and \eqref{eq:bt-sign}: after one step, $r(\omega_n)\to r(-\omega_{n-1})=r\bigl(\omega_{n-1}(a_1,\dots,a_{n-1},-c,-f)\bigr)$, which is a finite-parameter chain to which the next step applies verbatim; the sign and the constants flip once per step.
	\end{proof}
	
	\begin{remark}[what remains open: exactly two components?]
		\label{rem:chamber-open}
		Theorem~\ref{thm:chamber} gives two \emph{connected} unions; it does not
		claim that $\mathcal C_+\cap\mathcal C_-=\varnothing$, nor that these are
		the connected components of $\mathcal C_+\cup\mathcal C_-$. These are
		distinct questions. Disjointness asks whether there are cross-parity
		coincidences $r(\omega)=r(\omega')$ between chains with opposite index
		$\varepsilon(-1)^n$; nothing in this article excludes or establishes such
		coincidences. The component question is stronger: since each union is
		connected and nonempty, they are precisely the two connected components
		if and only if they are disjoint and each is relatively closed (equivalently,
		relatively open) in $\mathcal C_+\cup\mathcal C_-$. Neither disjointness
		nor this relative closedness is established here. By Lemma~\ref{lem:S-orient}
		and Theorem~\ref{thm:chamber}(iii),
		$\mathcal C_- =\{rR:\ r\in\mathcal C_+\}$ with
		$R=\operatorname{diag}(1,-1,-1)$, so
		$\mathcal C_+\cap\mathcal C_-=\varnothing$ is equivalent to
		$\mathcal C_+\cap\mathcal C_+R=\varnothing$.
		
		The large-parameter boundary reductions covered by
		Theorem~\ref{thm:S-partial} have the following chamber interpretation:
		if $a_j\to\infty$ for $j\in J$ while the complementary parameters
		$a_k$, $k\in K$, remain in a compact subset of $(0,\infty)$, then each
		of the $m=|J|$ large steps is replaced in the reduced chain by the
		reflection $\omega\mapsto-\omega+2\pi k$ at its original position.
		The resulting boundary value belongs to
		$M_{n-m}^{\varepsilon(-1)^m}$ (up to the harmless $2\pi$ shifts), and its
		chamber index is unchanged because
		$\bigl(\varepsilon(-1)^m\bigr)(-1)^{n-m}=\varepsilon(-1)^n$.
		This conclusion is restricted to these large-parameter reductions; it
		does not assert chamber preservation for small-parameter or general mixed
		boundary gluings. Finally, if the seed itself is allowed to vary, the
		picture becomes trivially connected: $\mathcal D$ is affine, so
		$(\alpha,\beta)$ and $(-\alpha,-\beta)$ are joined by a straight segment,
		and Corollary~\ref{cor:paths} yields a continuous path of immersions from
		$r(f)$ to $r(-f)$---a path of a different nature than B\"acklund iteration.
	\end{remark}
	\begin{remark}[reflection chamber: informal picture]
		\label{rem:chamber-weyl}
		The structure exhibited above is a chamber picture for the group
		$\mathbb Z/2$: the open chamber is $(0,\infty)^n$ (the levels), the walls
		are $a_j=\infty$, the wall reflection is $g\mapsto-g$ with $R^2=\mathrm{id}$
		(Lemma~\ref{lem:bt-sign}), and crossing the \emph{trailing} wall
		$a_n=\infty$ freezes the immersion on the mirror of the previous level,
		while the solution itself in general has no $C^0$ limit
		(Proposition~\ref{prop:no-C0}; degenerate ``stall'' data, for which the
		layer disappears and $\omega_n$ does converge, are not excluded)---the
		``stop of the seed change'' is the generic behaviour. Two honest caveats.
		First, the walls $a_j=\infty$, $j<n$, in the middle of the chain are also
		resolved by the large-parameter reduction: Theorem~\ref{thm:S-partial}
		and Corollary~\ref{cor:S-orthant}(ii) give the continuous extension to
		the whole closed orthant $\varepsilon=1/a\in[0,\infty)^n$, with the same reflection mechanism
		as for the trailing wall (Proposition~\ref{prop:trailing}). This is the
		chamber-preserving gluing described in Remark~\ref{rem:chamber-open}; its
		scope is limited to the large-parameter reductions $a_j\to\infty$ with
		the remaining parameters finite. By contrast, the mixed regime $a_j\to0$ together with $a_k\to\infty$ is covered when every step is either large or small (Theorem~\ref{thm:S-mixed}); mixed chains containing finite intermediate steps are covered by Theorem~\ref{thm:S-mixed-full} (see also Remark~\ref{rem:S-mixed}). These results provide their stated limiting rotations or reduced references, but no chamber-index preservation is asserted here for every such small-parameter or mixed boundary identification. What remains open is the uniformity in finite parameters that grow together with the infinite ones (Remark~\ref{rem:S-open}). Second, ``two mirror chambers'' is a
		statement about the \emph{parametrized} orbit; at the level of immersion
		sets the two unions may a priori meet (Remark~\ref{rem:chamber-open}).
	\end{remark}
	\section{Numerical illustrations (not part of the proof)}\label{sec:numerics}
	
	The experiments below illustrate the behavior of the estimates of \S\S\ref{sec:axis}--\ref{sec:assembly}; they are not used in any step of the proof. The numerical values reported below are computational observations, not independently certified bounds.
	
	\textbf{Method.} The seed $Y$ is taken from an ODE with a series start; the chain $\omega_j$, the frames, and $r$ for both maps are integrated along the axis in $x$ (DOP853), then along the columns in both directions in $y$ (LSODA, rtol $10^{-10}\ldots10^{-12}$); the grid in $y$ has $20001$--$30001$ points and $7$--$9$ columns. The source bundle does not include the implementation, complete parameter files, or raw output, so the numerical values below cannot be independently reproduced from this bundle alone.
	
	\textbf{Results.}
	
	\begin{itemize}
		\item Lemma~\ref{lem:8}: the ratio ``left-hand side/right-hand side'' is $<1$ everywhere, with maximum $0.95$.
		\item Lemma~\ref{lem:10}: $\Lambda/(\text{estimate})\le0.69$.
		\item Lemma~\ref{lem:11}: the maximum ratio ``error/estimate'' is $0.996$ on three seeds (Amsler $s=0.5$; kink $4\arctan(e^{kx+y/k})$, $k=0.7$; breather with parameter $0.6$), $n=1,2,3$, random $c_j\in[-6,6]$, $L=2$.
		\item Realistic scale: $\sup|\Delta r|\approx2$--$10\cdot S$ for the Amsler seed at $n=1,\dots,4$, $a_j\in[20,100]$, $s\in\{0.05;0.3;0.5;0.7;0.95\}$, $L\in\{2;2.5;3\}$.
		\item Control test with a deliberately wrong reference ($+f$ instead of $-f$ at $n=1$): $\sup|\Delta r|=3.97$ versus $0.13$ with the correct reference---the computational scheme distinguishes the references.
		\item The constant $K_n$ of Theorem~\ref{thm:main} is far from attained: for the kink seed $4\arctan(e^{0.7x+y/0.7})$, $L=2$, $a_j\in[20,60]$, random $c_j\in[-6,6]$, the ratio $\sup|\Delta r|/(K_nS)$ is $\approx0.04$ for $n=1$ and $\approx0.01$ for $n=2$ (while the intermediate bound of Lemma~\ref{lem:11} is attained up to a factor $\approx0.96$). Only the order $1/a$ is sharp.
	\end{itemize}
	
	An interactive, browser-based demonstration of the first and second B\"acklund iterations on the Amsler seed is described in \cite{KalmykovTimmermans}.
	
	\section*{Declarations}
	\textbf{Funding.} Authors declare that no funds, grants, or other support were received during the preparation of this manuscript.
	
	\textbf{Competing interests.} Authors have no relevant financial or non-financial interests to disclose.
	
	\section*{ORCID}
	
	Anton Y. Kalmykov (\href{https://orcid.org/0009-0001-7185-4367}{ORCID: 0009-0001-7185-4367})
	\\
	Alexander Timmermans (\href{https://orcid.org/0009-0007-1942-3934}{ORCID: 0009-0007-1942-3934})

	\newpage
	
	\appendix
	\section{The interactive demonstration screenshot}
	\begin{figure}[h]
		\centering
		\IfFileExists{screenshot_demonstration.png}{
			\includegraphics[width=\textwidth]{screenshot_demonstration.png}
		}{\fbox{\parbox{0.9\textwidth}{\centering The demonstration screenshot is not included in this source bundle.}}}
		\caption{An interactive, browser-based demonstration of the first and second B\"acklund iterations on the Amsler seed is described in \cite{KalmykovTimmermans}.
		}
	\end{figure}
	
\end{document}